\documentclass[11pt, reqno]{amsart}
\usepackage[a4paper,margin=1.1in]{geometry}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor={red!50!black},citecolor={blue!50!black},urlcolor={blue!75!black},
  pdftitle={Crystal Structures on Theta Bases},pdfauthor={JiaRui Fei} }

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem*{question}{Question}
\numberwithin{equation}{section}
\allowdisplaybreaks

\providecommand{\mathscr}[1]{\mathcal{#1}}
\newcommand{\Z}{\mathbb{Z}}
\DeclareMathOperator{\Newt}{Newt}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\Id}{Id}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\wt}{wt}
\title[Crystal structures on theta bases]{Crystal Structures on Theta Bases}
\author{JiaRui Fei}
\address{School of Mathematical Sciences, Shanghai Jiao Tong University, China}
\email{jiarui@sjtu.edu.cn}
\expandafter\providecommand\csname subjclassname@2020\endcsname{\textup{2020} Mathematics Subject Classification}
\subjclass[2020]{Primary 13F60; Secondary 05E10, 17B37, 14T20}
\keywords{Theta basis, crystal structure, biperfect basis, skew-symmetrizable cluster algebra, Lagrangian Grassmannian, tropical DT transformation}
\thanks{The author was supported in part by the National Natural Science Foundation of China (No.~12571038).}
\date{}

\begin{document}

\begin{abstract}
For a skew-symmetrizable cluster algebra admitting a reddening sequence,
we construct crystal operators on regular theta functions. In a seed where
a frozen vertex is a sink, the greatest exponent of its variable counts
the steps to the top of a string. We prove that the theta basis is normalized
perfect for the boundary derivations and that their divided powers have
nonnegative integral coefficients. We characterize the sink and source
pairs that generate $\mathfrak{sl}_2$. Such pairs give integrable actions
of finite or affine type and normal crystals. For words mixing sink and
source operators, we show that the successive string lengths and final
theta index range over the lattice points of a rational polyhedral cone.
In connected affine type we characterize the invariant gradings with
finite-dimensional pieces. For such gradings every crystal component
is simple. We recover the spectral support from one seed and relate
loop rotations to torsion in the exchange grading.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section*{Introduction}
\label{sec:introduction}

We study when the theta basis of a cluster algebra carries a crystal
structure determined by the seed. Given a Lie algebra action and a
perfect basis, one reads the crystal arrows from the leading terms of
the simple root operators~\cite{BK,Kamnitzer}.
For the theta functions of Gross, Hacking, Keel, and Kontsevich~\cite{GHKK},
the first problem is to determine whether the seed gives rise to such an action.

For skew-symmetric seeds, the theory of quivers with potential gives
crystal operators on the weights of presentations whose general
cokernels are supported on the mutable vertices~\cite{FeiCrystal}.
When these weights index a theta basis of the upper cluster
algebra with polynomial frozen variables, Conjecture~8.14 of
\cite{FeiCrystal} predicts that the basis is perfect for the derivations
associated with the quiver and its opposite.

We construct the derivations directly from a skew-symmetrizable exchange
matrix and its symmetrizing weights. A frozen vertex that becomes a sink
gives a candidate raising operator, and one that becomes a source gives
a candidate lowering operator. We determine when two such operators generate
$\mathfrak{sl}_2$ and prove that any family of the resulting pairs gives
an integrable action of a derived Kac--Moody algebra. Under reddening
we prove perfectness on the span of the regular theta functions. This
argument applies even when it is unknown whether these functions span
the upper cluster algebra.

\subsection*{Boundary derivations and crystal strings}

Work over a field $\Bbbk$ of characteristic zero. Write $U,F$ for the
mutable and frozen vertices and $\mathcal U^+$ for the upper cluster
algebra with polynomial frozen variables. A theta function is \emph{finite}
if its principal-coefficient lift is a Laurent polynomial. Specializing the
principal coefficients to $1$ gives a basis of the localized middle algebra.
Its intersection with $\mathcal U^+$ is the \emph{regular middle algebra}
$\operatorname{Mid}^+$. By valuative independence~\cite{CMMM}, the
\emph{regular} finite theta functions, those in $\mathcal U^+$, form a basis
of $\operatorname{Mid}^+$. Write $\mathcal B_\theta^+$ for their integral
tropical indices and $\vartheta_g$ for the function of index $g$ in a fixed seed.

Let $B=(b_{ab})$ be the exchange matrix in the convention that $BD$ is skew-symmetric for a positive
integral diagonal matrix $D=\operatorname{diag}(d_a)$. A frozen vertex $i$ is \emph{sink-reachable} if
some seed satisfies $b_{iu}\le0$ for all $u\in U$. In such a \emph{sink-optimizing seed} define
\[ M_i=x^{m_i}=\prod_{u\in U}x_u^{-b_{iu}},\qquad R_i=M_i\partial_{x_i},\qquad v_i=m_i-e_i, \]
where $m_i$ is the exponent vector of $M_i$ and $e_i$ is the $i$th coordinate vector. Reversing the
inequalities defines a \emph{source-optimizing seed} for a source-reachable vertex $k$, with
$M_k^\star=\prod_{u\in U}x_u^{b_{ku}}$ and $R_k^\star=M_k^\star\partial_{x_k}$. In principal
coefficients, the rows of the extended exchange matrix indexed by the auxiliary variables form the
\emph{$c$-matrix} in the column convention. A mutation sequence is \emph{reddening} if its final
$c$-matrix is a negative permutation matrix~\cite{DemonetKeller}.

\begin{maintheorem}\label{main:tropical}
Suppose the mutable pattern admits a reddening sequence. In every seed $\mathcal B_\theta^+$ is the set of
integral points of a rational polyhedral cone $\mathcal C^+$. For a sink-reachable vertex $i$, the raising
operator $r_i$ and its partial inverse $l_i$ act in a sink-optimizing seed by
\[ r_i(g)=g+v_i\quad(g_i>0),\qquad l_i(g)=g-v_i\quad(g-v_i\in\mathcal C^+). \]
Tropical mutation intertwines these maps. Exactly $g_i$ raises are possible,
and maximal raising retracts $\mathcal C^+$ linearly onto the face $g_i=0$.
\end{maintheorem}

The least $x_i$-exponent of $\vartheta_g$ measures its order along $x_i=0$.
The greatest exponent in a sink-optimizing seed is $g_i$. To show that
all $g_i$ raises preserve regularity, we use theta reciprocity~\cite{CMMM}
and the integrality of the Newton polytopes defining $\mathcal C^+$
(Section~\ref{sec:regular-theta-cones}).

For a set $I$ of sink-reachable vertices, let $C=(c_{ij})_{i,j\in I}$ have diagonal entries $2$ and
off-diagonal entries $c_{ij}=-\deg_{x_i}M_j$, computed in a sink-optimizing seed for $i$. For a locally
nilpotent derivation $R$, write $R^{(n)}=R^n/n!$ and call the largest $n$ with $R^nf\ne0$ the
\emph{nilpotence degree} of $f\ne0$. A basis is \emph{normalized perfect} for $R$ if it is adapted to the
filtration by $\ker R^{n+1}$ and the leading term of $R$ on a basis element of degree $n>0$ is $n$
times a basis element of degree $n-1$. Distinct basis elements of degree $n$ have distinct leading terms.

\begin{maintheorem}\label{main:boundary}\label{main:theta}
The monomials $M_i,M_k^\star$ and the derivations $R_i,R_k^\star$ are independent of the choice of
optimizing seed. The derivations are locally nilpotent on $\mathcal U^+$. The matrix $C$ is a
symmetrizable generalized Cartan matrix, and the $R_i$, $i\in I$, satisfy its Serre relations.

Under reddening the sink and source derivations preserve $\operatorname{Mid}^+$, and its theta basis is
normalized perfect for each of them. All their divided powers have nonnegative integral matrices
in this basis. In a sink-optimizing seed for $i$, if $g_i>0$, then
\[ R_i\vartheta_g=g_i\vartheta_{r_i(g)}+\sum_{h_i\le g_i-2}c_h\vartheta_h,\qquad R_i^{(g_i)}\vartheta_g=\vartheta_{g+g_iv_i}. \]
\end{maintheorem}

Cao's $F$-invariant computes the Cartan entries~\cite{Cao}. On the coordinate
ring of a maximal unipotent subgroup, Tang proved perfectness for both
the left and the right simple-root derivations~\cite[Theorem~1.1]{Tang}.
We use Qin's freezing theorem~\cite{QinFreeze} to identify the terms of
highest $x_i$-degree with one theta function after freezing the mutable
neighbors of $i$. This extends Tang's argument in full exchange rank
\cite[Proposition~3.2]{Tang}. For positivity we make $i$ mutable. A single
exchange relation then realizes the divided derivatives as coefficients
of a product of theta functions in an auxiliary variable.

If the exchange relations admit integral gradings in which $R_i$ has degree $c_{ji}$ in the $j$th
grading, Theorem~\ref{main:tropical} gives an \emph{upper seminormal crystal} of type $C$. Its upper string
function counts the raising steps, and its weights are given by their coroot coordinates. A lowering string
can still be infinite. Exact pairs supply both the gradings and the finite lowering strings.

\subsection*{Exact pairs and integrable actions}

Call the ordered pair $(i,k)$ of a sink-reachable and a source-reachable vertex \emph{exact} if, in a
sink-optimizing seed for $i$,
\[ g(M_k^\star)=e_i+e_k-m_i. \]
For $i\ne k$ this is equivalent to $R_iM_k^\star=x_k$, and for $i=k$
to $R_i^{(2)}M_i^\star=M_i$ (Proposition~\ref{prop:theta-exact-finite-normalization}).
It is also equivalent to $[[R_i,R_k^\star],R_i]$ being a nonzero scalar
multiple of $R_i$. The scalar is then $2$ (Theorem~\ref{thm:exact-sl2-action}).

We call a crystal \emph{normal} if its restriction to any set of colors of finite Cartan type is a disjoint
union of crystals of finite-dimensional irreducible highest-weight modules.

\begin{maintheorem}\label{main:exact}
Suppose each $i\in I$ has an exact source partner $\sigma(i)$. The map $\sigma$ is injective and
$d_i=d_{\sigma(i)}$ for every $i$. With $L_i=R_{\sigma(i)}^\star$ and $H_i=[R_i,L_i]$, the operators $R_i,L_i,H_i$
define an integrable action of the derived Kac--Moody algebra $\mathfrak g'(C)$ on $\mathcal U^+$. Each
connected component of $C$ has finite or affine type, and each affine component acts at
\emph{level zero}, meaning that its canonical central element acts by zero.

Under reddening the regular theta basis of $\operatorname{Mid}^+$ carries a normal crystal for this action,
with coroot gradings given by the $H_i$. Perfectness and normality also hold without reddening if
$\mathcal U^+$ has a theta basis with finite principal-coefficient lifts.
\end{maintheorem}

We exclude indefinite type by bounding the growth of Lie algebras of
derivations of a field of finite transcendence degree. A rank bound for
the Heisenberg commutators gives level zero
(Theorem~\ref{thm:symmetrizable-Laurent-growth}). For the corresponding
results on exact boundary representations of quivers with potential,
see~\cite[Theorem~8.6 and Corollary~8.8]{FeiCrystal}.

\subsection*{Testing exactness in one seed}

A reciprocity identity relates the original and opposite mutable patterns. Under reddening it gives
a test for the exact-pair hypothesis of Theorem~\ref{main:exact} in any reference seed.
Write $\mathbf a_j=(b_{ju})_{u\in U}$ for the
frozen exchange vectors. For $b\in\mathbb Z^U$, let $F_b$ be the
principal-coefficient $F$-polynomial of the theta function with mutable $g$-vector $-b$ and zero
frozen coordinates whenever this theta function is finite. Let $f_b$ be the componentwise greatest
exponent when it exists. With $D_U$ and $B_{U,U}$ the mutable submatrices of $D$ and $B$, write
\[ \mathsf E(a,b)=\max_{\nu\in\supp F_b}(-aD_U\nu^{\mathsf T}),\qquad \mathsf H(a,b)=\max_{\nu\in\supp F_b}aD_U(f_b-\nu)^{\mathsf T}. \]
Write $\mathsf E^{\rm op}$ for the same function in the opposite mutable pattern, whose exchange
matrix has the opposite sign. Under reddening $f_b$ exists for every $b$. We orient the mutable
tropical Donaldson--Thomas transformation $T$ by $T^{-1}b=-b-f_bB_{U,U}$.
Write $\delta_{ij}$ for the Kronecker delta.

\begin{maintheorem}\label{main:tropical-pairing}
If the principal theta functions of mutable degrees $-b$ in the original pattern and $a$ in the
opposite pattern are finite, then $\mathsf E(a,b)=\mathsf E^{\rm op}(-b,-a)$.
Under reddening this gives $\mathsf E(a,b)=\mathsf H(b,Ta)$ for all $a,b\in\mathbb Z^U$.
In this case a sink-reachable $i$ and a source-reachable $k$ form an
exact pair if and only if $T^{-1}\mathbf a_i=T\mathbf a_k$ and, for every $j\in F$,
\[ \mathsf H(\mathbf a_j,\mathbf a_i)+\mathsf H(T^{-1}\mathbf a_i,T\mathbf a_j)=d_j(\delta_{ij}+\delta_{kj}). \]
\end{maintheorem}

The first test compares the mutable coordinates of the two monomials and
the second compares their frozen coordinates.
This is the theta analogue of~\cite[Lemma~4.29]{FeiCrystal}. For the
opposite-pattern identity for formal series see Theorem~\ref{thm:tropical-dt-duality}.

\subsection*{Simple affine crystals and spectral support}

Assume mutable reddening and suppose the Cartan matrix in
Theorem~\ref{main:exact} is connected and affine. We work over $\mathbb C$.
We grade the seed variables by an abelian group so that the exchange
relations are homogeneous. The grading is \emph{invariant} if the raising
operators have degree zero. An element is \emph{extremal}
if every Weyl translate lies at an end of each simple string. At level zero
we use finite weights, obtained by deleting the affine node of loop degree one.
We call an extremal element \emph{dominant} if its finite weight is dominant.

\begin{maintheorem}\label{main:affine}
If one nonzero homogeneous piece of $\operatorname{Mid}^+$ for an invariant
grading is finite dimensional, then so is every homogeneous piece.
In this case every connected crystal component is simple. Its extremal
weights form one Weyl orbit, each with multiplicity one. Each homogeneous
piece has a filtration by spans of theta functions with one successive
quotient per component. In each quotient the dominant extremal line
generates the unique simple submodule, and the contravariant dual is cyclic.
\end{maintheorem}

We can test the hypothesis before choosing a grading. In one seed let $W$
be the real span of the mutable exchange rows and the shifts $g(M_i)-e_i$.
An invariant grading with finite-dimensional pieces exists exactly when
$\mathcal C^+\cap W=\{0\}$ (Section~\ref{sec:simple-theta}).
To prove simplicity we show that the imaginary root operators preserve
each dominant extremal theta line. Positivity then prevents a path of
raises from reaching a different element of the same weight.

The level-zero action factors through a loop algebra. The pieces containing
the variables of one seed determine its \emph{spectral support}, the set of
points with nonzero local action (Theorem~\ref{thm:theta-support}).
The order of the null root in the integral exchange grading determines
which loop rotations are induced by characters of this grading. The same
four-element crystal can occur with one support point or with two
opposite points. We compute both annihilator polynomials after
Proposition~\ref{prop:theta-period}.

\subsection*{Applications}

For a finite-type set of paired colors, we ask when Lusztig's involution
is induced by an opposite cluster involution. The criterion of
Theorem~\ref{thm:relative-dt-lusztig} tests opposition on the colors and
compares the induced map with a Weyl group representative on highest
theta functions. The latter test reduces to the extreme rays of a rational cone
(Corollary~\ref{cor:finite-highest-theta-test}). We treat the base affine space in
Section~\ref{sec:base-affine-theta-example}. On the Pl\"ucker ring of
$\operatorname{LGr}(n,2n)$ we obtain an evaluation action of type $C_n^{(1)}$
(Proposition~\ref{prop:lagrangian-affine-crystals}).

Maximal raising admits an adjoint for the valuation pairing precisely on
a cone detected by the seed variables and one squarefree cluster monomial
(Theorem~\ref{thm:finite-maximal-adjunction}). For any finite word of
sink and source derivations, the successive string lengths and final $g$-vector
parametrize the lattice points of a rational polyhedral cone
(Theorem~\ref{thm:tropical-string-charts}). Section~\ref{sec:cs-bases}
describes the changes of basis preserving the crystal operators. For
skew-symmetric seeds over $\mathbb C$ with finite-dimensional full Jacobian
algebra, Proposition~\ref{prop:generic-theta-primitive} gives a finite test
for supported generic characters to span $\operatorname{Mid}^+$ under reddening.

\section{Theta functions and coefficients}\label{sec:theta-package}

We work over a field $\Bbbk$ of characteristic zero. Let $V=U\sqcup F$ be the vertex set of a seed,
where $U$ consists of the mutable vertices and $F$ of the frozen vertices. We follow the matrix
convention of~\cite{FeiCrystal}. The exchange matrix $B=(b_{ab})_{a,b\in V}$ has integral entries,
and $D=\operatorname{diag}(d_a)$ is a positive integral diagonal matrix such that $BD$ is
skew-symmetric. We include the weights $d_f$ at frozen vertices in the seed data. For
$S,S'\subseteq V$ we write $B_{S,S'}$ for the corresponding submatrix and $D_S$ for the restriction
of $D$ to $S$. In the column convention the extended exchange matrix is
$\widetilde B=-B_{U,V}^{\mathsf T}$.

We write exponents as row vectors, $x^p=\prod_{a\in V}x_a^{p_a}$, and denote the coordinate
vector at $a$ by $e_a$. We use columns for valuation directions. We take $0\in\mathbb N$ and
write $[c]_+=\max(c,0)$. Mutation at $k\in U$ gives
\[ x_kx_k'=\prod_{a\in V}x_a^{[b_{ka}]_+}+\prod_{a\in V}x_a^{[-b_{ka}]_+}. \]
We mutate the entire matrix $B$ by the rules of~\cite{FZ1,FZ4}, including $B_{F,F}$, although
this submatrix does not affect the exchange relations. An \emph{integral tropical point} has
coordinates $g\in\mathbb Z^V$ in each seed. Under mutation at $k$ they change by
\[ g'_k=-g_k,\qquad g'_a=g_a+[b_{ka}]_+g_k-b_{ka}[g_k]_+\quad(a\ne k). \]
For a mutation word $w$, we denote the resulting piecewise integral-linear bijection by $\Phi_w$.
In particular, for $i\in F$ the row $-B_{i,V}$ transforms as a tropical point. This follows
directly from matrix mutation, including in the frozen coordinates.

For $F_0\subseteq F$, the upper cluster algebra in which the variables $x_f$, $f\in F_0$, remain
polynomial is
\[ \mathcal U_{F_0}=\bigcap_t\Bbbk[x_u(t)^{\pm1}:u\in U][x_f^{\pm1}:f\in F\setminus F_0][x_f:f\in F_0]. \]
The intersection runs over all seeds $t$ obtained by mutable mutations, and $x_u(t)$ denotes the
corresponding seed variable. We write $\mathcal U^+=\mathcal U_F$ and $\mathcal U^{\rm loc}=\mathcal
U_\varnothing$. The localized cluster algebra $\mathcal A^{\rm loc}$ is generated over
$\Bbbk[x_f^{\pm1}:f\in F]$ by the mutable cluster variables.

In the principal-coefficient pattern, the \emph{$c$-matrix} consists of the rows of the extended exchange
matrix indexed by the principal coefficients. Initially it is the identity $I_U$.
A mutation sequence is \emph{reddening} if every column of
its final $c$-matrix is nonpositive. This final matrix is then a negative permutation
matrix~\cite{DemonetKeller}. Tropical duality identifies the existence of a reddening sequence with
\emph{injective reachability}. In this case, for a seed $t$ there is a seed $t[1]$ whose mutable
$g$-vectors at $t$ are the negatives of the standard basis vectors, up to permutation. We denote by
$t[-1]$ a seed with $t[-1][1]=t$ up to relabeling~\cite{NZ,QinBases}.

In the chosen seed, adjoin independent principal coefficients $y_u$ for $u\in U$. Lift a tropical
point $g$ by setting its new frozen coordinates equal to zero. The principal theta function
of~\cite{GHKK} is \emph{pointed at $g$}, with expansion
\[ x^g\mathcal F_g\bigl((\widehat y_u y_u)_{u\in U}\bigr),\qquad \widehat y_u=x^{-B_{u,V}},\qquad \mathcal F_g(0)=1 . \]
Here $\mathcal F_g$ is a formal power series with nonnegative integral coefficients. It depends only
on the mutable pattern and $g_U$. Indeed, projection away from the original frozen
coordinates is a linear morphism of seeds~\cite[Theorem~4.9]{CMMM}, and the principal
coefficients still distinguish all monomials of $\mathcal F_g$. A shift of the frozen coordinates of $g$ only
multiplies the expansion by the corresponding Laurent monomial.

We call the theta function \emph{finite} if this expansion is a Laurent polynomial. In that case
we call $\mathcal F_g$ its \emph{$F$-polynomial} and denote by $\vartheta_g$ the specialization
at $y_u=1$ for all $u$. Indices always refer to the expansion before specialization, since
different monomials can coincide after specialization. Under reddening every integral tropical
point has a finite lift by~\cite[Theorem~A.1.5]{QinBases} applied to the full-rank principal extension.

The \emph{localized middle algebra} $\operatorname{Mid}^{\rm loc}$ is the span in
$\mathcal U^{\rm loc}$ of the finite specialized theta functions. It is closed under multiplication
by specialization of the theta product in the principal extension~\cite[Theorem~0.3]{GHKK}.
We call $\operatorname{Mid}^+=\operatorname{Mid}^{\rm loc}\cap\mathcal U^+$ the
\emph{regular middle algebra}. A finite theta function is \emph{regular} if it belongs to
$\mathcal U^+$. We write $\mathcal B_\theta^+$ for the set of tropical points indexing these functions.

\begin{lemma}\label{lem:restriction}
For every $F_0\subseteq F$, the finite theta functions
\[ \Theta_{F_0}=\{\vartheta_g:\operatorname{ord}_{x_f}(\vartheta_g)\geq0\text{ for all }f\in F_0\} \]
form a basis of $\operatorname{Mid}^{\rm loc}\cap\mathcal U_{F_0}$. Here $\operatorname{ord}_{x_f}$
is the order of vanishing along $x_f=0$ in any seed chart. In particular, the regular theta functions form
a basis of $\operatorname{Mid}^+$. If $\operatorname{Mid}^{\rm loc}=\mathcal U^{\rm loc}$, then
$\Theta_{F_0}$ is a basis of $\mathcal U_{F_0}$.
\end{lemma}

\begin{proof}
The valuation $\nu_f=\operatorname{ord}_{x_f}$ is independent of the seed. Indeed, at least one of the two
exchange monomials is independent of $x_f$, and their sum remains nonzero modulo $x_f$. Mutation therefore
induces a birational change of coordinates on $x_f=0$ and an isomorphism of the local rings at its generic
point. It follows that
\[ \mathcal U_{F_0}=\{u\in\mathcal U^{\rm loc}:\nu_f(u)\geq0\text{ for all }f\in F_0\}. \]
Valuative independence~\cite[Theorem~3.10]{CMMM} in direction zero gives linear independence
of the specialized theta functions. In direction $e_f^*$, dual to $e_f$, it gives
\[ \nu_f\Bigl(\sum_g c_g\vartheta_g\Bigr)=\min_{c_g\ne0}\nu_f(\vartheta_g) \]
for any finite sum with at least one nonzero coefficient. Thus the sum belongs to $\mathcal U_{F_0}$
exactly when every nonzero summand does. The coefficient specialization satisfies the hypothesis of
that theorem because $\Bbbk$ has characteristic zero. We check the wall functions in
Remark~\ref{rem:zero-columns}.
\end{proof}

\begin{remark}\label{rem:zero-columns}
A zero column of $\widetilde B$ corresponds to an isolated mutable vertex. Its exchange relation is
$xx'=2$. Its theta function of index $a\in\mathbb Z$ is $x^a$ for $a\geq0$ and
$(x')^{-a}=2^{-a}x^a$ for $a<0$. These nonzero scalar
multiples of Laurent monomials satisfy valuative independence over $\Bbbk$.

For the remaining vertices we use column vectors in the following calculation.
Write $P=\widetilde B$ and let $Q^\bullet$ have columns $(d_u/\ell)e_u^*$,
where $\ell$ is any common multiple of the $d_a$ and $e_a^*$ is dual to the standard coordinate vector
$e_a$. The form $B^\bullet=(Q^\bullet)^{\mathsf T}P$ is skew-symmetric. By~\cite[Lemma~4.3]{CMMM}, a wall
function is a series in one monomial $x^{Pv}y^v$, where $y$ denotes the auxiliary principal coefficients
and $v$ is a nonzero column of nonnegative integers indexed by $U$. On each initial wall $Pv\ne0$. A bracket of degrees $v_1,v_2$ with
$P(v_1+v_2)=0$ vanishes, since its scalar factor is $B^\bullet(v_1,v_2)=B^\bullet(v_1,v_1+v_2)=0$.
Consequently $Pv\ne0$ on every nontrivial wall. Distinct powers of its monomial have distinct
$x$-exponents, as required by~\cite[Assumption~3.9]{CMMM}. The isolated factors multiply the theta functions
by Laurent monomials in independent variables, so valuative independence holds for the entire seed.
\end{remark}

\begin{proposition}\label{prop:fullrank}\label{prop:convex}
Suppose the mutable pattern admits a reddening sequence. If in some seed a linear functional is
strictly positive on every nonzero column of $\widetilde B$, then the finite theta functions form a basis of $\mathcal U^{\rm loc}$,
and $\Theta_{F_0}$ is a basis of $\mathcal U_{F_0}$ for every $F_0\subseteq F$. In particular, this
holds if $\widetilde B$ has full column rank.
\end{proposition}

\begin{proof}
Split off the isolated vertices as in Remark~\ref{rem:zero-columns}. On the remaining seed the
hypothesis gives the convexity condition of~\cite[Theorem~0.3(7)]{GHKK}. The cluster complex
contains every frozen direction and its negative. Modulo these directions, the initial seed
and its injective successor give opposite orthants. Thus no closed half-space through the origin
contains the cluster complex. Proposition~0.7 of~\cite{GHKK} gives the localized theta basis. Tensoring with the Laurent monomial
bases of the isolated factors gives the basis of $\mathcal U^{\rm loc}$, and
Lemma~\ref{lem:restriction} gives the basis of $\mathcal U_{F_0}$.
\end{proof}

\subsection{Opposite theta functions}

The \emph{opposite seed} has the same variables and frozen vertices as the original seed and has exchange
matrix $-B$. Negation commutes with mutation and interchanges the two terms
of each exchange relation. Thus corresponding clusters have the same variables
in the common rational function field, and the same frozen orders.

Reddening also passes to the opposite pattern. If the terminal $c$-matrix
is $-P$, tropical duality identifies the terminal mutable matrix with the
initial one up to the permutation $P$~\cite{NZ}. Negate the terminal extended
matrix and permute the coefficient rows to make its $c$-matrix the identity.
This gives principal coefficients for the opposite pattern up to mutable relabeling.
Reversing the mutations now gives a negative permutation matrix.

\begin{proposition}\label{prop:opposite}
If the mutable pattern admits a reddening sequence, the original seed and the opposite seed have the same set
of finite theta functions. This holds for every rank of $\widetilde B$.
\end{proposition}

\begin{proof}
When $\widetilde B$ has full column rank, this is \cite[Proposition~4.2]{Tang}. Its injective-reachability
hypothesis follows from reddening. The proof uses the Donaldson--Thomas (DT) twist and its action on theta
functions~\cite[Theorems~5.2 and~6.2(2)]{QKW}. The identities between Laurent polynomials in that proof hold
over any field of characteristic zero.

In arbitrary rank, adjoin independent principal coefficients. The extended exchange matrix now has full column
rank and the same mutable principal part. The result in full rank therefore applies to this seed and its
opposite. Translating a theta index in the new frozen coordinates multiplies the corresponding function by a
Laurent monomial in the new variables. Setting these variables equal to $1$ thus maps the two equal sets
onto the original and opposite sets, respectively. In the opposite extension
inverting the new variables restores the principal-coefficient convention
and leaves specialization at $1$ unchanged.
\end{proof}

We call a seed \emph{sink-optimizing} for $i\in F$ if $b_{iu}\leq0$ for every $u\in U$, and
\emph{source-optimizing} if $b_{iu}\geq0$ for every $u\in U$. A vertex is \emph{sink-reachable} or
\emph{source-reachable} if there is a seed of the corresponding kind.

\begin{lemma}\label{lem:two-optimizers}
Suppose the mutable pattern admits a reddening sequence. A frozen vertex $i$ is sink-reachable if and only
if it is source-reachable. If $t$ is sink-optimizing for $i$, then $t[-1]$ is source-optimizing for
$i$. If $t$ is source-optimizing for $i$, then $t[1]$ is sink-optimizing for $i$.
\end{lemma}

\begin{proof}
Let $a(t)=B_{i,U}(t)$. The vector $-a(t)$ is the mutable part of the tropical point
$-B_{i,V}(t)$. Its mutation depends only on the mutable exchange matrix. The mutable variables of $t[1]$ have mutable $g$-vectors at
$t$ equal to the negatives of the standard basis vectors, up to permutation. The same holds for the
variables of $t$ at $t[-1]$~\cite[Definition~2.3.1 and Proposition~2.3.3]{QinBases}.

If $a(t)\leq0$, take the mutable monomial with exponent vector $-a(t)$ at $t$. Its mutable $g$-vector
at $t[-1]$ is nonpositive and equals $-a(t[-1])$ by tropical mutation. Thus $t[-1]$ is
source-optimizing. If $a(t)\geq0$, choose a monomial in the variables of $t[1]$ whose mutable $g$-vector
at $t$ is $-a(t)$. Its exponent vector at $t[1]$ is nonnegative and equals $-a(t[1])$, so $t[1]$ is
sink-optimizing.
\end{proof}

\subsection{Degrees and codegrees}

Under reddening, define the \emph{codegree} of $\vartheta_g$ in a seed to be the index of the same theta
function in the opposite seed. When $\widetilde B$ has full column rank this agrees with the codegree for the dominance order
of~\cite[Propositions~3.3.12 and~3.4.8]{QinBases}. In arbitrary rank we compute both indices in the
principal-coefficient extension before specialization.

\begin{proposition}\label{prop:theta-opposite-label}
Under reddening, $\mathcal F_g$ has a componentwise greatest exponent $f(g)\in\mathbb N^U$, and its
coefficient is $1$. Write $\eta_\theta(g)$ for the codegree of $\vartheta_g$ and $\mathcal F^{\rm
op}_{\eta_\theta(g)}$ for its $F$-polynomial in the opposite seed. Then
\[ \eta_\theta(g)=g-f(g)B_{U,V},\qquad \mathcal F^{\rm op}_{\eta_\theta(g)}(y)=y^{f(g)}\mathcal F_g(y^{-1}). \]
For cluster monomials these formulas hold even without
reddening, with the codegree understood as the pointed degree in the opposite seed.
\end{proposition}

\begin{proof}
Work with independent principal coefficients $y_u$. Under reddening, Proposition~\ref{prop:opposite}
identifies the two sets of theta functions. A cluster monomial belongs to the same cluster for the original and
opposite exchange matrices, so in this case the two expansions exist without reddening by the separation
formula~\cite[Corollary~6.3]{FZ4}. Their constant coefficients are $1$ by pointedness, or for cluster
monomials by sign coherence~\cite{GHKK}. Thus in either case
\[ x^g\mathcal F_g(\widehat y y)=x^hy^fG(\widehat y^{-1}y^{-1}),\qquad \mathcal F_g(0)=G(0)=1, \]
where $(h,f)$ is the opposite index in the extension, $G$ its opposite $F$-polynomial, and
the products and inverses in the arguments are coordinatewise. The constant term of $G$ contributes
$x^hy^f$. Comparing the coefficients of $y^f$ gives $h=g-fB_{U,V}$ and $[y^f]\mathcal F_g=1$. More
generally, $e$ occurs in $\mathcal F_g$ exactly when $f-e$ occurs in $G$, with the same coefficient.
Since the exponents of $G$ are nonnegative, $f$ is the greatest exponent of $\mathcal F_g$. This proves
the reversal formula. Setting the auxiliary variables equal to $1$ gives the stated codegree.
\end{proof}

In the normalization of~\cite{QKW}, the DT twist on the localized algebra sends the opposite theta function of
index $h$ to the original theta function of index $-h$. Its action on indices is therefore
\[ \mathrm{DT}_\theta(g)=-\eta_\theta(g)=-g+f(g)B_{U,V}. \]
On mutable $g$-vectors this is inverse tropical transport to the injective seed. We use this convention in
Section~\ref{sec:mutable-tropical-boundary-pairing}.

\section{Canonical boundary derivations and degrees}\label{sec:boundary-actions}

Fei constructs derivations from boundary representations of quivers with potential~\cite[Sections~4
and~8.1]{FeiCrystal}. We construct the corresponding derivation from the exchange matrix.
In a sink-optimizing seed for $i\in F$, let
\[ M_i=\prod_{u\in U}x_u^{-b_{iu}},\qquad \zeta_i=(b_{if})_{f\in F},\qquad Z_i^+=x^{\zeta_i},\qquad R_i=M_i\partial_{x_i}, \]
where we extend $\zeta_i$ by zero on $U$ and $\partial_{x_i}$ fixes the other seed variables.

\subsection{Canonical monomials and the degree formula}

\begin{lemma}\label{lem:canonical-boundary-monomial}
The monomial $M_i$ and the vector $\zeta_i$ are independent of the sink-optimizing seed at $i$. The
$g$-vector of $M_i$ in any seed $t$ is
\[ g(M_i;t)=-B_{i,V}(t)+\zeta_i. \]
\end{lemma}

\begin{proof}
The formula holds in the chosen optimizing seed. The row $-B_{i,V}$ transforms by tropical
mutation, which commutes with translation by $\zeta_i$ since $(\zeta_i)_U=0$. Hence it holds in every seed.

In a second optimizing seed the mutable coordinates of $g(M_i)$ are nonnegative. The cluster monomial
property of theta functions~\cite{GHKK} gives
\[ M_i=\prod_{u\in U}x_u^{-b_{iu}}\prod_{f\in F}x_f^{\zeta_{if}-b_{if}}. \]
Each mutable cluster variable has order zero along every frozen divisor by the valuation invariance in
Lemma~\ref{lem:restriction}. Taking the order along $x_f=0$ in this identity gives $\zeta_{if}=b_{if}$, as
asserted.
\end{proof}

A \emph{mutable cluster monomial} is a monomial in the mutable variables of one seed.
For such a monomial $P$, let $g_P^t$ be the mutable part of its $g$-vector in a seed $t$,
and let $F_P^t$ be its $F$-polynomial with principal coefficients. For a nonzero polynomial $G$ with
exponent support $\supp G$ and a column vector $w$, write $G[w]=\max_{e\in\supp G}e w$. Cao's
\emph{$F$-invariant} of two mutable cluster monomials is
\[ \mathsf F_D(P,Q)=F_P^t[D_U(g_Q^t)^{\mathsf T}]+F_Q^t[D_U(g_P^t)^{\mathsf T}]. \]
It is symmetric, nonnegative and independent of $t$. It vanishes precisely when $P$ and $Q$ are
\emph{compatible}, meaning that they are monomials in a common cluster~\cite[Theorems~4.10 and~4.19,
Proposition~4.30]{Cao}. The principal $F$-polynomials and mutable $g$-vectors depend only on the mutable
pattern.

In a sink-optimizing seed for $i$, write $M_i=x^m$, so $m_u=-b_{iu}$ for $u\in U$ and $m_f=0$ for
$f\in F$. Let $\rho_i(P)=\deg_{x_i}P$ in this seed.

\begin{proposition}\label{degree}
In a sink-optimizing seed for $i$, a finite theta function $\vartheta_g$
has $x_i$-degree $g_i$. Its part of degree $g_i$ is the theta function
$\vartheta_g^0$ of the same index after freezing
$J=\{u\in U:m_u>0\}$. These highest parts are linearly independent as
$g$ varies. For a mutable cluster monomial $P$ the degree is independent
of the optimizing seed and satisfies
\[ d_i\rho_i(P)=\mathsf F_D(M_i,P). \]
\end{proposition}

\begin{proof}
A term of coefficient exponent $\nu$ in the principal lift has $x_i$-degree
\[ g_i-\sum_{u\in U}\nu_u b_{ui}=g_i-d_i^{-1}\nu D_Um_U^{\mathsf T}. \]
The constant term attains $g_i$, and equality holds exactly when $\nu_J=0$.
Qin's freezing theorem~\cite[Theorem~5.2]{QinFreeze} identifies the sum of
these terms with the theta function of index $g$ after freezing $J$.
Specializing the principal coefficients to $1$ preserves this degree
by positivity. Lemma~\ref{lem:restriction} with $F_0=\varnothing$ in the
frozen pattern gives linear independence. This calculation requires
neither reddening nor full exchange rank.

For $P=x^gF_P(\widehat y)$ the least $x_i$-exponent is zero, since $P$
has order zero along $x_i=0$. Thus $\rho_i(P)=g_i=d_i^{-1}F_P[D_Um_U^{\mathsf T}]$.
Since $F_{M_i}=1$ and $g_{M_i}=m_U$, this is $\mathsf F_D(M_i,P)/d_i$.
\end{proof}

\begin{corollary}
The rational derivation $R_i$ is independent of the sink-optimizing seed. Its kernel contains a mutable
cluster monomial $P$ if and only if $P$ is compatible with $M_i$.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:canonical-boundary-monomial}, $M_i$ is a cluster monomial in every optimizing seed. Each
mutable variable in a second such seed is therefore compatible with $M_i$ and has $\rho_i$-degree zero by
Proposition~\ref{degree}. Thus $R_i$ kills these variables. On a frozen variable $x_f$ the two derivations
both take the value $\delta_{if}M_i$, where $\delta_{if}$ is the Kronecker delta. They agree on a
transcendence basis of the rational function field. The description of the kernel follows from the degree
formula and Cao's compatibility criterion.
\end{proof}

\subsection{Regularity and local nilpotence}

\begin{theorem}\label{thm:boundary-derivations}
For a sink-reachable vertex $i$, the derivation $R_i$ preserves $\mathcal U^+$ and is locally nilpotent
on it. For a source-reachable vertex $j$, define in a source-optimizing seed
\[ M_j^\star=\prod_{u\in U}x_u^{b_{ju}},\qquad R_j^\star=M_j^\star\partial_{x_j}. \]
Then $R_j^\star$ is independent of this choice and is locally nilpotent on $\mathcal U^+$.
More generally, each derivation preserves every $\mathcal U_{F_0}$ and is locally nilpotent
there precisely when its own frozen vertex belongs to $F_0$.
\end{theorem}

\begin{proof}
In a sink-optimizing seed for $i$, the derivation $R_i=M_i\partial_{x_i}$ preserves the seed ring with
polynomial frozen variables. It also preserves the ring of each adjacent seed. If $b_{ik}=0$, the exchange
relation at $k$ is independent of $x_i$, so $R_i(x_k')=0$. In this case $M_i$ is a monomial in the
unchanged variables. If $b_{ik}<0$, write $x_kx_k'=P=A x_i^q+C$ with $q>0$, where $A$ and $C$ are
independent of $x_i$ and $x_k$. Then
\[ R_i(x_i)=M_i,\qquad R_i(x_k')=qA x_i^{q-1}M_i/x_k. \]
Since $x_k$ divides $M_i$, substituting $x_k=P/x_k'$ gives two elements of the adjacent seed ring. The
other seed variables have derivative zero, and the inverse of each mutable seed variable lies in that ring.

After all frozen variables have been inverted, the initial and adjacent seed rings are still stable under
$R_i$. If $\widetilde B$ has full column rank, their intersection is $\mathcal U^{\rm loc}$
by~\cite[Corollary~1.9]{BFZ}. Intersecting $\mathcal U^{\rm loc}$ with the original optimizing seed ring
recovers $\mathcal U^+$ by invariance of the frozen valuations. This proves stability in full column rank.

In arbitrary rank, adjoin principal coefficients at the optimizing seed. The new matrix has full
column rank, and the lifted derivation still has multiplier $M_i$. For any seed $t$, its lifted
variables lie in the extended $\mathcal U^+$ by the Laurent phenomenon and the invariance of
frozen orders. By the full-rank case, their derivatives also lie there, hence in the lifted seed
ring at $t$. Setting the new coefficients equal to $1$ commutes with $M_i\partial_{x_i}$ and
maps the lifted variables to the original ones. The derivative of each original variable therefore
belongs to its seed ring. This proves stability of every seed ring and hence of their intersection.

In the optimizing seed, every element of $\mathcal U^+$ is polynomial in $x_i$ and $M_i$ is independent
of $x_i$, which proves local nilpotence. Clearing the negative frozen orders gives
$\mathcal U_{F_0}=\mathcal U^+[x_f^{-1}:f\notin F_0]$. The derivation extends to this localization
and remains locally nilpotent if $i\in F_0$, since it kills all the inverted variables.
If $i\notin F_0$, then $R_i^n(x_i^{-1})=(-1)^n n!M_i^n x_i^{-n-1}\ne0$ for every $n$.
Applying the argument to $-B$ proves the source assertion.
\end{proof}

\subsection{Cartan and mixed degrees}
\label{sec:cartan-mixed-degrees}

For sink-reachable vertices $i,j$, let $a_{ij}=\rho_i(M_j)$. The degree formula gives
\[ d_i a_{ij}=d_j a_{ji}=\mathsf F_D(M_i,M_j). \]
It follows that $c_{ii}=2$ and $c_{ij}=-a_{ij}$ for $i\ne j$ define a symmetrizable generalized Cartan
matrix, with symmetrizer $\operatorname{diag}(d_i)$. In a sink-optimizing seed for $i$, the $i$th
coordinate of $g(M_j)$ equals $\rho_i(M_j)$ by the proof of Proposition~\ref{degree}. Since
$b_{ij}=\zeta_{ij}$ in that seed, Lemma~\ref{lem:canonical-boundary-monomial} gives
\[ a_{ij}=-b_{ji}+\zeta_{ji}=\zeta_{ji}+\frac{d_j}{d_i}\zeta_{ij}\qquad(i\neq j). \]

For a source-reachable frozen vertex $j$ and a mutable cluster monomial $P$, let
$\rho_j^\star(P)=\deg_{x_j}P$ in a source-optimizing seed. This is the largest $r$ with
$(R_j^\star)^rP\ne0$. In that seed all $x_j$-exponents in the separation formula are at least the pointed
exponent. The constant term attains the minimum, which is zero, and the maximum equals $d_j^{-1}F_P[D_U
g(M_j^\star)_U^{\mathsf T}]$. Consequently
\[ d_j\rho_j^\star(P)=\mathsf F_D(M_j^\star,P),\qquad d_i\rho_i(M_j^\star)=d_j\rho_j^\star(M_i)=\mathsf F_D(M_i,M_j^\star). \]
Thus the mixed degrees vanish precisely when $M_i$ and $M_j^\star$ are compatible.
For a fixed mutable pattern and fixed symmetrizing weights, the rows $B_{f,U}$ determine the multipliers. The expression for $a_{ij}$
in terms of $\zeta$ is therefore independent of the initial choice of $B_{F,F}$.

\section{Regular theta cones and tropical crystals}
\label{sec:regular-theta-cones}

Fei's tropical crystal has as its elements the presentation weights of objects supported on the mutable
vertices~\cite[Section~5]{FeiCrystal}. We construct the crystal operators on the $g$-vectors of regular
theta functions. Unless stated otherwise, the mutable pattern in this section admits a reddening
sequence, so every integral tropical point has a finite principal-coefficient theta function.

\subsection{Theta reciprocity and the regular cone}

Let $M=\bigoplus_{a\in V}\mathbb Z e_a$ be the exponent lattice in a fixed seed, and let $N=M^*$, with
dual basis $(e_a^*)_{a\in V}$. Choose a positive common multiple $\ell$ of the $d_a$. We use the \emph{chiral dual} seed datum of
\cite[Sections~4.1 and~4.5]{CMMM}. Its lattices are
\[ N^\bullet=\bigoplus_{a\in V}\mathbb Z\frac{d_a}{\ell}e_a^*,\qquad M^\bullet=\bigoplus_{a\in V}\mathbb Z\frac{\ell}{d_a}e_a. \]
For $u\in U$, denote the normal of the original initial wall by $q_u=e_u^*$ and the exponent of
its monomial by $p_u=-B_{u,V}$, the transpose of column $u$ of $\widetilde B$. Duality
interchanges the roles of normals and exponents, with a rescaling. The dual initial wall has
monomial exponent and normal
\[ q_u^\bullet=(d_u/\ell)e_u^*,\qquad p_u^\bullet=(\ell/d_u)p_u, \]
respectively. The normal belongs to $M^\bullet$ because $-d_a b_{ua}=d_u b_{au}$. Also $e_f^*\in N^\bullet$ for every
$f\in F$ by the choice of $\ell$.

For a Laurent polynomial $H=\sum_a h_a x^a$ and a valuation direction $n$, let
$\operatorname{val}_n(H)=\min_{h_a\ne0}\langle a,n\rangle$. We use the same minimum convention
for the dual seed datum and after freezing mutable variables. Let $\vartheta_n^\vee$ denote the theta function of the
dual datum indexed by $n\in N^\bullet$. When a column of $\widetilde B$ is zero, the dual normal
vanishes. We omit that wall and take the dual of the isolated factor to be a torus. Its theta
functions are Laurent monomials. By Remark~\ref{rem:zero-columns}, both valuations on this factor
equal the pairing of the two exponents.
On the remaining factors \emph{theta reciprocity} applies directly~\cite[Corollary~3.2, Claim~4.16 and
Theorem~5.19]{CMMM}. Adding the valuations of the factors gives
\[ \mathcal K(g,n)=\operatorname{val}_n(\vartheta_g)=\operatorname{val}_g(\vartheta_n^\vee) \]
whenever the two values are finite.

\begin{lemma}\label{lem:chiral-dual-finiteness}
Write $n=\sum_{a\in V}r_a(d_a/\ell)e_a^*$, with $r=(r_a)_{a\in V}$. Suppose the
principal theta function of mutable degree $h=rB_{V,U}$ for the opposite mutable pattern
is finite, and denote its $F$-polynomial by $\mathcal F^{\rm op}_h$. Then
\begin{equation}\label{eq:dual-theta-F-polynomial}
 \vartheta_n^\vee=z^n\mathcal F^{\rm op}_{rB_{V,U}}\bigl((z^{q_u^\bullet})_{u\in U}\bigr),
\end{equation}
where $z^\alpha$ is the Laurent monomial of exponent $\alpha\in N^\bullet$.
This identity requires no reddening. Under reddening every $\vartheta_n^\vee$ is a Laurent
polynomial in every seed with frozen variables inverted.
\end{lemma}

\begin{proof}
First omit the isolated vertices. For the matrix calculation in this proof we use columns for
all lattice coordinates. In the basis $((d_a/\ell)e_a^*)_{a\in V}$ of $N^\bullet$ and its dual basis
of $M^\bullet$, the dual exponent and normal matrices are $E_U$ and $B_{V,U}$, respectively,
where $E_U:\mathbb Z^U\hookrightarrow\mathbb Z^V$ is coordinate inclusion. Indeed the $a$th
coordinate of $p_u^\bullet$ is $-d_a b_{ua}/d_u=b_{au}$. Consider the lattice embedding
\[ \iota:\mathbb Z^V\longrightarrow\mathbb Z^U\oplus\mathbb Z^V,\qquad t\longmapsto(B_{V,U}^{\mathsf T}t,t). \]
It is a linear morphism to the seed datum
\[ \widehat P=\binom{B_{U,U}^{\mathsf T}}{E_U},\qquad \widehat Q=\binom{I_U}{0}, \]
since $\iota E_U=\widehat P$ and $\iota^{\mathsf T}\widehat Q=B_{V,U}$.
This is the principal-coefficient seed of the opposite mutable pattern with additional independent
frozen Laurent variables. Its mutable exchange matrix in the column convention is
$B_{U,U}^{\mathsf T}=-\widetilde B_{U,U}$, and its weight matrix in the convention
of~\cite{CMMM} is $\ell D_U^{-1}$.

The positive-chamber identity in~\cite[Theorem~4.9 and equation~(21)]{CMMM} sends
$\vartheta_n^\vee$ to the theta function of index $\iota r^{\mathsf T}$ even if the source has
no full-dimensional positive chamber. The mutable degree is $(rB_{V,U})^{\mathsf T}$.
The $u$th argument of the principal series has monomial exponent
$\widehat P e_u=\iota E_U e_u$. Thus each monomial in this expansion lies in the image of
$\iota$. Pulling back replaces this argument by $y_u z^{q_u^\bullet}$, where $y_u$ denotes
the auxiliary scattering coefficient. This calculation holds coefficientwise because the
principal frozen coordinates distinguish the exponent vectors. For a finite opposite theta
function we may set $y_u=1$, giving \eqref{eq:dual-theta-F-polynomial}.
An isolated zero column contributes a Laurent monomial on the dual side and zero to the
corresponding coordinate of $rB_{V,U}$, so the same formula includes that factor.
Replacing each principal coefficient by its inverse identifies this principal seed with the
opposite of the original principal seed, apart from the independent Laurent variables. Under
reddening finiteness therefore follows from Proposition~\ref{prop:opposite}.
\end{proof}

Cheung, Magee, Mandel and Muller characterize regular theta functions on a partial
compactification by their boundary valuations~\cite[Corollary~1.2]{CMMM}. For each
frozen vertex $f$ these valuations are determined by one opposite $F$-polynomial.
When $\mathcal F^{\rm op}_{B_{f,U}}$ is finite, define
\[ A_f=\{d_f^{-1}\nu D_U:\nu\in\supp\mathcal F^{\rm op}_{B_{f,U}}\},\qquad \mathcal P_f=\operatorname{conv}(A_f)\subseteq\mathbb R_{\ge0}^U. \]
We call $\mathcal P_f$ the \emph{boundary polytope} at $f$. Its defining set $A_f$ contains $0$.

\begin{corollary}\label{cor:regular-theta-cone}
Under mutable reddening, the $g$-vectors of the regular theta functions in any seed are precisely
the lattice points of the rational polyhedral cone
\[ \mathcal C^+=\{(p,q)\in M_{\mathbb R}:q_f+p\cdot c\ge0\text{ for all }f\in F,\ c\in\mathcal P_f\}, \]
where $M_{\mathbb R}=M\otimes_{\mathbb Z}\mathbb R$ and the dot pairs mutable coordinates.

Without reddening, fix $F_0\subseteq F$. If $\mathcal F^{\rm op}_{B_{f,U}}$ is finite for
each $f\in F_0$, the same inequalities for $f\in F_0$ characterize those finite theta functions
that belong to $\mathcal U_{F_0}$. This hypothesis holds if every $f\in F_0$ is source-reachable.
\end{corollary}

\begin{proof}
Write $n_f=(d_f/\ell)e_f^*$. By \eqref{eq:dual-theta-F-polynomial}, the exponent support
of $\vartheta_{n_f}^\vee$ is $(d_f/\ell)(e_f^*+A_f)$, where we extend each element of $A_f$
by zero on the frozen vertices. For a finite theta function of index $(p,q)$, reciprocity
in direction $n_f$ therefore gives
\[ \operatorname{ord}_{x_f}(\vartheta_{(p,q)})=(\ell/d_f)\operatorname{val}_{(p,q)}(\vartheta_{n_f}^\vee)=q_f+\min_{c\in\mathcal P_f}p\cdot c. \]
Apply the frozen valuation criterion in Lemma~\ref{lem:restriction}. Under reddening all the
required theta functions are finite. More generally, for a source-reachable $f$, the row
$B_{f,U}$ mutates as a $g$-vector for the opposite pattern and becomes nonnegative in a
source-optimizing seed. Its opposite theta function is thus a cluster monomial. For the
optimized-seed criterion with principal coefficients, see~\cite[Lemma~9.10(3)]{GHKK}.
\end{proof}

\subsection{Boundary polytopes and closure under raising}
\label{sec:direct-tropical-closure}

We continue under the reddening hypothesis. The Newton polytope of
$\vartheta_{e_f^*}^\vee$ is $e_f^*+\mathcal P_f$. Indeed, $e_f^*=(\ell/d_f)n_f$,
and the tropical valuation of a theta function is homogeneous in its index
by~\cite[Lemma~2.9]{CMMM}. For a mutable $g$-vector $p$, the least frozen
coordinate needed for regularity at $f$ is
\[ \beta_f(p)=-\operatorname{val}_{e_f^*}(\vartheta_{(p,0)})=\max_{c\in\mathcal P_f}(-p\cdot c). \]

\begin{lemma}\label{lem:integral-boundary-polytope}
Every vertex of $\mathcal P_f$ belongs to $\mathbb Z_{\geq0}^U$. Thus the regular cone is defined by
the integral inequalities
\[ g_f+g_U\cdot c\geq0\qquad(f\in F,\ c\in\operatorname{Vert}(\mathcal P_f)). \]
\end{lemma}

\begin{proof}
The support function $h_{\mathcal P_f}(w)=\max_{c\in\mathcal P_f} w\cdot c$ takes integral values on
$\mathbb Z^U$, since reciprocity gives
\[ h_{\mathcal P_f}(w)=-\operatorname{ord}_{x_f}(\vartheta_{(-w,0)}). \]
For a vertex $c$ choose an integral $w$ at which $c$ is the unique maximizer. Such a $w$ exists
because $\mathcal P_f$ is rational. For every sufficiently large positive integer $k$, the vectors
$kw+e_u$, $u\in U$, also have unique maximizer $c$. Hence $c_u=h_{\mathcal P_f}(kw+e_u)-k h_{\mathcal
P_f}(w)$ is an integer. Each $c_u$ is nonnegative by the description of $A_f$. Testing a linear
inequality on the vertices suffices, which gives the formula for $\mathcal C^+$.
\end{proof}

\begin{theorem}\label{thm:direct-tropical-closure}\label{cor:real-maximal-retraction}
In a sink-optimizing seed for $i$, let $m_U=-B_{i,U}$, $m_F=0$ and $v=m-e_i$. Then
\[ g+sv\in\mathcal C^+\qquad(g\in\mathcal C^+,\ 0\le s\le g_i,\ s\in\mathbb R). \]
The linear map $g\mapsto g+g_iv$ retracts $\mathcal C^+$ onto $\mathcal C^+\cap\{g_i=0\}$. If $g$ and
$s$ are integral, $g+sv$ indexes a regular theta function.
\end{theorem}

\begin{proof}
The opposite mutable degree defining $A_i$ is $-m_U$. Freeze the variables indexed by
$J=\{u\in U:m_u>0\}$ in the opposite principal-coefficient seed. The degree is now supported on
frozen variables, so its theta function is a Laurent monomial. By Qin's freezing
theorem~\cite[Theorem~5.2]{QinFreeze}, the specialization of $\mathcal F^{\rm op}_{-m_U}$
at $y_u=0$ for $u\in J$ equals $1$. Consequently each nonzero $c\in A_i$ has $c_u>0$
for some $u\in J$, so $m_U\cdot c>0$. At a nonzero vertex of $\mathcal P_i$, integrality
from Lemma~\ref{lem:integral-boundary-polytope} strengthens this to $m_U\cdot c\ge1$.

For $c\in\operatorname{Vert}(\mathcal P_f)$, translation by $sv$ changes $g_f+g_U\cdot c$ by $s(m_U\cdot c-\delta_{if})$. This change is nonnegative
except at $f=i$, $c=0$, where the new inequality is $g_i-s\ge0$. This proves the first assertion. At
$s=g_i$ the $i$th coordinate vanishes, and the map fixes every point with $g_i=0$. The assertion about
integral points follows from Corollary~\ref{cor:regular-theta-cone}.
\end{proof}

\begin{corollary}\label{prop:tropical-inverse-length}
In the same optimizing seed, let $\mathcal N=\{e_f^*+c:f\in F,\ c\in\operatorname{Vert}(\mathcal P_f)\}$ and
$a_n=\langle v,n\rangle$. For $g\in M\cap\mathcal C^+$ the number of successive translations by $-v$
that stay in $\mathcal C^+$ is
\[ \sup\{t\in\mathbb Z_{\ge0}:g-tv\in\mathcal C^+\}=\min_{\substack{n\in\mathcal N\\a_n>0}}\left\lfloor\frac{\langle g,n\rangle}{a_n}\right\rfloor, \]
with minimum $+\infty$ if the indexing set is empty.
\end{corollary}

\begin{proof}
For $t\geq0$, each normal $n$ with $a_n\le0$ gives $\langle g-tv,n\rangle\ge\langle g,n\rangle\ge0$.
Each normal with $a_n>0$ gives the upper bound $t\le\langle g,n\rangle/a_n$. The integral values of $t$
satisfying these bounds form the required interval.
\end{proof}

\subsection{Intrinsic boundary operators}
\label{sec:tropical-crystals}

For a mutation word $w$, the tropical coordinate change $\Phi_w$ of
Section~\ref{sec:theta-package} identifies the regular theta indices in the two seeds.
We write $0_{\rm cr}$ for the value of an undefined crystal operator. The lattice origin
indexes the theta function $1$.

\begin{lemma}\label{lem:tropical-source-domain}
If a mutation word $w_f$ reaches a source-optimizing seed for $f$, then
$\operatorname{ord}_{x_f}(\vartheta_g)=(\Phi_{w_f}g)_f$. If such a word exists for every $f\in F$, then
the regular theta indices in the starting seed $t$ are
\[ \mathcal B_\theta^+(t)=\{g\in\mathbb Z^V:(\Phi_{w_f}g)_f\geq0\text{ for all }f\in F\}. \]
\end{lemma}

\begin{proof}
In the source-optimizing seed, $\widetilde b_{fu}=(d_u/d_f)b_{fu}\geq0$ for every $u\in U$. Each monomial
in the pointed expansion has exponent $\Phi_{w_f}g-\nu B_{U,V}$ for some $\nu\in\mathbb N^U$, and the
initial monomial occurs. Thus the least $x_f$-exponent is $(\Phi_{w_f}g)_f$. Apply the frozen valuation
criterion of Lemma~\ref{lem:restriction}.
\end{proof}

Choose a mutation word from a reference seed to a sink-optimizing seed for $i$, and let $\Phi_i$ be its
tropical coordinate change. In the optimizing seed write $M_i=x^{m_i}$ and $v_i=m_i-e_i$. For a regular
theta index $g$ write $a=\Phi_i g$. Define the \emph{raising operator} and its string function by
\[ \rho_i(g)=a_i,\qquad r_i(g)=\begin{cases}\Phi_i^{-1}(a+v_i),&a_i>0,\\0_{\rm cr},&a_i=0.\end{cases} \]
Define the \emph{lowering operator} by $l_i(g)=\Phi_i^{-1}(a-v_i)$ if $a-v_i$ is regular in the optimizing
seed, and $l_i(g)=0_{\rm cr}$ otherwise.

\begin{theorem}\label{thm:tropical-boundary-operators}
The operators $r_i,l_i$ and the function $\rho_i$ are independent of the optimizing seed and
the mutation word. Changes of seed coordinates intertwine the operators and preserve $\rho_i$.
The operators are partial inverses, and
\[ \rho_i(g)=\max\{n\geq0:r_i^n(g)\neq0_{\rm cr}\}. \]
In particular, $\rho_i$ decreases by one under $r_i$ and increases by one under $l_i$ whenever the operator is defined.
\end{theorem}

\begin{proof}
Fix an optimizing seed and let $n=a_i$. Theorem~\ref{thm:direct-tropical-closure} gives precisely $n$
successive raising steps. Translation is injective and has the stated partial inverse.

Let $p=\Phi_i^{-1}(a+nv_i)$. By Proposition~\ref{degree}, freezing
$J=\{u\in U:(m_i)_u>0\}$ gives the part $\vartheta_g^0$ of highest
$x_i$-degree $n$ in $\vartheta_g$.
The theta function $\vartheta_p$ is regular and its highest $x_i$-degree is zero,
so freezing leaves it unchanged. The indices $a+nv_i$ and $a$ differ only on
variables that are frozen after this operation. Translation by $nv_i$ therefore
multiplies the frozen theta function by $x^{nv_i}$. Differentiating $n$ times gives
\[ R_i^{(n)}\vartheta_g=x^{nv_i}\vartheta_g^0=\vartheta_p,\qquad \deg_{R_i}\vartheta_g=n, \]
where $R_i^{(n)}=R_i^n/n!$ and $\deg_{R_i}$ is the greatest order of a nonzero derivative
under $R_i$.

Since $R_i$ is independent of the optimizing seed and the theta functions are linearly independent, $n$ and the
index $p$ are intrinsic. For $n>0$, any choice of optimizing seed gives a first raise of length $n-1$
whose maximal raise is $p$. Among indices of length $n-1$, maximal raising is injective, since in any one
optimizing seed it is translation by $(n-1)v_i$. This determines $r_i(g)$ independently of the choice. Its
partial inverse is then independent of that choice as well. All these statements concern tropical points, and
so commute with changes of seed coordinates.
\end{proof}

\begin{corollary}\label{cor:tropical-maximal-raising}
The \emph{maximal raising operator} $P_i(g)=r_i^{\rho_i(g)}g$ is an idempotent map onto $\rho_i^{-1}(0)$.
If $a=\Phi_i g$, then
\[ P_i(g)=\Phi_i^{-1}(a+a_iv_i),\qquad R_i^{(\rho_i(g))}\vartheta_g=\vartheta_{P_i(g)}. \]
\end{corollary}

\begin{proof}
Iterate the translation in an optimizing seed and apply the divided-power identity in the preceding proof.
\end{proof}

The sink-reachable vertices for $-B$ are the source-reachable vertices for $B$.
Under mutable reddening, Proposition~\ref{prop:opposite} identifies their regular theta functions, and
Proposition~\ref{prop:theta-opposite-label} relates the indices in the two seeds. Applying the preceding
construction to $-B$ therefore gives operators $r_j^\star$ and string functions $\rho_j^\star$ on
$\mathcal B_\theta^+$. The raising length $\rho_j^\star$ is the $j$th pointed coordinate in a
sink-optimizing seed for $-B$. In general it differs from the order of vanishing along $x_j=0$ in
Lemma~\ref{lem:tropical-source-domain}. For exact boundary pairs, Section~\ref{sec:cs-normality} identifies
$r_i$ and its partner $r_{\sigma(i)}^\star$ with the raising and lowering operators of a seminormal theta
crystal.

\subsection{Compatible weights}
\label{sec:compatible-weights}

Let $I$ be a set of sink-reachable frozen vertices and $C$ its Cartan matrix. In a reference seed let
\[ q_i=g(M_i)-e_i,\qquad L_\mathbb Q=\mathbb Q^V/\operatorname{row}_{\mathbb Q}(B_{U,V}), \]
where the denominator is the rational span of the mutable exchange rows. A \emph{compatible grading}
is a linear functional on $\mathbb Q^V$ vanishing on this span, or equivalently a functional on
$L_\mathbb Q$. The exchange relations are homogeneous for such a grading, which therefore assigns
degrees to all seed variables. The two linear branches of tropical mutation give the same degree
because their difference is a multiple of an exchange row.

We call a family $(w_j)_{j\in I}$ of compatible gradings \emph{adapted} if $w_j(q_i)=c_{ji}$ for all $i,j$.
Define $\operatorname{wt}_j(g)=w_j(g)$ and $\lambda_j(g)=\rho_j(g)+\operatorname{wt}_j(g)$. The family is
integral if every $w_j$ takes integral values on $\mathbb Z^V$.

\begin{corollary}\label{cor:upper-before-pairs}
For an adapted integral family, $(r_i,l_i,\rho_i,\lambda_i,\operatorname{wt}_i)_{i\in I}$ defines an upper
seminormal crystal on $\mathcal B_\theta^+$, with weights given in simple coroot coordinates.
For an adapted rational family the same formulas satisfy the rational version of the crystal
axioms in~\cite[Section~5.2]{FeiCrystal}.
\end{corollary}

\begin{proof}
All exponents of a theta function differ by sums of exchange vectors, so every theta function is homogeneous
for each compatible grading. In an optimizing seed the degree of the derivation $R_i$ for $w_j$ is
$w_j(q_i)=c_{ji}$. Translation by $v_i$ has the same degree. Thus $\operatorname{wt}_j(r_i
g)=\operatorname{wt}_j(g)+c_{ji}$ when $r_i g$ is defined. The partial inverse and raising-length axioms
follow from Theorem~\ref{thm:tropical-boundary-operators}. By definition
$\lambda_i=\rho_i+\operatorname{wt}_i$ and $\lambda_i(r_i g)=\lambda_i(g)-1+c_{ii}=\lambda_i(g)+1$.
\end{proof}

\begin{lemma}\label{lem:tropical-adapted-weights}
Let $Q:\mathbb Q^I\to L_\mathbb Q$ send the $i$th coordinate vector to the class $[q_i]$. Adapted
rational weights exist if and only if $\ker Q\subseteq\ker C$. When they exist, the space of choices is an
affine space over $\operatorname{Hom}_{\mathbb Q}(L_\mathbb Q/\operatorname{im}Q,\mathbb Q^I)$.
\end{lemma}

\begin{proof}
An adapted family is a map $W:L_\mathbb Q\to\mathbb Q^I$ satisfying $WQ=C$. The kernel inclusion is
precisely the condition that the assignment $W(Qx)=Cx$ be well defined on $\operatorname{im}Q$. Any such
map extends linearly to $L_\mathbb Q$, and the difference of two extensions factors through $L_\mathbb
Q/\operatorname{im}Q$.
\end{proof}

\begin{proposition}\label{prop:automatic-rational-weights}
Let $D_I=\operatorname{diag}(d_i:i\in I)$. The subspace $\ker Q$ is totally isotropic for the symmetric
form with matrix $D_I C$. Adapted rational weights exist if $D_I C$ is positive semidefinite, in
particular if every component of $C$ has finite or affine type. In finite type the classes $[q_i]$ are
linearly independent. Adapted rational weights also exist whenever $|I|\leq2$. These assertions hold without
the reddening hypothesis.
\end{proposition}

\begin{proof}
By Section~\ref{sec:boundary-actions}, $g(M_i)=-B_{i,V}+\zeta_i$, $\zeta_{ii}=0$, and
$a_{ij}=\zeta_{ji}+(d_j/d_i)\zeta_{ij}$ for $i\neq j$. For $t=(t_i)_{i\in I}\in\ker Q$, choose scalars
$v_u$ with $\sum_i t_iq_i=\sum_u v_u B_{u,V}$. Form the row vector $h$ with coordinates $v_u$ on
$U$, $t_i$ on $I$, and zero elsewhere. Then $hB=\sum_i t_i(\zeta_i-e_i)$. Since $BD$ is
skew-symmetric,
\[ 0=hBDh^{\mathsf T}=\sum_{i,j\in I}d_jt_it_j(\zeta_{ij}-\delta_{ij})=-\frac12\sum_{i,j\in I}d_i c_{ij}t_it_j. \]
Polarization shows that the form vanishes on $\ker Q\times\ker Q$. If $D_I C$ is positive semidefinite,
all isotropic vectors lie in its radical, so $\ker Q\subseteq\ker C$. Apply
Lemma~\ref{lem:tropical-adapted-weights}. In the positive definite case $\ker Q=0$.

For a connected two-vertex diagram, write $C=\left(\begin{smallmatrix}2&-a\\-b&2\end{smallmatrix}\right)$ with
$a,b>0$. If $ab\leq4$, the symmetrization is positive semidefinite. If $ab>4$, a nonzero rational
isotropic vector would force $ab(ab-4)=(ab-2)^2-4$ to be a square in $\mathbb Q$ and hence in $\mathbb
Z$. This integer lies strictly between $(ab-3)^2$ and $(ab-2)^2$. Thus $\ker Q=0$ in this case as well.
In the disconnected two-vertex case the form is positive definite.
\end{proof}

For a subgroup $H$ of a free abelian group $G$, write $\operatorname{sat}_G H=(H\otimes\mathbb Q)\cap G$
for its saturation. Let $\overline G$ be the quotient of $\mathbb Z^V$ by the saturation of the integral span of the
mutable exchange rows, and let $L=\sum_{i\in I}\mathbb Z[q_i]\subseteq\overline G$. If rational adapted weights
exist, the assignment $[q_i]\mapsto Ce_i$ defines a homomorphism $L\to\mathbb Z^I$. It extends to $\overline G$
precisely when its rational extension takes integral values on $\operatorname{sat}_{\overline G} L$,
since this saturated subgroup is a direct summand. Equivalently, in a Smith basis in which
$L$ is generated by $s_a u_a$ for $1\le a\le\operatorname{rank} L$, the image of $s_a u_a$
must be divisible by $s_a$ in $\mathbb Z^I$ for every $a$.

In an upper seminormal crystal, $\rho_i$ counts the raising steps. Before an exact source partner is chosen,
$\lambda_i$ may be negative and may differ from the number of lowering steps.
Corollary~\ref{prop:tropical-inverse-length} gives that number, which may be infinite.

\section{Tropical DT duality and exact boundary pairs}
\label{sec:mutable-tropical-boundary-pairing}

In the setting of quivers with potential, $\tau$-exactness pairs two
boundary representations by Auslander--Reiten translation~\cite[Section~4]{FeiCrystal}.
We give a criterion on the exchange matrix using two principal-coefficient
$F$-polynomials. Theta reciprocity gives a second form of this criterion
in terms of the tropical Donaldson--Thomas transformation when the mutable
pattern admits a reddening sequence.

For a frozen vertex $j$, write $\mathbf a_j=B_{j,U}$. If $a=\mathbf a_j$ in a given
seed, mutation at $k\in U$ gives
\[ a'_k=-a_k,\qquad a'_u=a_u+[b_{ku}]_+[a_k]_+-[-b_{ku}]_+[-a_k]_+\quad(u\ne k). \]
Thus each $\mathbf a_j$ mutates as the negative of a mutable $g$-vector.

\subsection{Tropical \texorpdfstring{\ensuremath{F}}{F}-polynomials and frozen coordinates}

In a fixed seed, the \emph{projective weight} of a finite theta function
with $g$-vector $g$ is $b=-g_U$. Write $F_b$ for its
principal-coefficient $F$-polynomial. This notation is unambiguous
because changing $g_F$ multiplies the theta function by a frozen Laurent
monomial. The weight $b$ is \emph{reachable} if it is the projective
weight of a monomial in the mutable cluster variables of some seed.

If $b$ is reachable, $F_b$ has a componentwise greatest exponent $f_b$ with
coefficient $1$. By Proposition~\ref{prop:theta-opposite-label}, the corresponding
mutable cluster monomial $P$ has codegree
\[ \operatorname{codeg}P=g(P)-f_bB_{U,V}. \]
Under reddening the same assertions hold for every integral $b$ and every theta
function of projective weight $b$.

For $a\in\mathbb R^U$ and finite $F_b$, define
\[ \mathsf E(a,b)=\max_{\nu\in\supp F_b}(-aD_U\nu^{\mathsf T}). \]
When $f_b$ exists, also define
\[ \mathsf H(a,b)=aD_U f_b^{\mathsf T}+\mathsf E(a,b). \]
Writing $\Newt(F_b)$ for the convex hull of its exponent support, these are the support functions of
$-\Newt(F_b)$ and
$f_b-\Newt(F_b)$, respectively, evaluated at $aD_U$. Both polytopes
contain the origin, so their support functions are nonnegative.

\begin{lemma}\label{prop:intrinsic-boundary-reconstruction}
Let $(p,q)\in\mathbb Z^U\oplus\mathbb Z^F$ index a finite theta function in the reference seed.
For $j\in F$, write $\nu_j$ for the order along $x_j=0$. Then
\begin{equation}\label{eq:theta-frozen-valuation-pairing}
 \nu_j(\vartheta_{(p,q)})=q_j-\frac{\mathsf E(\mathbf a_j,-p)}{d_j}.
\end{equation}
In particular, if $P$ is a mutable cluster monomial of projective weight $b$, then
\[ g(P)_j=\frac{\mathsf E(\mathbf a_j,b)}{d_j},\qquad \operatorname{codeg}(P)_j=\frac{\mathsf H(\mathbf a_j,b)}{d_j}. \]
\end{lemma}

\begin{proof}
A term of $F_{-p}$ with exponent $\alpha$ contributes $x_j$-exponent
$q_j-\sum_{u\in U}\alpha_u b_{uj}=q_j+d_j^{-1}\mathbf a_jD_U\alpha^{\mathsf T}$.
Positivity prevents cancellation under specialization, so the minimum of these
exponents gives \eqref{eq:theta-frozen-valuation-pairing}. A mutable cluster monomial
has order zero in its own seed, hence in every seed by Lemma~\ref{lem:restriction}.
This gives $g(P)_j$. Proposition~\ref{prop:theta-opposite-label} then gives the codegree.
\end{proof}

Let $i$ be sink-reachable and $k$ source-reachable. Write
$b_k=-g(M_k^\star)_U$ and $c_i=\operatorname{codeg}(M_i)_U$.
The boundary monomial formula and its opposite give
$g(M_i)_U=-\mathbf a_i$ and $\operatorname{codeg}(M_k^\star)_U=\mathbf a_k$.
Consequently, in every seed,
\[ c_i=-\mathbf a_i-f_{\mathbf a_i}B_{U,U},\qquad \mathbf a_k=-b_k-f_{b_k}B_{U,U}. \]
The vertices $(i,k)$ form an \emph{exact boundary pair} if
$\operatorname{codeg}(M_i)+g(M_k^\star)=e_i+e_k$.
The two vertices may coincide.

\begin{proposition}\label{prop:exact-pair-criterion}
The pair $(i,k)$ is exact if and only if $c_i=b_k$ and
\[ \mathsf H(\mathbf a_j,\mathbf a_i)+\mathsf E(\mathbf a_j,b_k)=d_j(\delta_{ij}+\delta_{kj})\qquad(j\in F). \]
The criterion holds in any seed, regardless of the rank of the extended exchange matrix.
Each sink-reachable vertex has at most one exact source partner, and each source-reachable
vertex has at most one exact sink partner.
\end{proposition}

\begin{proof}
The negative of a $g$-vector and a codegree obey the same tropical
mutation rule. Translation by a vector supported on frozen indices
commutes with this rule. Hence exactness in one seed implies exactness
in every seed. The mutable coordinates of the defining identity give
$c_i=b_k$, and its frozen coordinates follow from
Lemma~\ref{prop:intrinsic-boundary-reconstruction} applied to $M_i$ and $M_k^\star$.

For fixed $i$, substituting $b_k=c_i$ makes the left side independent of the choice of $k$.
The values $\delta_{kj}$ on the right determine $k$. Passing to $-B$ exchanges degrees and
codegrees of cluster monomials (Proposition~\ref{prop:theta-opposite-label}), so the same
argument gives uniqueness on the source side.
\end{proof}

\subsection{Mutable DT duality and the exact-pair criterion}\label{sec:two-H-criterion}

To define the transformation $T$, suppose first that the mutable pattern admits a reddening
sequence. The bijection from degrees to codegrees in Proposition~\ref{prop:theta-opposite-label}
commutes with translation in the frozen coordinates. It therefore
induces a bijection on mutable degrees. In projective coordinates, define
the \emph{mutable tropical DT transformation} $T$ by its inverse
\[ T^{-1}(b)=-b-f_bB_{U,U}. \]
For $a\geq0$, the theta function of degree $(a,0)$ is a cluster
monomial in the reference seed, so $F_{-a}=1$ and $T(a)=-a$.
Our $T^{-1}$ is the action of the localized DT twist in projective
coordinates. Indeed, the twist sends a pointed degree $g$ to
$-\operatorname{codeg}(\vartheta_g)$. For the boundary monomials
this gives $b_k=T\mathbf a_k$ and $c_i=T^{-1}\mathbf a_i$.

\begin{theorem}\label{thm:tropical-dt-duality}
Let $a,b\in\mathbb Z^U$, and write $\mathsf E^{\rm op}$ for the support function defined
from the opposite mutable pattern. If the principal theta functions of mutable degrees
$-b$ in the original pattern and $a$ in the opposite pattern are finite, then
\[ \mathsf E(a,b)=\mathsf E^{\rm op}(-b,-a). \]
For the corresponding formal principal series, the same equality holds when both directional
support suprema are finite. Under reddening, for all $a,b\in\mathbb Z^U$ it gives
$\mathsf E(a,b)=\mathsf H(b,Ta)$.
\end{theorem}

\begin{proof}
Work in the principal-coefficient seed of the mutable pattern and denote the frozen copy
of $u$ by $u'$. Thus $B_{u',U}=e_u$ and $d_{u'}=d_u$. Choose a common multiple $\ell$ of
the $d_u$. For $g=(-b,0)$ and $n=\ell^{-1}\sum_u d_ua_ue_{u'}^*$, the pointed expansion gives
\[ \operatorname{val}_n(\vartheta_g)=\ell^{-1}\min_{\nu\in\supp F_b}aD_U\nu^{\mathsf T} =-\ell^{-1}\mathsf E(a,b). \]
The coordinates of $n$ in the basis $((d_j/\ell)e_j^*)_{j\in V}$ are $(0,a)$.
Its opposite mutable degree in \eqref{eq:dual-theta-F-polynomial} is therefore $a$.
Since $\langle g,n\rangle=0$ and $\langle g,q_u^\bullet\rangle=-b_ud_u/\ell$, that formula gives
\[
 \operatorname{val}_g(\vartheta_n^\vee)
 =-\ell^{-1}\max_{\nu\in\supp\mathcal F^{\rm op}_a} bD_U\nu^{\mathsf T}
 =-\ell^{-1}\mathsf E^{\rm op}(-b,-a).
\]
Theta reciprocity equates the two valuations~\cite[Claim~4.16 and Theorem~5.19]{CMMM}.
For formal principal series, keep the auxiliary scattering coefficients on both sides with
valuation zero. The coefficientwise identity in the proof of Lemma~\ref{lem:chiral-dual-finiteness}
expresses these valuations as the negatives of the respective support suprema divided by $\ell$.
For integral tropical points the ordinary and rational broken-line valuations agree~\cite[Corollary~3.2]{CMMM}, and reciprocity
applies whenever both suprema are finite.

Under reddening, the theta function of degree $(-Ta,0)$ has mutable codegree
$T^{-1}(Ta)=a$. Proposition~\ref{prop:theta-opposite-label} therefore gives
$\mathcal F^{\rm op}_a(Y)=Y^{f_{Ta}}F_{Ta}(Y^{-1})$. Its support has maximum
$\mathsf H(b,Ta)$ in direction $bD_U$.
\end{proof}

\begin{corollary}\label{cor:tropical-lemma-429}
Let $i$ be sink-reachable and $k$ source-reachable.
Under reddening, $(i,k)$ is an exact boundary pair if and only if
$T^{-1}\mathbf a_i=T\mathbf a_k$ and
\[ \mathsf H(\mathbf a_j,\mathbf a_i)+\mathsf H(T^{-1}\mathbf a_i,T\mathbf a_j)=d_j(\delta_{ij}+\delta_{kj})\qquad(j\in F). \]
If every frozen vertex is source-reachable, the same test holds without reddening upon substituting
$c_i=\operatorname{codeg}(M_i)_U$ for $T^{-1}\mathbf a_i$ and
$b_j=-g(M_j^\star)_U$ for $T\mathbf a_j$.
\end{corollary}

\begin{proof}
In Proposition~\ref{prop:exact-pair-criterion}, substitute
$c_i=T^{-1}\mathbf a_i$ and $b_k=T\mathbf a_k$. When these two weights agree,
Theorem~\ref{thm:tropical-dt-duality} gives
$\mathsf E(\mathbf a_j,b_k)=\mathsf H(T^{-1}\mathbf a_i,T\mathbf a_j)$.

For a source-reachable $j$, the mutable codegree of $M_j^\star$ is $\mathbf a_j$.
Proposition~\ref{prop:theta-opposite-label} gives
$\mathcal F^{\rm op}_{\mathbf a_j}(Y)=Y^{f_{b_j}}F_{b_j}(Y^{-1})$ for this cluster monomial.
The first assertion of Theorem~\ref{thm:tropical-dt-duality} now gives
$\mathsf E(\mathbf a_j,b_k)=\mathsf H(b_k,b_j)$ without reddening.
\end{proof}

\subsection{Adding frozen vertices}\label{sec:spectator-cones}

Fix the mutable pattern, its symmetrizer $D_U$, and a pair $(i,k)$
with $c_i=b_k$. Write $F_i=F_{\mathbf a_i}$, $G_k=F_{b_k}$, and $f_i=f_{\mathbf a_i}$.
The \emph{admissible coefficient cone} for $(i,k)$ is the closed
rational polyhedral cone
\[
 \mathcal C_{i,k}=\left\{a\in\mathbb R^U:
 \begin{aligned}
 aD_U(f_i-\nu)^{\mathsf T}&\leq0 &&(\nu\in\supp F_i),\\
 aD_U\mu^{\mathsf T}&\geq0 &&(\mu\in\supp G_k)
 \end{aligned}\right\}.
\]

\begin{proposition}\label{prop:spectator-cone}
Suppose $(i,k)$ is exact. Extend the seed by frozen vertices, keeping
the exchange entries and symmetrizing weights on the original vertices.
The pair remains exact if and only if $\mathbf a_j=B_{j,U}\in\mathcal C_{i,k}$
for each new vertex $j$. A family of exact pairs is preserved if and
only if each $\mathbf a_j$ lies in the intersection of their cones.
\end{proposition}

\begin{proof}
Mutation of $\mathbf a_i$ or $\mathbf a_k$ involves only that vector and the principal
matrix, so the original optimizing sequences still apply.
The two boundary weights and their principal-coefficient
$F$-polynomials are therefore unchanged, as are the exactness
equations at the original vertices. At a new vertex with coefficient
vector $a$, Proposition~\ref{prop:exact-pair-criterion} requires
$\mathsf H(a,\mathbf a_i)+\mathsf E(a,b_k)=0$. Both terms are nonnegative.
By their definitions, they vanish precisely when
$a\in\mathcal C_{i,k}$. Applying this criterion to each pair proves
the last assertion.
\end{proof}

Every integral $a\in\mathcal C_{i,k}$ occurs in such an extension.
Choose $d_j=1$, $B_{j,U}=a$ and $B_{U,j}=-D_Ua^{\mathsf T}$, and
set all new entries between frozen vertices to zero. The enlarged
matrix $BD$ is skew-symmetric.

\subsection{Comparison with boundary representations}
\label{sec:exact-versus-tau}

Consider a reference ice quiver with potential as
in~\cite[Construction~2.5]{FeiCrystal}. In particular, there are no
arrows between frozen vertices in the reference seed, and we use the
full quiver with potential under mutation. Write $E_i$ and $E_j^\star$ for the boundary
and dual boundary representations. For a finite-dimensional decorated representation $L$, let
$\delta(L)$ and $\check\delta(L)$ be its projective and injective weights, computed from the
Betti numbers in~\cite[(1.3)--(1.5)]{FeiCrystal}. The underlying theories of mutation and
presentations are due to Derksen--Weyman--Zelevinsky and Derksen--Fei~\cite{DWZ1,DF}. The relation between presentations and
tropical $F$-polynomials is developed in~\cite{FeiTropical}.

\begin{proposition}\label{prop:exact-iff-tau}
Let $i$ be reachable and $j$ dually reachable in the sense of~\cite[Definition~4.7]{FeiCrystal}.
Then $(i,j)$ is exact if and only if $-\check\delta(E_i)=\delta(E_j^\star)$.
If the full Jacobian algebra is finite-dimensional, this is equivalent to
$\tau^{-1}E_i\cong E_j^\star$, where $\tau$ is the Auslander--Reiten translation on its
decorated representations.
\end{proposition}

\begin{proof}
Reachability gives a seed in which $E_i$ is simple and $i$ is sink-optimizing.
In that seed write $M_i=x^{m_i}$. No arrow from a frozen vertex enters $i$,
so the injective Betti numbers give
$-\check\delta(E_i)=m_i-e_i=\operatorname{codeg}(M_i)-e_i$.
Dually, in a seed where $E_j^\star$ is simple, its projective weight is
$\delta(E_j^\star)=e_j-g(M_j^\star)$~\cite[Corollary~4.6 and Lemma~4.19]{FeiCrystal}.
The boundary representations are rigid, so both signed weights obey projective-weight
mutation~\cite[Lemmas~1.5 and~4.3]{FeiCrystal}. The codegree and the negative $g$-vector
obey the same rule. Adding a frozen coordinate vector commutes with mutation because it
leaves the mutated coordinate unchanged. Thus the two formulas hold in every seed, where
equality of the weights is exactly $\operatorname{codeg}(M_i)+g(M_j^\star)=e_i+e_j$.

For a finite-dimensional full Jacobian algebra, $\tau^{-1}E_i$ has projective
weight $-\check\delta(E_i)$~\cite[Section~1.1]{FeiCrystal}. Both presentations are rigid,
so equality of their weights is equivalent to isomorphism~\cite{DF}.
Compare~\cite[Lemma~4.29]{FeiCrystal}.
\end{proof}

For skew-symmetrizable matrices, related formulas hold for good
Jacobi-finite nondegenerate ramified quivers with potential. If
mutation takes the first decorated representation to one with zero
ordinary part, tropical $F$-polynomials compute the Hom and
$E$-invariants of the pair~\cite[Proposition~B.1]{FeiRamified}.
For a general presentation, the corresponding formula may require a
positive multiple of its weight~\cite[Remark~B.2]{FeiRamified}. A
categorical extension of Proposition~\ref{prop:exact-iff-tau} would
also require a comparison of the full and mutable boundary representations.

\section{Primitive theta lifts and changes of coefficients}
\label{sec:theta-relative-frames}

\subsection{Primitive regular theta lifts}

Fix a seed and write a theta $g$-vector as $(p,q)\in\mathbb Z^U\oplus
\mathbb Z^F$. For $q\in\mathbb Z^F$, write
$x_F^q=\prod_{f\in F}x_f^{q_f}$. Frozen factorization gives
$\vartheta_{(p,q)}=x_F^q\vartheta_{(p,0)}$. Thus finiteness depends
only on $p$. Let $\Theta_\mu$ be the set of $p$ for which the
principal-coefficient lift of $\vartheta_{(p,0)}$ is finite.

For $p\in\Theta_\mu$, \eqref{eq:theta-frozen-valuation-pairing} gives the least frozen
coordinates for which $\vartheta_{(p,q)}$ is regular, namely $\beta_B(p)_f=\mathsf E(\mathbf a_f,-p)/d_f$.
Each coordinate is the integer $-\nu_f(\vartheta_{(p,0)})$ and is nonnegative because
$F_{-p}$ has constant term $1$. The \emph{primitive regular
theta function} of mutable degree $p$ is
\[ \chi_p^B=x_F^{\beta_B(p)}\vartheta_{(p,0)}. \]
It is the unique theta function of mutable degree $p$ with order zero at
every frozen divisor. For a regular $\vartheta_{(p,q)}$,
we call the vector $a=q-\beta_B(p)$ its \emph{frozen excess}.
Its $f$th coordinate is the order along $x_f=0$.

\begin{proposition}\label{prop:theta-frozen-excess}
In the fixed seed, the $g$-vectors of the regular finite theta functions
are the vectors $(p,\beta_B(p)+a)$ with $p\in\Theta_\mu$ and
$a\in\mathbb N^F$. The primitive regular theta functions give the
decomposition
\[ \operatorname{Mid}^+(B)=\bigoplus_{p\in\Theta_\mu}\Bbbk[x_F]\chi_p^B. \]
The same decomposition holds for $\mathcal U^+(B)$ whenever the
regular theta functions span that algebra. For $p,p'\in\Theta_\mu$
and $n\in\mathbb N$,
\[ \beta_B(p+p')\leq\beta_B(p)+\beta_B(p'),\qquad \beta_B(np)=n\beta_B(p). \]
In particular, the $g$-vectors of the regular finite theta functions
form a saturated additive monoid in each seed.
\end{proposition}

\begin{proof}
Equation~\eqref{eq:theta-frozen-valuation-pairing} gives the stated
parametrization. By frozen factorization, the monomials
$x_F^a\chi_p^B$ for these pairs $(p,a)$ are exactly the regular theta
basis elements. This proves the direct-sum formula.

The finite theta locus is additive and saturated
\cite[Theorem~0.3(4)]{GHKK}. The product of two principal theta
functions has a positive theta expansion containing the theta
function indexed by the sum of their degrees~\cite[Corollary~2.5 and Example~2.6]{CMMM}.
After specialization, positivity yields
\[ \nu_f(\vartheta_{(p+p',0)})\geq\nu_f(\vartheta_{(p,0)})+\nu_f(\vartheta_{(p',0)}). \]
This proves subadditivity of $\beta_B$. Homogeneity follows from
$\nu_f(\vartheta_{(np,0)})=n\nu_f(\vartheta_{(p,0)})$
\cite[Lemma~2.9]{CMMM}. Additivity of the regular locus now follows
from subadditivity. For saturation, if $(np,nq)$ is regular and
finite for some $n>0$, then $p\in\Theta_\mu$ and
$nq\geq\beta_B(np)=n\beta_B(p)$, so $(p,q)$ is regular and finite.
\end{proof}

For a sink-reachable $i$ and a source-reachable $j$, the same
factorization gives
\[ \deg_{R_i}(x_F^a\chi_p^B)=\deg_{R_i}(\chi_p^B)+a_i,\qquad \deg_{R_j^\star}(x_F^a\chi_p^B)=\deg_{R_j^\star}(\chi_p^B)+a_j. \]
Indeed, in the corresponding optimizing seeds these nilpotence degrees
are ordinary degrees in $x_i$ and $x_j$, respectively. When the theta
basis is perfect for these derivations, the degrees are its upper
string lengths.

Under reddening, \eqref{eq:theta-frozen-valuation-pairing} and
Lemma~\ref{lem:integral-boundary-polytope} identify the two descriptions
of the least frozen coordinates by the formula
\[ \beta_B(p)_f=\max_{c\in\mathcal P_f}(-\langle p,c\rangle)=\beta_f(p). \]
Thus $\beta_B(p)_f$ is convex and piecewise linear with integral
slopes. By Gordan's lemma, the lattice points of the rational
polyhedral cone in Corollary~\ref{cor:regular-theta-cone} form a
finitely generated monoid.

\subsection{Seed identifications}

A \emph{direct seed identification} is an isomorphism $\Phi$ of function fields over $\Bbbk$
sending the variables of one seed to those of another by a
permutation $\pi$. We require $\pi$ to preserve the mutable and
frozen index sets, their symmetrizing weights, and the extended
exchange matrix $B_{U,V}$. An \emph{opposite seed identification}
has the same properties with the sign of the extended exchange
matrix reversed. The matrices $B_{U,V}$ and the weights already
determine the entries $B_{F,U}$ by skew-symmetrizability. Entries
between two frozen indices play no part in either definition. The
seeds in an identification may be any seeds in the respective
mutation classes.

\begin{proposition}\label{prop:theta-boundary-naturality}
For a sink-reachable $i$ and a source-reachable $j$, the boundary
derivations in the target pattern satisfy
\[ \Phi R_i\Phi^{-1}=R'_{\pi(i)},\qquad \Phi R_j^\star\Phi^{-1}=(R'_{\pi(j)})^\star \]
under a direct identification, and
\[ \Phi R_i\Phi^{-1}=(R'_{\pi(i)})^\star,\qquad \Phi R_j^\star\Phi^{-1}=R'_{\pi(j)} \]
under an opposite identification. Both identifications give
isomorphisms of the upper algebras with polynomial frozen variables.
Direct identifications also carry the regular finite theta basis of
one middle algebra to that of the other. For opposite identifications
the same assertion holds whenever the original and opposite finite
theta families agree, in particular under reddening.

Whenever the identification carries one stable perfect theta basis
to the other, it intertwines the leading operators, their partial
inverses, the upper string lengths, and the transported weight
gradings. A direct identification sends an exact pair $(i,j)$ to
$(\pi(i),\pi(j))$, and an opposite identification sends it to
$(\pi(j),\pi(i))$.
\end{proposition}

\begin{proof}
A direct identification takes a sink- or source-optimizing seed to
one of the same kind, and an opposite identification exchanges the
two kinds. In each case $\Phi$ takes the boundary monomial to the
boundary monomial at the corresponding vertex. The identities for
the derivations follow by evaluating them on the seed variables.

The isomorphism identifies corresponding Laurent rings and permutes
the polynomial frozen variables, hence identifies the upper algebras.
Mutation covariance of theta functions gives the basis assertion in
the direct case. In the opposite case, $\Phi$ gives a direct
identification with the opposite target pattern. We may then use
the equality of finite theta families, which follows under reddening
from Proposition~\ref{prop:opposite}. In both cases the frozen
valuations select the regular basis elements. Conjugation preserves
nilpotence degrees and transports the leading term in each
perfectness expansion, giving the assertions on operators and string
lengths. Finally, direct identifications preserve degrees and codegrees
of cluster monomials, and opposite identifications exchange them.
The claims about exact pairs follow from
$\operatorname{codeg}(M_i)+g(M_j^\star)=e_i+e_j$.
\end{proof}

Under reddening, write $\eta_\theta$ for the bijection determined by
$\vartheta_g^B=\vartheta_{\eta_\theta(g)}^{-B}$. An opposite
identification returning to the same valued ice pattern gives an
\emph{opposite cluster automorphism}. If $s$ is its tropical map
from $B$ to $-B$, its permutation of the original theta functions is indexed by
$\kappa=\eta_\theta^{-1}s$.

\subsection{Relative changes of coefficients}

Let $\gamma=(\boldsymbol\mu,\pi)$ consist of a mutation sequence
and a permutation of the mutable vertices for which the relabeled
principal exchange matrix equals the original one. Extend $\pi$ by
the identity on $F$. Take a new seed with matrix $B^\gamma=\pi\boldsymbol\mu(B)$,
symmetrizing weights $d^\gamma_{\pi(v)}=d_v$ and independent variables $y$.
Write $x'_v$ for the terminal cluster variables after $\boldsymbol\mu$.
Define $\mathcal T_\gamma$ to be the field isomorphism sending $x'_v$ to
$y_{\pi(v)}$. In particular, $\mathcal T_\gamma(x_f)=y_f$ for each $f\in F$.
We identify the two polynomial coefficient rings by these equalities.

Let $\gamma_g$ denote the induced change of $g$-vector coordinates.
The mutable part of $\gamma_g(p,q)$ depends only on $p$ and the
principal pattern. Denote it by $\gamma_\mu(p)$.

\begin{corollary}\label{prop:relative-theta-translation}
The relative change of coefficients gives isomorphisms
\[ \mathcal T_\gamma:\mathcal U^+(B)\longrightarrow\mathcal U^+(B^\gamma),\qquad \mathcal T_\gamma:\operatorname{Mid}^+(B)\longrightarrow\operatorname{Mid}^+(B^\gamma). \]
They intertwine boundary derivations with the same frozen index and
carry primitive lifts to primitive lifts. More precisely,
\[ \mathcal T_\gamma(x_F^a\chi_p^B)=y_F^a\chi_{\gamma_\mu(p)}^{B^\gamma}. \]
In $g$-vector coordinates this formula becomes
\[ \gamma_g(p,\beta_B(p)+a)=\bigl(\gamma_\mu(p),\beta_{B^\gamma}(\gamma_\mu(p))+a\bigr). \]
The isomorphisms transport the actions of exact pairs and, when the
theta bases are stable and perfect, their crystals with the
corresponding gradings.
\end{corollary}

\begin{proof}
Apply Proposition~\ref{prop:theta-boundary-naturality} to the
relabeled terminal seed. The image of $\chi_p^B$ has mutable degree
$\gamma_\mu(p)$ and order zero at every frozen divisor. By uniqueness
it is $\chi_{\gamma_\mu(p)}^{B^\gamma}$. The formula follows by
multiplication by the frozen monomial $y_F^a$.
\end{proof}

These isomorphisms compose along successive changes of coefficients.
The resulting field map can depend on the mutation sequence even
when the terminal exchange matrix is fixed.

A reddening sequence, with its standard mutable relabeling, returns
the principal matrix to itself~\cite[Section~2.12]{QKW}. Before relabeling, the final
$c$-matrix $-P$ and matrix $G$ of mutable $g$-vectors satisfy
$G^{\mathsf T}D_U(-P)=D_U$ by tropical duality~\cite[Theorem~1.2]{NZ}.
Indeed, passing to the negative transpose conjugates the principal matrix
and hence each $c$-matrix by $D_U$. Thus $G^{\mathsf T}=-D_UP^{-1}D_U^{-1}$.
Its nonzero entries are negative integers with product of absolute values one,
so $P$ preserves $D_U$. Let $\gamma$
denote this transformation. After relabeling, Qin's degree--codegree
formula in the principal extension identifies the mutable degree
at the predecessor seed with the negative of the mutable codegree
at the reference seed~\cite[Proposition~3.3.12]{QinBases}. In the
convention of Section~\ref{sec:mutable-tropical-boundary-pairing},
this says $\gamma_\mu^{-1}(p)=-T^{-1}(-p)$, hence
$\gamma_\mu(p)=-T(-p)$. In coordinates given by mutable degree and frozen excess,
the relative change of coefficients therefore sends $(p,a)$ to $(-T(-p),a)$.

The localized theta DT twist acts by
$\operatorname{DT}_\theta(g)=-\eta_\theta(g)$.
Proposition~\ref{prop:theta-opposite-label} identifies its mutable
action with $p\mapsto-T^{-1}(-p)=\gamma_\mu^{-1}(p)$. Since $\eta_\theta(e_f)=e_f$, this twist sends
$x_f$ to $x_f^{-1}$ for each $f\in F$. The relative map $\mathcal T_\gamma$ fixes the
identified polynomial coefficient ring and has target matrix
$B^\gamma$.

\begin{proposition}\label{prop:theta-dt-reversal}
Suppose the mutable pattern admits a reddening sequence. Let $\Phi$
be an opposite cluster automorphism with frozen permutation $\pi$
and tropical map $s$ from $B$ to $-B$. Let $s_\mu$ be the mutable
part of $s$ and $k$ the mutable part of $\kappa=\eta_\theta^{-1}s$.
On regular theta functions,
\[ \Phi(x_F^a\chi_p^B)=x_F^{\pi a}\chi_{k(p)}^B,\qquad (\pi a)_{\pi(j)}=a_j. \]
Let $N(p)=-p$. For the mutable action $\gamma_\mu$ of normalized reddening, we have
\[ k\gamma_\mu k^{-1}=\gamma_\mu^{-1},\qquad k\gamma_\mu=Ns_\mu. \]
If $k^2=\Id$, then $\gamma_\mu=k(Ns_\mu)$ is a product of two involutions.
\end{proposition}

\begin{proof}
Write $\eta$ for the mutable part of $\eta_\theta$. The opposite
seed has mutable codegree map $\eta^{-1}$, so $k=\eta^{-1}s_\mu$.
Tropical mutation sends $-g$ for the opposite exchange matrix to the
negative of the mutation of $g$ for the original matrix. Starting from
$-B$, the same word and relabeling thus induce $Ns_\mu N$ on mutable degrees. Applying $\Phi$ to
$\vartheta_g^B=\vartheta_{\eta_\theta(g)}^{-B}$ and comparing the
mutable degrees gives
\[ \eta^{-1}s_\mu=(Ns_\mu N)\eta. \]
Since $\gamma_\mu^{-1}=N\eta$, we obtain $k=\gamma_\mu(Ns_\mu)=(Ns_\mu)\gamma_\mu^{-1}$,
or equivalently $\gamma_\mu^{-1}k=k\gamma_\mu=Ns_\mu$. If $k^2=\Id$, it follows that
$(k\gamma_\mu)^2=\Id$ and $\gamma_\mu=k(Ns_\mu)$.

Finally, $\Phi$ permutes the frozen valuations by $\pi$, so it
takes the unique primitive lift at $p$ to that at $k(p)$.
Multiplying by the image of $x_F^a$ gives the formula for every
regular theta function.
\end{proof}

\begin{corollary}\label{cor:theta-coefficient-deletion}
For any seed $B$ and $M\subseteq F$, let $B_M$ be the seed obtained by deleting the frozen vertices outside $M$.
Setting the deleted variables equal to $1$ sends $\chi_p^B$ to $\chi_p^{B_M}$ for each $p\in\Theta_\mu$
and induces an isomorphism
\[ \operatorname{Mid}^+(B)/(x_f-1:f\in F\setminus M)\ \xrightarrow{\ \sim\ }\ \operatorname{Mid}^+(B_M). \]
Write $\rho_M$ for this specialization on $\operatorname{Mid}^+(B)$.
If $i\in M$ has exact source partner $j$ in $B$, it has an exact source partner in
$B_M$ precisely when $j\in M$, in which case its partner is $j$.
\end{corollary}

\begin{proof}
Projection away from the deleted coordinates takes each exchange vector to the corresponding one
in $B_M$ and preserves the mutable wall normals. It therefore takes each principal theta expansion
to the expansion with projected degree~\cite[Theorem~4.9]{CMMM}. The principal variables distinguish
the terms, so the two lifts are finite for the same $p$. In that case their $F$-polynomials
agree. By
\eqref{eq:theta-frozen-valuation-pairing}, $\beta_{B_M}(p)$ is the restriction of $\beta_B(p)$ to $M$.
The free decompositions of Proposition~\ref{prop:theta-frozen-excess} give the isomorphism.

For a retained vertex, both its optimizing sequences and its mutable boundary weights are unchanged.
Thus Proposition~\ref{prop:exact-pair-criterion} preserves the pair $(i,j)$ if $j\in M$.
Conversely, if $(i,k)$ is exact in $B_M$, its mutable criterion gives $b_k=c_i=b_j$.
Comparing the frozen criterion at $k$ in the two patterns gives
$\delta_{ik}+1=\delta_{ik}+\delta_{jk}$, hence $k=j$.
\end{proof}

\section{Exact boundary pairs and Lie actions}\label{sec:paired-action}
\label{sec:theta-exact-pairing}
For quivers with potential, the boundary representations of
\cite[Section~8]{FeiCrystal} give Chevalley generators when the
corresponding pairs are $\tau$-exact. We derive the Chevalley--Serre
relations directly from the exchange matrix. The positive generators
require only sink reachability. To construct the negative generators,
we characterize the source derivations that complete a given sink
derivation to an $\mathfrak{sl}_2$-triple.

\subsection{Hamiltonian identities and Serre relations}

Suppose first that $B$ is invertible. The skew-symmetric matrix
$\Lambda=B^{-1}D$ defines a log-canonical Poisson bracket by
$\{x^p,x^q\}=p\Lambda q^{\mathsf T}x^{p+q}$.
The identity $B\Lambda=D$ makes the bracket log-canonical in every seed~\cite{GSV}.
In fact the bracket matrix in a mutated seed is $(B')^{-1}D$. To see this,
factor mutation at $k$ as $B'=PBQ$, where $P$ and $Q$ agree with the identity
except in column $k$ and row $k$, respectively. Set $P_{kk}=Q_{kk}=-1$
and $P_{ak}=[b_{ak}]_+$, $Q_{ka}=[-b_{ka}]_+$ for $a\ne k$.
Then $P^2=Q^2=1$ and $PD=DQ^{\mathsf T}$. The two terms of the exchange
relation have the same bracket weight against each $x_a$ with $a\ne k$,
so the transformed bracket matrix is $Q\Lambda Q^{\mathsf T}=(B')^{-1}D$.
For a source-reachable vertex $j$, let
$\zeta_j^\star=-B_{j,F}(t_j^*)$, extended by zero on $U$,
where $t_j^*$ is a source-optimizing seed for $j$. Write
$Z_j^-=x^{\zeta_j^\star}$. The corresponding sink data $\zeta_i$
and $Z_i^+$ are as in Section~\ref{sec:boundary-actions}.

\begin{lemma}\label{lem:boundary-hamiltonian}
For invertible $B$, the boundary derivations satisfy
\[ R_i=-\frac{Z_i^+}{d_ix_i}\{M_i/Z_i^+,-\},\qquad R_j^\star=\frac{Z_j^-}{d_jx_j}\{M_j^\star/Z_j^-,-\}. \]
If $a_{ij}=\deg_{R_i}M_j$ for distinct sink-reachable vertices, then
\begin{equation}\label{eq:boundary-Hamiltonian-pair} d_ix_iR_iM_j+d_jx_jR_jM_i=d_i a_{ij}M_iM_j. \end{equation}
For a sink-reachable $i$ and a source-reachable $j$,
\begin{equation}\label{eq:boundary-mixed-pair} d_ix_iR_iM_j^\star=d_jx_jR_j^\star M_i. \end{equation}
Equations~\eqref{eq:boundary-Hamiltonian-pair} and~\eqref{eq:boundary-mixed-pair} also hold when $B$ is singular.
\end{lemma}

\begin{proof}
In a sink-optimizing seed for $i$,
$M_i/Z_i^+=x^{-B_{i,V}}$, so
$\{M_i/Z_i^+,x_a\}=-\delta_{ia}d_i(M_i/Z_i^+)x_a$.
This proves the first formula on the seed coordinates. The source
formula follows in the same way with the opposite sign.

The Euler derivation $K_i=\{Z_i^+,-\}/Z_i^+$ has weight vector
$\zeta_i\Lambda$, which is compatible since $B(\zeta_i\Lambda)^{\mathsf T}
=-D\zeta_i^{\mathsf T}$ vanishes on $U$. Expanding the first formula gives
$d_ix_iR_if=M_iK_if-\{M_i,f\}$.
The degree formula of Section~\ref{sec:boundary-actions} and the
homogeneity of $M_j$ give
\[ a_{ij}=\zeta_{ji}+\frac{d_j}{d_i}\zeta_{ij},\qquad K_iM_j=\left(d_j\zeta_{ij}+\zeta_i\Lambda\zeta_j^{\mathsf T}\right)M_j. \]
Adding the formulas for $(i,M_j)$ and $(j,M_i)$ cancels both
skew-symmetric terms and proves
\eqref{eq:boundary-Hamiltonian-pair}.

The source formula has the form
$d_jx_jR_j^\star f=\{M_j^\star,f\}-M_j^\star K_j^\star f$, where
$K_j^\star$ has weights $\zeta_j^\star\Lambda$.
Combining it with the sink formula gives
\[ d_ix_iR_iM_j^\star-d_jx_jR_j^\star M_i=\left(d_i\zeta_{ji}^\star-d_j\zeta_{ij}\right)M_iM_j^\star. \]
In a source-optimizing seed for $j$, the pointed expansion of $M_i$
has only nonnegative corrections to its $x_j$-exponent. Its
frozen valuation is zero, so its leading $x_j$-exponent is zero.
The formula $g(M_i)=-B_{i,V}+\zeta_i$ then gives
$\zeta_{ij}=b_{ij}(t_j^*)$. Skew-symmetrizability implies
$d_j\zeta_{ij}=d_i\zeta_{ji}^\star$, proving
\eqref{eq:boundary-mixed-pair}.

If $B$ is singular, adjoin one invertible frozen variable $z_a$ for
each $a\in V$ and use the exchange matrix and symmetrizer
\[ \widehat B=\begin{pmatrix}B&I\\-I&0\end{pmatrix},\qquad \widehat D=\operatorname{diag}(D,D). \]
The matrix $\widehat B$ is invertible. The original optimizing sequences
still apply, and the lifted derivations kill every $z_a$. Hence the derivations
specialize at $z_a=1$ to the original ones, as we see on the variables in
their optimizing seeds. Positivity of the Laurent expansion preserves
the $x_i$-degree of $M_j$ under specialization. Thus both identities descend.
\end{proof}

\begin{theorem}\label{prop:sharp-boundary-serre}
For distinct sink-reachable vertices $i,j$, the least $n\ge1$
such that $(\ad R_i)^nR_j=0$ is $a_{ij}+1$. Thus the Serre
exponents are determined by the boundary Cartan matrix $C$ of
Section~\ref{sec:boundary-actions}. The same assertion holds for
source-reachable vertices and their source Cartan matrix.

Let $i$ be sink-reachable and $j$ source-reachable, and write
$b=\deg_{R_i}M_j^\star$. For $i\ne j$ the least $n\ge1$ such
that $(\ad R_i)^nR_j^\star=0$ is $1$ if $b=0$ and $b+2$ otherwise.
For $i=j$ it is $1$ if $b\le1$ and $b+1$ if $b\ge2$.
\end{theorem}

\begin{proof}
We may prove vanishing after the invertible coefficient extension
of Lemma~\ref{lem:boundary-hamiltonian}. Positivity preserves
the $x_i$-degrees of both lifted multipliers under specialization,
and the lifted derivations annihilate every auxiliary variable.
Their commutators therefore specialize. To prove that a commutator
is nonzero, we evaluate it on a seed coordinate in the original field.

Work in a sink-optimizing seed for $i$. Since $R_i=M_i\partial_{x_i}$,
\eqref{eq:boundary-Hamiltonian-pair} reads
\[ d_jx_jR_jM_i=d_iM_i(a_{ij}-x_i\partial_{x_i})M_j . \]
The operator in parentheses kills the highest-degree part in $x_i$, so
$\deg_{x_i}R_jM_i\le a_{ij}-1$, with the degree of zero taken as $-\infty$.
For $k\ne i$, the Hamiltonian formula gives $\deg_{x_i}R_jx_k\le a_{ij}$,
since bracketing with $x_k$ multiplies each Laurent monomial by a scalar
times $x_k$. Also $R_jx_i=0$.
Since $R_i^2x_k=0$ for every seed coordinate,
\[ (\ad R_i)^nR_j(x_k)=R_i^nR_j(x_k)-nR_i^{n-1}R_jR_i(x_k). \]
These degree bounds prove vanishing at $n=a_{ij}+1$.
Evaluation at $x_j$ gives
$(\ad R_i)^{a_{ij}}R_j(x_j)=R_i^{a_{ij}}M_j\ne0$.
Replacing $B$ by $-B$ proves the assertion for sources.

For $i\ne j$, the mixed identity shows that $R_j^\star M_i=0$ when
$b=0$, and otherwise $\deg_{x_i}R_j^\star M_i=b$.
The source Hamiltonian formula gives
$\deg_{x_i}R_j^\star x_k\le b$ for $k\ne i$.
The same commutator calculation proves the mixed vanishing
bounds. When $b>0$, sharpness follows from
\[ (\ad R_i)^{b+1}R_j^\star(x_i)=-(b+1)R_i^bR_j^\star M_i\ne0. \]

If $i=j$, equation~\eqref{eq:boundary-mixed-pair} gives
$R_iM_i^\star=R_i^\star M_i$, and the source Hamiltonian formula gives
$\deg_{x_i}R_i^\star x_k\le b-1$ for $k\ne i$. Moreover,
$(\ad R_i)^nR_i^\star(x_i)=(1-n)R_i^nM_i^\star$.
This proves commutativity for $b=0,1$ and sharpness of the
exponent $b+1$ for $b\ge2$.
\end{proof}

By the Serre presentation of $\mathfrak n_+(C)$~\cite{Kac},
the assignment $\mathsf e_i\mapsto R_i$ defines a Lie algebra homomorphism
$\mathfrak n_+(C)\to\operatorname{Der}_{\Bbbk}(\mathcal U^+)$.
This extends the action of
\cite[Theorem~8.3]{FeiCrystal} to skew-symmetrizable exchange data.
The source derivations likewise give an action for their own Cartan
matrix.

If the compatible gradings $w_j$ are adapted in the sense of
Lemma~\ref{lem:tropical-adapted-weights}, the associated Euler
derivations $H_j$ commute and satisfy $[H_j,R_i]=c_{ji}R_i$.
They extend the action to the positive Borel subalgebra of
$\mathfrak g'(C)$. Exact pairs will provide these gradings
together with the negative simple-root operators.

\begin{corollary}\label{prop:theta-common-cartan}
If every boundary in $I$ is both sink-reachable and source-reachable,
the Cartan matrices of $(R_i)_{i\in I}$ and $(R_i^\star)_{i\in I}$ agree.
\end{corollary}
\begin{proof}
The proof of Lemma~\ref{lem:boundary-hamiltonian} gives
$d_i\zeta_{ji}^\star=d_j\zeta_{ij}$.
For $i\ne j$, the source degree formula therefore reads
\[ a_{ij}^\star=\zeta_{ji}^\star+\frac{d_j}{d_i}\zeta_{ij}^\star=\frac{d_j}{d_i}\zeta_{ij}+\zeta_{ji}=a_{ij}. \]
\end{proof}

\subsection{Exact pairs and their normalization}

Fix a sink-optimizing seed $t_i$ for $i$ and write $M_i=x^{m_i}$,
$v_i=m_i-e_i$. Let $j$ be source-reachable, with canonical monomial
$M_j^\star=R_j^\star(x_j)$.

In the seed $t_i$, the exact-pair condition of
Section~\ref{sec:mutable-tropical-boundary-pairing} becomes
\begin{equation}\label{eq:theta-exact-g} g(M_j^\star;t_i)=e_i+e_j-m_i. \end{equation}
This identity can also be tested by applying $R_i$ to the source monomial.

\begin{proposition}\label{prop:theta-exact-finite-normalization}
The pair $(i,j)$ is exact if and only if $R_iM_j^\star$ is a nonzero scalar multiple of
$x_j$ for $i\ne j$, or $R_i^2M_i^\star$ is a nonzero scalar multiple of $M_i$ for $i=j$.
In these cases the respective normalizations are
\[ R_iM_j^\star=x_j\quad(i\ne j),\qquad R_i^2M_i^\star=2M_i\quad(i=j). \]
\end{proposition}

\begin{proof}
In $t_i$ write $g=g(M_j^\star;t_i)$ and $n=g_i$.
By Proposition~\ref{degree}, $M_j^\star$ has $x_i$-degree $n$, and its
part of degree $n$ is the theta function of index $g$ after freezing the
mutable neighbors of $i$.
If \eqref{eq:theta-exact-g} holds, $n=1+\delta_{ij}$ and $g=e_i+e_j-m_i$
is supported on frozen indices after this freezing. Thus the part of degree
$n$ is just $x_ix_j/M_i$. Applying $(M_i\partial_{x_i})^n$ gives both
normalizations.

Conversely, either scalar-multiple condition forces $n=1+\delta_{ij}$
since $R_i$ kills the asserted derivative. The pointed monomial $x^g$
contributes $n!x^{g+nv_i}$ to that derivative. Positivity prevents
cancellation, so $g+nv_i=e_j$ for $i\ne j$ and $g+nv_i=m_i$ for $i=j$.
Both equalities give \eqref{eq:theta-exact-g}.
\end{proof}

\subsection{The rank-one action}
\label{sec:finite-normalization-without-balance}

Let $i$ be sink-reachable and $j$ source-reachable. Write
$R=R_i$, $R^\star=R_j^\star$, $M=M_i$, and $N=M_j^\star$.
In a sink-optimizing seed for $i$, $R=M\partial_{x_i}$ and
$M=x^m$. The boundary construction gives $RM=R^\star N=0$ and
\[ R(x_f)=\delta_{if}M,\qquad R^\star(x_f)=\delta_{jf}N\qquad(f\in F). \]
In this notation, \eqref{eq:boundary-mixed-pair} reads
$d_ix_iRN=d_jx_jR^\star M$.

\begin{theorem}\label{thm:exact-sl2-action}
Write $H=[R_i,R_j^\star]$. The pair $(i,j)$ is exact if and only if $[H,R_i]$ is a nonzero
scalar multiple of $R_i$. In this case $H$ is the Euler derivation of an integral compatible
grading, and $R_i,R_j^\star,H$ give an integrable $\mathfrak{sl}_2$-action on $\mathcal U^+$ with
\[ [H,R_i]=2R_i,\qquad [H,R_j^\star]=-2R_j^\star. \]
If $i\ne j$, then $d_i=d_j$ and $R_j^\star M_i=x_i$.
In particular, nonzero multiples $sR_i,tR_j^\star$ form a Chevalley triple with their commutator
if and only if $(i,j)$ is exact and $st=1$.
\end{theorem}

\begin{proof}
Passing from $B$ to $-B$ exchanges degrees and codegrees of cluster monomials, even
without reddening (Proposition~\ref{prop:theta-opposite-label}). Thus $(j,i)$ is exact for $-B$
whenever $(i,j)$ is exact for $B$. For $i\ne j$, Proposition~\ref{prop:theta-exact-finite-normalization}
applied in both patterns gives $RN=x_j$ and $R^\star M=x_i$. The mixed identity
then gives $d_i=d_j$. Write $d$ for their common value, also when $i=j$.

In the sink-optimizing seed for $i$, the normalization $RN=x_j$ for $i\ne j$, or
$R^2N=2M$ for $i=j$, says that the part of highest $x_i$-degree in $N$ is $x_ix_j/M$.
In this seed take the invertible extension $\widehat B$ of
Lemma~\ref{lem:boundary-hamiltonian}, with auxiliary frozen variables $z$,
and write $X=(x,z)$. The lifted sink multiplier is still $M=x^m$.
The computation below uses only the lifted sink and source derivations, even if the pair ceases to be exact.
The lifted source multiplier $\widehat N$ specializes to $N$ at $z=1$. Its Laurent coefficients
are positive, so every $x_i$-degree occurring in $\widehat N$ survives specialization.
Since the top term in $N$ has coefficient one, the top part in $\widehat N$ is a single
monomial $z^\gamma x_ix_j/M$ of coefficient one.

Write $\widehat N=\sum_\alpha c_\alpha X^\alpha$, let $g$ be the exponent of $\widehat Z_j^-$,
and set $q=(e_i+e_j-m,\gamma)-g$. With
$\widehat\Lambda=\widehat B^{-1}\widehat D$, Lemma~\ref{lem:boundary-hamiltonian} gives
\begin{equation}\label{eq:finite-source-coordinate}
 \frac{\widehat R^\star(X_k)}{X_k}
 =\frac1{dx_j}\sum_\alpha c_\alpha\bigl((\alpha-g)\widehat\Lambda\bigr)_k X^\alpha .
\end{equation}
The right side has $x_i$-degree at most one, with linear coefficient
$z^\gamma(q\widehat\Lambda)_k/(dM)$. For $k\ne i$, the left side is polynomial in $x_i$
by regularity. Since $\widehat R(X_k)=0$ in this case, applying
$M\partial_{x_i}$ and specializing $z=1$ gives
$H(x_k)=d^{-1}(q\widehat\Lambda)_k x_k$ on the original coordinates $k\ne i$.
For every frozen index $f$, including the auxiliary ones,
$\widehat R^\star(X_f)=\delta_{jf}\widehat N$. Comparing linear coefficients in
\eqref{eq:finite-source-coordinate} gives $(q\widehat\Lambda)_f=d\delta_{jf}$.

If $i\ne j$, then $H(x_i)=-R^\star M=-x_i$, and if $i=j$, then $H(x_i)=RN-R^\star M=0$
by the mixed identity. Hence the vector $\widehat w=d^{-1}q\widehat\Lambda-e_i$ gives
the weights of $H$ on all original coordinates and is zero on the auxiliary ones.
For $k\in U$, we have $q_k=-m_k$ and $d_km_k=d\,b_{ki}$. Thus the $k$th entry of
$\widehat B\widehat w^{\mathsf T}=-d^{-1}\widehat Dq^{\mathsf T}-\widehat B e_i^{\mathsf T}$
vanishes, proving compatibility on the original seed.

Write $\delta=\delta_{ij}$. Since $RM=0$, we have $HM=R(R^\star M)=(1+\delta)M$,
using $R^\star M=x_i$ for distinct vertices and $R^\star M=RN$ for $i=j$.
The frozen variables $x_i,x_j$ have weights $\delta-1,1-\delta$, respectively.
The source monomial $N$ is homogeneous for the compatible grading, and its term $x_ix_j/M$
has weight $-(1+\delta)$. In their respective optimizing seeds, $R=M\partial_{x_i}$ and
$R^\star=N\partial_{x_j}$ therefore have weights $2$ and $-2$. This proves the bracket identities.

To prove integrality, let $f\in\mathcal U^+$ be an eigenvector of $H$.
By the Poincar\'e--Birkhoff--Witt theorem, its cyclic
$\mathfrak{sl}_2$-module is spanned by $(R^\star)^bR^af$, with
$a,b\ge0$. Local nilpotence bounds $a$ and, for each such $a$,
bounds $b$. The cyclic module is therefore finite dimensional.
Its $H$-weights are integral. Applying this to the seed coordinates
proves that the compatible grading is integral. Applying it to
all homogeneous elements proves integrability on $\mathcal U^+$.

Conversely, suppose $[H,R]=aR$ for some nonzero scalar $a$. If $i=j$, the mixed identity gives
$H(x_i)=0$, so $aM=HM=R(R^\star M)=R^2N$. Proposition~\ref{prop:theta-exact-finite-normalization}
gives exactness. If $i\ne j$, write $c=(R^\star M)/x_i$. Then $H(x_i)=-x_i c$ and
$H(x_j)=RN=(d_j/d_i)x_jc$. Since $Rx_j=0$, evaluating $[H,R]=aR$ at $x_j$ gives
$Rc=0$. Hence $HM=R(R^\star M)=Mc$, and evaluation at $x_i$ gives $aM=2Mc$.
Thus $R^\star M=(a/2)x_i$. The same proposition applied to $-B$ makes $(j,i)$ exact,
hence $(i,j)$ is exact for $B$. In either case the forward implication yields $a=2$.

If nonzero multiples $sR,tR^\star$ form a Chevalley triple with their commutator, then
$[H,R]=2(st)^{-1}R$. It follows that the pair is exact and $st=1$.
\end{proof}

The rank-one action also determines the difference of nilpotence
degrees. If $Hf=mf$ and $f\ne0$, then
$\deg_{R^\star}f-\deg_Rf=m$, as one sees in the simple
$\mathfrak{sl}_2$-summands of the cyclic module generated by $f$.

\begin{proposition}\label{prop:dual-exact-pairs}
Consider the \emph{Langlands dual exchange datum}
$B^\vee=-B^{\mathsf T}=D^{-1}BD$, with symmetrizer
$D^\vee=\ell D^{-1}$, where $\ell$ is any positive common multiple of the
$d_a$. Keep the same mutable and frozen index sets.
The sink and source optimizing sequences are the same for the two
exchange data. A pair of frozen vertices is exact for $B$ if and only
if it is exact for $B^\vee$. On any common set of sink-reachable
vertices, the boundary Cartan matrices satisfy $C^\vee=C^{\mathsf T}$.
\end{proposition}

\begin{proof}
Mutation commutes with $B\mapsto D^{-1}BD$, and positive diagonal
rescaling preserves the signs of the frozen entries. In the column
convention, $\widetilde B^\vee=D\widetilde B D_U^{-1}$.
Consequently tropical mutation intertwines the rational linear map
$g\mapsto gD$ by the coordinate formula and $\min(d_kg_k,0)=d_k\min(g_k,0)$.

The canonical sink exponent at $i$ satisfies
$m_i^\vee=d_i^{-1}m_iD$. Starting in a source-optimizing seed for $j$ and
transporting its canonical monomial back to any reference seed therefore
gives
\[ g(M_j^{\star,\vee})=d_j^{-1}g(M_j^\star)D. \]
If $(i,j)$ is exact, Theorem~\ref{thm:exact-sl2-action} gives $d_i=d_j$.
In a sink-optimizing seed for $i$, \eqref{eq:theta-exact-g} therefore gives
\[ g(M_j^{\star,\vee})=d_j^{-1}(e_i+e_j-m_i)D=e_i+e_j-m_i^\vee. \]
This proves exactness for the dual datum. Apply the same argument again
to obtain the converse.

The identical tropical calculation for $M_j$ gives
$\deg_{R_i^\vee}M_j^\vee=(d_i/d_j)\deg_{R_i}M_j$.
The symmetrizing identity $d_i c_{ij}=d_j c_{ji}$ then gives
$c_{ij}^\vee=c_{ji}$, including the diagonal entries.
\end{proof}

\subsection{The derived Kac--Moody action}
\label{sec:multipair-kac-moody}

\begin{lemma}\label{lem:unpaired-mixed}
Let $(i,k)$ be an exact sink--source pair. For every sink-reachable
$h$ and every source-reachable $j$, respectively,
\[ \deg_{R_h}M_k^\star=\delta_{hi}+\delta_{hk}, \qquad \deg_{R_j^\star}M_i=\delta_{ji}+\delta_{jk}. \]
Consequently $[R_h,R_k^\star]=0$ for $h\ne i$, and
$[R_i,R_j^\star]=0$ for $j\ne k$.
\end{lemma}

\begin{proof}
Write $N=M_k^\star$ in a sink-optimizing seed for $i$.
By exactness $g(N)=e_i+e_k-m_i$, so $g(N)_U=-(m_i)_U\leq0$.
The first summand of Cao's invariant $\mathsf F_D(M_h,N)$ vanishes
because every exponent of $F_{M_h}$ is nonnegative and its constant term is one. For the
second summand, use $g(M_h)_U=-B_{h,U}$. The term of $N$ indexed by
$\nu\in\supp F_N$ has $x_h$-exponent
\[ g_h(N)-d_h^{-1}\nu D_U(g(M_h)_U)^{\mathsf T}. \]
The monomial $N$ has order zero along the frozen divisor $x_h=0$.
By positivity, this order is the minimum of the indicated exponents. The degree formula
of Proposition~\ref{degree} now gives
\[ \deg_{R_h}N=d_h^{-1}\mathsf F_D(M_h,N) =g_h(N)=\delta_{hi}+\delta_{hk}. \]
If $h\ne i$, this degree is zero when $h\ne k$ and is one when
$h=k$. The two cases of Theorem~\ref{prop:sharp-boundary-serre}
both give $[R_h,R_k^\star]=0$. In the opposite seed, $(k,i)$ is exact by
Proposition~\ref{prop:theta-boundary-naturality}. Applying the first assertion to that pair
gives the source degree formula and the second commutator.
\end{proof}

Let $I$ be a set of sink-reachable boundaries and assign an exact
source partner $\sigma(i)$ to each $i\in I$. Write
$L_i=R_{\sigma(i)}^\star$ and $H_i=[R_i,L_i]$. The sink Cartan
matrix has entries $c_{ii}=2$ and $c_{ij}=-\deg_{R_i}M_j$ for $i\ne j$.

\begin{theorem}\label{thm:exact-multipair}
The map $\sigma$ is injective, and
\[ \mathsf e_i\longmapsto R_i,\qquad \mathsf f_i\longmapsto L_i,\qquad h_i\longmapsto H_i \]
defines an integrable action of the derived Kac--Moody algebra
$\mathfrak g'(C)$ on $\mathcal U^+$ by derivations.
Each $H_i$ is the Euler derivation of an integral compatible grading,
and $d_i=d_{\sigma(i)}$.
The source Cartan matrix, reindexed by $\sigma$, equals $C$.
\end{theorem}

\begin{proof}
Uniqueness in Proposition~\ref{prop:exact-pair-criterion} gives injectivity of $\sigma$.
Theorem~\ref{thm:exact-sl2-action} gives the rank-one relations, the compatible integral gradings
and $d_i=d_{\sigma(i)}$. Lemma~\ref{lem:unpaired-mixed} gives $[R_j,L_i]=0$ for $j\ne i$.

The $H_i$ commute because they are diagonal on each seed. In their
optimizing charts, $R_j$ and $L_j$ are monomial partial derivatives.
They are therefore eigenvectors of $\ad H_i$, of weights $u_{ij}$
and $v_{ij}$ respectively. Applying $\ad H_i$ to $H_j=[R_j,L_j]$
gives $(u_{ij}+v_{ij})H_j=0$, so $v_{ij}=-u_{ij}$.

Fix $i\ne j$. In the adjoint action of the $i$th
$\mathfrak{sl}_2$, the vector $R_j$ is killed by $\ad L_i$. Hence
\[ (\ad L_i)(\ad R_i)^n R_j =-n(u_{ij}+n-1)(\ad R_i)^{n-1}R_j . \]
By the sharp Serre relation for the sink derivations, the first vanishing power is
$n=1-c_{ij}$. Substitution gives $u_{ij}=c_{ij}$ and therefore
$v_{ij}=-c_{ij}$. Dually, $L_j$ is killed by $\ad R_i$ and has
weight $-c_{ij}$. At the first vanishing power of $\ad L_i$, the
dual rank-one identity gives that power as $1-c_{ij}$.
Such a power exists by the Serre relation for the source derivations in
Theorem~\ref{prop:sharp-boundary-serre}. This identifies the
source Cartan matrix and proves all Chevalley--Serre relations.
The simple-root derivations are locally nilpotent, and compatibility
of the integral gradings gives a simultaneous weight decomposition
of $\mathcal U^+$. The action is therefore integrable.
\end{proof}

\subsection{Cartan type and the affine center}
\label{sec:symmetrizable-growth}

Each Cartan component in Theorem~\ref{thm:exact-multipair} acts nontrivially
since $R_i(x_i)=M_i\ne0$. The fraction field of $\mathcal U^+$ is the rational
function field of a seed. We prove more generally that when each component
acts nontrivially by derivations on a domain of finite transcendence degree,
each has finite or affine type and each affine component acts at level zero.

Let $C=(c_{ij})_{i,j\in I}$ be a symmetrizable generalized Cartan matrix with finite index set $I$.
Choose a positive rational diagonal matrix $D_I$ such that $D_I C$ is symmetric. The following lemma extends the growth estimate for
Laurent polynomial derivations in~\cite[proof of Proposition~8.7]{FeiCrystal} to arbitrary fields of finite
transcendence degree.

\begin{lemma}\label{lem:field-derivation-growth}
Let $K/\Bbbk$ be a field extension of characteristic zero and finite transcendence degree $d$. Let
$\mathfrak d$ be the Lie algebra generated by $\Bbbk$-derivations $D_1,\ldots,D_r$ of $K$, and let
$\mathfrak d_{\le n}$ be the span of the Lie words in these generators of length at most $n$. Then
$\dim_\Bbbk\mathfrak d_{\le n}=O(n^d)$.
\end{lemma}

\begin{proof}
Choose a transcendence basis $x_1,\ldots,x_d$ and let $K_0=\Bbbk(x_1,\ldots,x_d)$.
Adjoining the finitely many $D_a(x_j)$ to $K_0$ gives a finite extension $L$ inside $K$.
Every $D_a$ preserves $L$, as one sees by differentiating a separable minimal polynomial over $K_0$.

Choose a finitely generated $\Bbbk$-algebra in $L$ containing the $x_j$ and with fraction field $L$.
Inverting a common denominator for the derivatives of its generators gives an algebra $R$ preserved
by all the $D_a$. Filter $R$ by total degree in a finite set of algebra generators that includes
the $x_j$. By the Leibniz rule, each $D_a$ increases this degree by at most a fixed constant $c$.
A Lie word of length at most $n$ therefore sends each $x_j$ into $R_{\le 1+cn}$.
Since $K/K_0$ is separable algebraic, a derivation of $K$ is determined by its values on the $x_j$. Hence
\[ \dim_\Bbbk\mathfrak d_{\le n}\le d\dim_\Bbbk R_{\le1+cn}=O(n^d), \]
by the Hilbert polynomial of the degree filtration and $\dim R=d$.
\end{proof}

\begin{theorem}\label{thm:symmetrizable-Laurent-growth}
Let $A$ be a commutative domain over a field $\Bbbk$ of characteristic zero, and suppose that
$\operatorname{Frac}(A)$ has finite transcendence degree over $\Bbbk$. If $\Bbbk$-derivations
$E_i,F_i,H_i$ satisfy the Chevalley--Serre relations for $C$ and each connected component of $C$ acts
nontrivially on $A$, then $D_I C$ is positive semidefinite. On each affine component the
canonical central element acts by zero.
\end{theorem}

\begin{proof}
If $E_i=0$, then $H_i=[E_i,F_i]=0$. For every neighbor $j$ of $i$, the relation
$[H_i,E_j]=c_{ij}E_j$ gives $E_j=0$. Applying the same argument along paths shows that all $E_j$ and
$H_j$ in this component vanish. The relation $[H_j,F_j]=-2F_j$ then gives $F_j=0$ as well. Thus
$E_i\ne0$ for every $i$.

Extend the derivations to $K=\operatorname{Frac}(A)$. If $D_I C$ were not positive semidefinite, it would
have a negative principal minor. Factoring that minor over the connected components of its index set gives a
connected principal submatrix $C_J$ of negative determinant. In particular, $C_J$ is nonsingular and of
indefinite type. The Chevalley--Serre relations define a Lie algebra homomorphism
\[ \phi:\mathfrak g_\Bbbk(C_J)\longrightarrow\operatorname{Der}_\Bbbk(K). \]
If $\sum_{i\in J}a_i H_i=0$, bracketing with each $E_j\ne0$ gives $C_J^{\mathsf T}a=0$. Thus the $H_i$
are linearly independent. Since $C_J$ is nonsingular, its simple coroots span its Cartan subalgebra. The
kernel of $\phi$ meets this subalgebra trivially and hence is zero~\cite[Section~2.1]{CCMTZ}.

By Kac's finite-growth theorem, the dimensions of the principal homogeneous components of $\mathfrak
g_{\mathbb C}(C_J)$ admit no polynomial bound~\cite[Chapter~II, \S6, Theorem~1]{KacGrowth}. The components of
degrees $m$ and $-m$, for $m>0$, are spanned by brackets of $m$ positive and $m$ negative Chevalley
generators, respectively. Their dimensions are the same over $\Bbbk$ by scalar extension from the
Chevalley--Serre presentation over $\mathbb Q$. The injection $\phi$ therefore contradicts
Lemma~\ref{lem:field-derivation-growth}.

Now let $Z$ be the action of the canonical central element of an affine component, and let
$d=\operatorname{trdeg}_{\Bbbk}K$. In the centrally extended loop realization of this component, for every $m$ we can choose elements
$u_1,\ldots,u_m,v_1,\ldots,v_m$ whose only nonzero brackets are $[u_j,v_j]=c$ and their negatives,
where $c$ is the canonical central element~\cite[Chapters~7--8]{Kac}. Indeed, take opposite loop
modes of a nonisotropic Cartan element and rescale the negative modes. In twisted type one uses an
invariant Cartan element and degrees divisible by the order of the diagram automorphism. If a
root of unity $\zeta$ is needed, we replace $\Bbbk\subset K$ by $\Bbbk(\zeta)\subset K(\zeta)$.
The transcendence degree is unchanged, and the derivations extend uniquely in characteristic zero.

Write $D_1,\ldots,D_{2m}$ for the resulting derivations. For $f\in K$, the matrix $L$ with
entries $L_{ab}=D_a(D_bf)$ has rank at most $d$ over $K$, since the $K$-span of the $D_a$ has
dimension at most $d$ in $\operatorname{Der}_{\Bbbk}(K)$. Hence
$L-L^{\mathsf T}=([D_a,D_b]f)_{a,b}$ has rank at most $2d$. If $Zf\ne0$, the bracket
relations make this alternating matrix nonsingular. Taking $m=d+1$ gives a contradiction.
\end{proof}

\begin{corollary}\label{cor:sym-finite-affine}
Under the hypotheses of Theorem~\ref{thm:symmetrizable-Laurent-growth}, every connected component of $C$ has
finite or affine type. If $i\ne j$, then $0\le c_{ij}c_{ji}\le4$. If $c_{ij}c_{ji}=4$, the two vertices
form an entire connected component.
\end{corollary}

\begin{proof}
The first assertion is the classification of indecomposable symmetrizable Cartan matrices with positive
semidefinite symmetrization~\cite[Chapter~4]{Kac}. The principal minor on $\{i,j\}$ gives the upper bound.
For equality, write $a=-c_{ij}$ and $b=-c_{ji}$, so $ab=4$. The vector $v=ae_i+2e_j$ satisfies
$v^{\mathsf T}D_I Cv=0$. Positive semidefiniteness implies $Cv=0$. Thus $a c_{ki}+2c_{kj}=0$ for each
$k\notin\{i,j\}$. Both summands are nonpositive, so $k$ is adjacent to neither $i$ nor $j$.
\end{proof}

\section{Perfect theta bases and crystal structures}
\label{sec:middle-theta-stability}
When the generic cluster characters form a basis, they are biperfect, and the crystals
of $\tau$-exact pairs are normal~\cite[Theorem~8.10 and Corollary~8.13]{FeiCrystal}. We use the highest parts from Proposition~\ref{degree} to prove
perfectness for theta functions. We then prove positivity of the divided
powers and deduce normality for exact pairs.

\subsection{Perfectness for monomial derivations}

Tang proved the following perfectness statement for a full-rank extended exchange
matrix when all theta functions are Laurent polynomials~\cite[Proposition~3.2]{Tang}.
See also~\cite[Proposition~5.11]{FeiCox} for injective-reachable seeds of full rank.
The following formulation applies in arbitrary rank.

\begin{theorem}\label{thm:perfect}
Let $A$ be a subalgebra of the seed function field with a basis
$\{\vartheta_g:g\in\mathcal B\}$ of theta functions having finite
principal-coefficient lifts. Fix $a\in F$ with
$\widetilde b_{ak}\le0$ for all $k\in U$, and let
$U_a=\{k\in U:\widetilde b_{ak}<0\}$.
Suppose $u\in\mathbb Z^V$ satisfies $u_a=0$ and
$\operatorname{supp}(u)\cap U\subseteq U_a$.
If $\partial=x^u\partial_{x_a}$ preserves $A$ and is locally
nilpotent on $A$, then $\{\vartheta_g:g\in\mathcal B\}$ is a
normalized perfect basis for $\partial$.

For each $g\in\mathcal B$, the nilpotence degree
$\rho_\partial(\vartheta_g)$ equals $g_a$, and
\[ \ker(\partial^{r+1}|_A)=\operatorname{span}_{\Bbbk}\{\vartheta_g:g\in\mathcal B,\ g_a\le r\}\qquad(r\ge0). \]
Writing $v=u-e_a$, for $g_a>0$ we have $g+v\in\mathcal B$ and
\[ \partial\vartheta_g=g_a\vartheta_{g+v}+\sum_{h_a\le g_a-2}c_h\vartheta_h. \]
The leading map $g\mapsto g+v$ is injective, and
\[ \partial^{g_a}\vartheta_g=g_a!\vartheta_{g+g_av},\qquad \partial^{g_a+1}\vartheta_g=0. \]
\end{theorem}

\begin{proof}
Each element of $A$ is a finite Laurent polynomial in $x_a$ over
$\Bbbk(x_v:v\ne a)$. Since $u_a=0$, a nonzero term of negative
$x_a$-degree survives every power of $\partial$ in characteristic
zero. Local nilpotence therefore implies that every element is
polynomial in $x_a$, and its nilpotence degree equals its ordinary
$x_a$-degree.

By Proposition~\ref{degree}, $\vartheta_g$ has $x_a$-degree $g_a$.
Its highest part $q_g$ is the theta function of index $g$ after freezing
$U_a$. Linear independence of these functions prevents cancellation at
the largest degree in any finite theta sum. This proves the kernel formula.

After freezing $U_a$, every index in the support of $v$ is frozen.
Factorization by frozen monomials gives $x^vq_g=q_{g+v}$ in this
pattern. For $g_a>0$, the part of highest $x_a$-degree in
$\partial\vartheta_g$ is consequently $g_aq_{g+v}$.
Expand the derivative in the basis of $A$. The kernel formula
excludes terms with $h_a>g_a-1$, and comparison of highest
parts gives
$\sum_{h_a=g_a-1}c_hq_h=g_aq_{g+v}$.
The finite theta functions of the frozen pattern are linearly
independent. Hence $g+v\in\mathcal B$, with coefficient $g_a$,
and all other terms have $h_a\le g_a-2$. The leading map is a
translation, hence injective. Applying $\partial^{g_a-1}$ kills
these other terms. Induction gives the formula for the maximal
derivative.
\end{proof}

\subsection{Positivity of the boundary derivations}\label{sec:theta-positivity}

Perfectness determines the leading term of each nonzero divided derivative.
To control the remaining coefficients we make the boundary vertex mutable.
One exchange relation then recovers all the divided derivatives of a given
theta function from a single product.

\begin{theorem}\label{thm:middle-boundary-stability}
Suppose the mutable pattern admits a reddening sequence. The canonical derivations at
reachable sinks and sources preserve $\operatorname{Mid}^+$ and are locally nilpotent there.
The regular theta basis is normalized perfect for each of these derivations.
In this basis every divided power has nonnegative integral matrix entries.

Thus $\operatorname{Mid}^+$ is stable under $U(\mathfrak n_+(C))$.
For an exact system of pairs the derived Kac--Moody action on $\mathcal U^+$
restricts to an integrable action on $\operatorname{Mid}^+$.
\end{theorem}

\begin{proof}
Fix a sink-optimizing seed for $i$. Adjoin invertible principal coefficients
at the mutable vertices $U$. Every regular theta function lifts to
a theta function regular along the original frozen divisors. Indeed, setting the new coefficients
equal to one preserves the minimum exponent of each original frozen variable by Laurent positivity.
The lifted derivation still acts by $R_i=M_i\partial_{x_i}$ and kills the new coefficients.
It suffices to prove positivity on this extension, since its regular theta functions specialize to
regular theta functions and the coefficients of coincident terms add.

The extended exchange matrix now has full column rank. By Proposition~\ref{prop:fullrank},
the theta functions regular along the original frozen divisors form a basis of the corresponding
upper algebra. This algebra is stable under $R_i$ by Theorem~\ref{thm:boundary-derivations}.
For a basis element $\vartheta$ let $N=\deg_{x_i}\vartheta$. By
Theorem~\ref{thm:perfect}, every term of the theta expansion of $R_i^{(k)}\vartheta$
has $x_i$-degree at most $N-k$.

\emph{One additional mutation.}
Make $i$ mutable, setting its entries against the remaining frozen
vertices to zero. These entries played no role in the original exchange
relations. Give $i$ an invertible principal coefficient $t$. The enlarged
exchange matrix has full column rank. The new exchange relation
is $x_i x_i'=1+tM_i$. In the column convention, mutation at $i$ reverses
row $i$ on the columns $U$ and leaves their other entries unchanged,
since $i$ is a sink. The row of $t$ changes from $e_i$ to $-e_i$.

To redden the enlarged pattern, mutate first at $i$ and then follow a
reddening sequence on $U$. The first step negates the $i$th $c$-vector and
leaves the others unchanged. Write $C^{(j)}$ for the principal coefficient
matrix of the pattern on $U$ after $j$ further steps and $r^{(j)}$ for
row $i$ of the enlarged matrix restricted to the columns $U$. We claim
\[ r^{(j)}=r^{(0)}C^{(j)},\qquad r^{(0)}=(-\widetilde b_{iu})_{u\in U}\ge0, \]
where the entries on the right are taken before mutation at $i$.
Indeed, $C^{(0)}$ is the identity. At mutation in $k\in U$, sign
coherence~\cite{GHKK} makes row mutation linear on the cone spanned by
the rows of $C^{(j)}$, proving the formula by induction.

Thus $r^{(j)}_k$ is zero or has the sign of the $k$th $c$-vector.
The entry in row $k$, column $i$ is zero or has the opposite sign,
so the coefficient mutation adds nothing to the $i$th $c$-vector.
It remains $-e_i$ while the remaining columns undergo the given
reddening sequence. This proves reddening for the enlarged pattern.

\emph{Freezing again.}
In either of these adjacent seeds, freeze the variable $s$ at $i$.
We claim that every theta function of the frozen pattern independent
of $t$ and polynomial in $s$ is a theta function of the enlarged pattern.
It is Laurent in this cluster and in the clusters obtained by mutating
at vertices of $U$. It is also Laurent after mutation at $i$, since the
exchange relation substitutes $(1+tM_i)/s'$ for $s$ and only nonnegative
powers of $s$ occur. By full column rank and~\cite[Corollary~1.9]{BFZ}
the function belongs to the localized upper algebra of the enlarged pattern.

Expand this function in the enlarged theta basis by Proposition~\ref{prop:fullrank}.
Valuative independence in both $t$-directions~\cite[Theorem~3.10]{CMMM}
forces the minimum and maximum $t$-exponent of each summand to be zero.
Since the row of $t$ is $\pm e_i$, the exponent of $t$ in the term indexed
by $n$ differs from that of the pointed monomial by $\pm n_i$. Thus $n_i=0$
for every term of every summand. Qin's freezing theorem~\cite[Theorem~5.2]{QinFreeze}
identifies each summand with the theta function of the same degree after
freezing. Linear independence there proves the claim.

\emph{The product formula.}
For a Laurent polynomial $P$ before this extra mutation let $P^\circ$ denote substitution of
$(x_i')^{-1}$ for $x_i$. Taylor expansion gives
\[ (x_i')^N\vartheta=\sum_{k=0}^N t^k(x_i')^{N-k}(R_i^{(k)}\vartheta)^\circ. \]
The left side is a product of two theta functions in the enlarged pattern
by the claim and the cluster monomial property. Expand $R_i^{(k)}\vartheta$
in the theta basis of the first freezing. Substitution sends each basis
element to a theta function of the second freezing, since the principal
$F$-polynomial is unchanged and the coefficient row at $i$ reverses sign.
The degree bound $N-k$ makes each substituted term polynomial in $x_i'$
after multiplication by $(x_i')^{N-k}$. This multiplication translates
the theta degree in the second freezing. The claim now identifies each
term as a theta function in the enlarged pattern, where multiplication
by $t^k$ again translates its degree.

For fixed $k$ the substitution and monomial factor are injective.
Different $k$ give distinct theta functions by their $t$-exponents.
Thus the coefficients of every divided power occur individually in the
theta expansion of the product and are nonnegative integers
by~\cite[Theorem~0.3]{GHKK}.

After specialization, Theorem~\ref{thm:perfect} gives perfectness. For sources apply the
same proof to the opposite pattern and use Proposition~\ref{prop:opposite}.
The remaining assertions follow from Theorems~\ref{thm:boundary-derivations},
\ref{prop:sharp-boundary-serre} and~\ref{thm:exact-multipair}, since theta functions
are homogeneous for the coroot gradings.
\end{proof}

For example, take one mutable variable $x$ with $xy=a+b$, where $a,b$ are frozen,
$b_{xa}=1$, $b_{xb}=-1$ and $(d_x,d_a,d_b)=(1,2,2)$. Then $R_a=x^2\partial_a$ and
$R_a(y^2)=2a+2b$. Perfectness gives the leading term $2a$.
Making $a$ mutable gives $aa'=1+tx^2$. Mutating next at $x$ gives
$y'=(1+ba')/x$, and
\[ (a')^2y^2=(y')^2+2t(1+ba')+t^2x^2. \]
Both terms of the first derivative occur in the coefficient of $t$.

More generally, let $A$ have a theta basis perfect for each member
of a family of boundary derivations $D_j$, $j\in J$, and let
$\rho_j(g)$ be the $D_j$-degree of $\vartheta_g$. Each kernel in
Theorem~\ref{thm:perfect} is spanned by a subset of this basis.
Taking intersections gives, for all integers $n_j\ge0$,
\[ \bigcap_{j\in J}\ker(D_j^{\,n_j+1}|_A) =\operatorname{span}_{\Bbbk}\{\vartheta_g:\rho_j(g)\le n_j\ \text{for all }j\in J\}. \]
Taking all $n_j=0$ gives a theta basis of the common invariant
algebra. When the $D_j$ are the raising operators of a finite-type
exact subsystem, its basis consists of the highest-weight theta
functions for that subsystem.
Compare~\cite[Corollary~8.11]{FeiCrystal} and
\cite[Proposition~5.5]{FeiCox}.

If localized theta functions span $\mathcal U^{\rm loc}$, the
regular subbasis spans $\mathcal U^+$ by
Lemma~\ref{lem:restriction}. Under mutable reddening, Proposition~\ref{prop:fullrank}
gives this spanning property whenever a linear functional is positive on every
nonzero column of $\widetilde B$ in some seed. This includes the case of full column rank. Equality of the localized cluster and upper cluster algebras gives
a second criterion, valid without reddening.

\begin{corollary}\label{prop:theta-spanning-AU}
If $\mathcal A^{\rm loc}=\mathcal U^{\rm loc}$, the theta functions
with finite principal-coefficient lifts form a basis of
$\mathcal U^{\rm loc}$, and their regular subfamily forms a basis
of $\mathcal U^+$. This regular basis is normalized perfect for
every reachable sink derivation.
\end{corollary}

\begin{proof}
The middle algebra contains all cluster monomials
\cite[Theorem~0.3]{GHKK}. Thus
$\mathcal A^{\rm loc}\subseteq\operatorname{Mid}^{\rm loc}
\subseteq\mathcal U^{\rm loc}$, and the assumed equality gives
spanning. Specialized valuative independence gives linear
independence \cite[Theorem~3.10]{CMMM}.
Lemma~\ref{lem:restriction} selects the regular subbasis.
Theorems~\ref{thm:boundary-derivations} and~\ref{thm:perfect}
give its sink perfectness.
\end{proof}

In particular, local acyclicity gives this conclusion by
\cite[Theorem~2]{Muller}.

\begin{question}
Does a reddening sequence imply that the regular finite theta
functions form a basis of $\mathcal U^+$ for every geometric coefficient
system with polynomial frozen variables?
\end{question}

\subsection{Normal theta crystals}
\label{sec:cs-normality}

Let $A$ be a subalgebra of $\mathcal U^+$ with a basis of finite theta
functions, and suppose it is stable under the exact-pair
operators $E_i=R_i$ and $F_i=R_{\sigma(i)}^\star$.
The compatible gradings $H_i=[E_i,F_i]$ make the theta basis
homogeneous, since differences of exponents in a pointed expansion
belong to the span of the mutable exchange vectors, which all $H_i$
annihilate. For a nonzero
vector $a$, write
$\rho_i(a)=\max\{n:E_i^na\ne0\}$ and
$\lambda_i(a)=\max\{n:F_i^na\ne0\}$.

\begin{lemma}\label{lem:cs-inverse}
Let $(E,F,H)$ be an $\mathfrak{sl}_2$-triple acting integrably
on a vector space over a field of
characteristic zero. An $H$-homogeneous normalized $E$-perfect
basis is also normalized $F$-perfect. If $Hb=mb$, then
$\lambda(b)-\rho(b)=m$, where $\rho(b)=\deg_E b$ and $\lambda(b)=\deg_F b$.
The two leading maps are partial inverses.
\end{lemma}

\begin{proof}
Decompose the integrable module into finite-dimensional
simple $\mathfrak{sl}_2$-modules. Filter it by the sums $V^{\le N}$
of the summands of highest weight at most $N$. On weight $m$, for
$N\ge |m|$ of the same parity, this filtration step is
$\ker E^{(N-m)/2+1}$. It also equals $\ker F^{(N+m)/2+1}$ on the same weight.
Thus the basis is adapted to the $F$-kernels and induces a basis of each successive quotient.

Let $b$ have weight $m$ and highest nonzero isotypic component of
highest weight $N$. Then $\rho=(N-m)/2$ and $\lambda=(N+m)/2$,
as each vector has finite support in the direct sum. If $\lambda>0$,
$E$ from weight $m-2$ to weight $m$ on this quotient is an
isomorphism. By $E$-perfectness, this isomorphism sends each induced basis
vector to $\rho+1$ times an induced basis vector. It therefore
determines a bijection of the two bases. On this quotient $EF$
acts on weight $m$ as $(\rho+1)\lambda$, so $F$ acts by the inverse
bijection with coefficient $\lambda$. The remaining terms have weight $m-2$
and highest weight at most $N-2$, hence lowering length at most
$\lambda-2$. If $\lambda=0$, then $Fb=0$. This gives both
normalized perfectness and the inverse arrows, as in the
finite-dimensional case of~\cite[Lemma~5.13]{FeiCox}.
\end{proof}

Write $r_i,l_i$ for the maps on basis indices induced by the leading terms of
$E_i,F_i$. Let $\bar\varpi_i$, $i\in I$, denote the standard basis of the
coroot-coordinate lattice $\mathbb Z^I$. The weight of an index $b$
is $\operatorname{wt}(b)=\sum_i\operatorname{wt}_i(b)\bar\varpi_i$,
where $H_i\vartheta_b=\operatorname{wt}_i(b)\vartheta_b$.
Let $\bar\alpha_j=\sum_i c_{ij}\bar\varpi_i$.
The Cartan brackets and Lemma~\ref{lem:cs-inverse} give the
crystal axioms with these coroot-coordinate weights. On affine
components these are classical weights, with the null root mapped
to zero, as in~\cite[Section~4.4]{FeiCrystal}. The functions $\rho_i$ and $\lambda_i$ count the successive
applications of $r_i$ and $l_i$, respectively. Thus the crystal
is \emph{seminormal}. In a sink-optimizing seed for $i$,
\[ g(r_i b)=g(b)+m_i-e_i\quad\text{if }g_i(b)>0,\qquad \rho_i(b)=g_i(b). \]
Since the rational derivations are independent of the seed, so are
their leading maps.

Let $J$ be an affine Cartan component and let $a_i^\vee>0$ be the coefficients of its canonical
central element in the simple coroots. By Theorem~\ref{thm:symmetrizable-Laurent-growth},
$\sum_{i\in J}a_i^\vee H_i=0$. If $b$ is highest in every color of $J$, then
$\rho_i(b)=0$ and $\operatorname{wt}_i(b)=\lambda_i(b)$ for each $i\in J$.
Thus $\sum_{i\in J}a_i^\vee\lambda_i(b)=0$. Every lowering length $\lambda_i(b)$ is
nonnegative, so each vanishes for $i\in J$. Hence $b$ is isolated in the restriction to $J$.

\begin{corollary}\label{cor:cs-normality}
The theta crystal is normal. For every $J\subseteq I$ of finite
Cartan type, its restriction to the colors in $J$ is a disjoint
union of crystals of finite-dimensional simple
$\mathfrak g(C_J)$-modules.
\end{corollary}
\begin{proof}
The theta functions and the Chevalley derivations have rational coefficients in
every seed. In a finite theta expansion, linear independence therefore
implies that an element with rational Laurent coefficients has rational
theta coefficients. Thus the derivations preserve the $\mathbb Q$-span of
the given basis, and we may extend this span to $\mathbb C$ without
changing any leading arrow. For finite-type $J$, the restricted integrable
module is a direct sum of finite-dimensional simple modules. The union of
their specialized global bases is a perfect basis with the stated component
crystals~\cite{Kashiwara,Lusztig}. The perfect-basis comparison theorem
identifies this crystal with that of the theta basis~\cite[Lemma~5.50 and Theorem~5.55]{BK}.
\end{proof}

\begin{corollary}\label{cor:paired-theta-without-reddening}
Suppose $\mathcal U^+$ has a basis of theta functions with finite
principal-coefficient lifts. Reachable sink boundaries with exact
source partners make this basis normalized perfect for both
collections of derivations. Their leading operators define a normal
crystal with integral
coroot-coordinate weights. In particular, this conclusion holds when
$\mathcal A^{\rm loc}=\mathcal U^{\rm loc}$.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:exact-multipair} gives the integrable action on
$\mathcal U^+$. Theorem~\ref{thm:perfect} gives perfectness for the raising
operators. Lemma~\ref{lem:cs-inverse} gives perfectness for the
lowering operators and identifies the two leading maps as partial
inverses. Now apply Corollary~\ref{cor:cs-normality} and, for the final
assertion, Corollary~\ref{prop:theta-spanning-AU}.
\end{proof}

\begin{corollary}\label{cor:paired-tropical-crystals}
Assume reddening and exact source partners for the sink
boundaries in $I$. Then $\mathcal B_\theta^+$ is a normal crystal. Its raising maps are $r_i$, and its lowering maps are
$l_i=r_{\sigma(i)}^\star$. The commutators $[R_i,R_{\sigma(i)}^\star]$ act by the integral
coroot weights.
\end{corollary}
\begin{proof}
Apply the preceding rank-one and finite-type arguments to the
stable regular middle algebra of
Theorem~\ref{thm:middle-boundary-stability}.
\end{proof}

As in Section~\ref{sec:regular-theta-cones}, write $a=\Phi_i(g)$ for
the $g$-vector in a sink-optimizing seed for $i$. Translation in this seed gives
\[ r_i^ng=\Phi_i^{-1}(a+nv_i),\qquad l_i^ng=\Phi_i^{-1}(a-nv_i), \]
for $0\le n\le\rho_i(g)$ and
$0\le n\le\lambda_i(g)$, respectively.
Proposition~\ref{prop:exact-pair-criterion} tests whether a given source is the exact partner of $i$.

Recall from Section~\ref{sec:compatible-weights} that $[q_i]$ is the degree of $R_i$ in the
universal rational grading $L_\mathbb Q$. When can we extend the coroot grading so that the
simple roots are linearly independent?

\begin{proposition}\label{prop:cs-full-weights}
The coroot grading extends by compatible linear gradings to a
full realization with independent simple roots if and only if
the classes of $q_i$ are linearly independent in $L_\mathbb Q$.
Equivalently,
\[
 \operatorname{rank}\begin{pmatrix}B_{U,V}\\ (q_i)_{i\in I}\end{pmatrix}
 =\operatorname{rank}(B_{U,V})+|I|.
\]
When this holds, $|I|-\operatorname{rank}C$ additional integral
gradings suffice, with a suitable integral weight lattice.
\end{proposition}
\begin{proof}
On the span of the independent classes $q_i$, the existing
coroot grading has matrix $C$. Choose rational forms separating
its kernel, extend them to $L_\mathbb Q$, and clear denominators.
Together with the coroot forms, they send the $q_i$ to independent
integral vectors, which serve as the simple roots. The ambient weight space has dimension
$2|I|-\operatorname{rank}C$. Conversely, a relation among the
$q_i$ would give the same relation among simple roots in every
compatible realization. If the weight lattice is prescribed in
advance, integrality may require an additional primitivity
condition.
\end{proof}

Adjoining frozen variables can preserve the exact pairs only under the coefficient constraints of
Proposition~\ref{prop:spectator-cone}. Such extensions need not make the simple-root degree classes
independent, as the rank-two Lagrangian Grassmannian in Section~\ref{sec:lagrangian-grassmannians} shows.

\section{Weyl symmetries and simple affine crystals}
\label{sec:theta-crystal-symmetries}

\subsection{Weyl group actions and Lusztig involutions}
\label{sec:cs-tits}

Let $A\subseteq\mathcal U^+$ be a subalgebra with a basis of finite theta functions, and suppose the exact-pair
operators $E_i,F_i$ preserve $A$. Write $r_i,l_i$ for the raising and lowering maps of the
normal crystal of Section~\ref{sec:cs-normality}. The \emph{string reflection} in color $i$ is
\[ s_i b=\begin{cases}l_i^{\operatorname{wt}_i(b)}b,&\operatorname{wt}_i(b)\ge0,\\ r_i^{-\operatorname{wt}_i(b)}b,&\operatorname{wt}_i(b)<0.\end{cases} \]
It is an involution and sends weight $\nu$ to
$\nu-\nu(h_i)\bar\alpha_i$. In an $i$-sink-optimizing seed,
$g(s_i b)=g(b)-\operatorname{wt}_i(b)(m_i-e_i)$.
On each finite-type rank-two restriction, normality identifies
these reflections with Kashiwara's Weyl group action on a union of
highest-weight crystals~\cite[Theorem~11.1]{KashiwaraWeyl}.
Hence they satisfy every finite braid relation and define an action
of the Weyl group on the crystal. Tropical transport gives this
action in every seed.

Local nilpotence also defines algebra automorphisms
$\dot s_i=\exp(E_i)\exp(-F_i)\exp(E_i)$.
For $h$ in the coroot lattice $\bigoplus_{i\in I}\mathbb Z h_i$
and a vector $a$ of weight $\nu$, define $\Theta_h(a)=(-1)^{\nu(h)}a$.
With $\alpha_i(h_j)=c_{ji}$, the standard Tits relations \cite{Kac,KacPeterson} give
\[ \dot s_i^2=\Theta_{h_i},\qquad \dot s_i\Theta_h\dot s_i^{-1}=\Theta_{h-\alpha_i(h)h_i},\qquad \Theta_h\Theta_{h'}=\Theta_{h+h'},\quad\Theta_{2h}=1, \]
together with the braid relations. For the Tits extension acting in the setting of quivers with
potential, see~\cite[Theorem~8.16]{FeiCrystal}.

Let $A_{\le N}^{(i)}$ be the sum of the
$i$th $\mathfrak{sl}_2$-summands of highest weight at most $N$, and set
$N_i(b)=\rho_i(b)+\lambda_i(b)$. The action of $\dot s_i$ on the associated graded is
\[ \dot s_i\vartheta_b\equiv(-1)^{\lambda_i(b)}\vartheta_{s_i b}\pmod{A_{\le N_i(b)-1}^{(i)}}. \]
Compare the perfect-basis formula in~\cite[Corollary~8.17]{FeiCrystal}. To fix the sign convention,
identify an associated-graded string with $X^{N-q}Y^q$, where
$q=\rho_i$, $E_i=X\partial_Y$, and $F_i=Y\partial_X$.
The lift sends $X$ to $-Y$ and $Y$ to $X$, giving the sign
$(-1)^{N-q}=(-1)^{\lambda_i}$. Lower filtration terms may be
present in the action on individual theta functions.

For a set $J\subseteq I$ of finite Cartan type, the longest Weyl group element $w_{0,J}$
defines opposition on $J$ by $w_{0,J}\alpha_i=-\alpha_{i^*}$. If $\mathcal H_\lambda$
denotes the $J$-highest elements of restricted $J$-weight $\lambda$,
normality identifies the restricted crystal with
$\coprod_\lambda B_J(\lambda)\times\mathcal H_\lambda$.
Let $\xi_\lambda$ be the Lusztig involution on
$B_J(\lambda)$, characterized by exchanging highest and lowest
elements and satisfying
$\xi_\lambda r_i=l_{i^*}\xi_\lambda$~\cite[Section~2.4]{Lenart}.

Write $\xi_J$ for the involution acting by $\xi_\lambda$ on each connected $J$-component. For the
crystal of supported presentation weights, the corresponding
factorization appears in~\cite[Proposition~6.5]{FeiCrystal}.

\begin{proposition}\label{prop:theta-lusztig-factorization}
Suppose the exact pairs $(i,\sigma(i))$, $i\in J$, give a normal $J$-crystal on $\mathcal B_\theta^+$.
Let $\Phi$ be an opposite cluster automorphism preserving this basis, with action $\kappa$ and frozen
permutation $\pi$. Then
\[ \kappa r_i=l_{i^*}\kappa\ \ (i\in J) \quad\Longleftrightarrow\quad \pi(i)=\sigma(i^*)\ \ (i\in J). \]
Under these equivalent conditions there are unique permutations $p_\lambda$ of $\mathcal H_\lambda$ such that
\[ \kappa(b,h)=(\xi_\lambda(b),p_\lambda(h)). \]
Thus $\kappa=\xi_J$ precisely when $\kappa$ preserves every connected $J$-component. Under mutable
reddening, the regular basis is preserved automatically. If $\kappa=\xi_J$, its induced mutable map
$\xi_{\mathrm{mut}}$ then satisfies
\[ \xi_{\mathrm{mut}} \gamma_\mu\xi_{\mathrm{mut}}=\gamma_\mu^{-1},\qquad \gamma_\mu=\xi_{\mathrm{mut}}\circ(Ns_\mu),\qquad (Ns_\mu)^2=\Id . \]
Here $s_\mu$ is the mutable part of the tropical map of $\Phi$ from $B$ to $-B$,
$N(p)=-p$, and $\gamma_\mu$ is normalized reddening on mutable degrees.
\end{proposition}
\begin{proof}
Since $\Phi$ permutes the theta basis, conjugating the derivations as in
Proposition~\ref{prop:theta-boundary-naturality} also transports their leading maps.
Hence $\kappa r_i=r^\star_{\pi(i)}\kappa$, while
$l_{i^*}=r^\star_{\sigma(i^*)}$ by exactness. Distinct source operators are distinguished by their string
lengths on the frozen variables. Indeed, in a source-optimizing seed $R_j^\star$ kills $x_f$ for $f\ne
j$ and sends $x_j$ to its canonical monomial, which it kills. Thus the source string length of $x_f$ in
color $j$ is $\delta_{jf}$. This proves the equivalence. Taking partial inverses now gives $\kappa
l_i=r_{i^*}\kappa$.
Thus $\xi_J\kappa$ commutes with all $J$-arrows. It preserves their string lengths and hence their
differences, the restricted coroot coordinates. It therefore permutes the highest elements of each weight
$\lambda$. Every element of a component is obtained from its highest element by lowering operators, so this
permutation determines $\xi_J\kappa$ throughout the component. This proves the formula and the component
criterion.

Under reddening, Proposition~\ref{prop:theta-boundary-naturality} gives basis preservation. Every mutable
degree has a primitive regular lift, so $\kappa=\xi_J$ implies $\xi_{\mathrm{mut}}^2=\Id$ on the whole
mutable lattice. Proposition~\ref{prop:theta-dt-reversal} gives the asserted identities.
\end{proof}

In particular, $\kappa^2=\Id$ if and only if each $p_\lambda$ is involutive. A grading preserved by
$\Phi$ forces $p_\lambda=\Id$ if it is constant on $J$-components and distinguishes their highest
elements of weight $\lambda$.

\subsection{The relative DT square}

Assume mutable reddening and choose exact pairs $(i,\sigma(i))$, $i\in I\subseteq F$. Write
$I'=\sigma(I)$. For $M\subseteq F$, let $B_M$ be the seed obtained from $B$ by deleting the
frozen vertices outside $M$. The specialization $\rho_M$ sets the corresponding variables equal
to $1$ as in Corollary~\ref{cor:theta-coefficient-deletion}.

Starting from $B_I$, apply the inverse of the normalized reddening transformation twice and then
relabel each frozen vertex $i$ as $\sigma(i)$. This gives a direct cluster isomorphism
$\Psi:B_I\to B_{I'}$, the \emph{relative DT square}. Indeed, the negative of the frozen exchange
vector $\mathbf a_i=B_{i,U}$ mutates as a mutable $g$-vector. Since $T(p)=-\gamma_\mu(-p)$,
two applications of the inverse send $\mathbf a_i$ to
$T^{-2}\mathbf a_i=\mathbf a_{\sigma(i)}$ by Corollary~\ref{cor:tropical-lemma-429}.
Theorem~\ref{thm:exact-multipair} gives $d_i=d_{\sigma(i)}$, so the relabeling also preserves
the symmetrizing weights. On mutable tropical points, $\Psi$ acts by $\gamma_\mu^{-2}$.

Fix an opposite cluster involution $K$ of $B_I$. Write $\omega$ for its permutation of the
frozen vertices and $k$ for its action on mutable tropical points. A \emph{lift} of $\Psi K$ is
an opposite cluster involution $\Phi$ of $B$ satisfying $\rho_{I'}\Phi=\Psi K\rho_I$.

For $S\subseteq I$ of finite Cartan type, let $i\mapsto i^*$ denote opposition on $S$, and let
$A_S^+=\bigcap_{i\in S}\ker E_i$ be the algebra of $S$-highest vectors in $\operatorname{Mid}^+$.
Write $n_S$ for the representative of the longest Weyl group element $w_{0,S}$ obtained from
$n_i=\dot s_i^{-1}$ along a reduced word.

\begin{theorem}\label{thm:relative-dt-lusztig}
If $F=I\cup I'$, then $\Psi K$ has a unique lift.

For any lift $\Phi$, the induced action on the regular theta crystal is Lusztig's involution $\xi_S$
if and only if $\omega(i)=i^*$ for all $i\in S$ and $\Phi$ agrees with $n_S$ on $A_S^+$.
If such a lift exists, it is unique and its action $\xi_{S,\mathrm{mut}}$ on mutable tropical
points satisfies
\begin{equation}\label{eq:relative-lusztig-product}
 \gamma_\mu^{-2}=\xi_{S,\mathrm{mut}}k,\qquad \xi_{S,\mathrm{mut}}=\gamma_\mu^{-1}k\gamma_\mu .
\end{equation}
\end{theorem}

\begin{proof}
If a lift exists, specialization determines its frozen permutation $\pi$ on $I$, and
reversal of exact pairs determines it on $I'$ by uniqueness of their partners. Thus
\begin{equation}\label{eq:relative-pair-marking}
 \pi(i)=\sigma(\omega(i)),\qquad \pi(\sigma(i))=\omega(i)\qquad(i\in I).
\end{equation}
We check consistency without assuming the existence of a lift. If $f=\sigma(i)\in I$, then $(i,f)$ survives
in $B_I$. Its opposite image under $K$ is
$(\omega(f),\omega(i))$ by Proposition~\ref{prop:theta-boundary-naturality}, so
Corollary~\ref{cor:theta-coefficient-deletion} gives $\sigma(\omega(f))=\omega(i)$.
Thus \eqref{eq:relative-pair-marking} defines a weight-preserving involution on $I\cup I'$.

Specialize all frozen variables to $1$. Now $K$ reverses $\gamma_\mu$, and $\Psi K$
acts on the common coefficient-free pattern by the involution
$b=\gamma_\mu^{-2}k=\gamma_\mu^{-1}k\gamma_\mu$. Let $s$ be the tropical degree change
of $\Psi K$ to the opposite pattern and write $N(a)=-a$. By Proposition~\ref{prop:theta-dt-reversal},
$Ns=b\gamma_\mu$. Since $b$ reverses $\gamma_\mu$, we have $(Ns)^2=1$. Thus $L=sN=N(Ns)N$ is also an involution.
For a word representing $\Psi K$ to give an opposite identification with frozen permutation $\pi$,
the condition at $f$ is $\mathbf a_{\pi(f)}=L(\mathbf a_f)$. It holds on $I$ by construction.
In particular $L(\mathbf a_{\omega(i)})=\mathbf a_{\sigma(i)}$, giving the required condition
on $I'$ as well. These vectors and their symmetrizing weights determine the frozen entries of
the extended exchange matrix. Hence every weight-preserving involution extending the prescribed
permutation and satisfying this condition gives an opposite identification. Mutation commutes
with setting the other frozen variables to $1$, giving the required specialization.
By Proposition~\ref{prop:theta-dt-reversal}, it permutes primitive theta
functions according to $b$ and frozen variables according to $\pi$. Both permutations
are involutions. Since each regular theta function is a frozen monomial times a
primitive one, the square fixes every seed variable. In particular coverage gives existence and uniqueness.

Now let $\Phi$ be a lift. By Proposition~\ref{prop:theta-lusztig-factorization} and
\eqref{eq:relative-pair-marking}, it sends each raising arrow of color $i\in S$ to a lowering
arrow of color $i^*$ precisely when $\omega(i)=i^*$ for all $i\in S$.
It then acts by $\xi_S$ precisely when it takes each highest theta function to the lowest
one in the same component. We claim that for an $S$-highest element $g$ this lowest function
is $n_S\vartheta_g=\vartheta_{w_{0,S}g}$. Indeed, on an $i$-highest vector of weight $\nu$,
$n_i$ acts by $F_i^{(\nu(h_i))}$. At each step of a reduced word for $w_{0,S}$, the inverse
of the preceding Weyl element takes the next simple root to a positive root. The current
vector is therefore $i$-highest for that step, and the divided-power formula
of Theorem~\ref{main:theta} for the source derivation takes it to the opposite end of its
string. This proves the claim. Since the highest theta functions form a basis of $A_S^+$, the
component condition is exactly agreement with $n_S$ on $A_S^+$.

Two lifts acting by $\xi_S$ agree on every seed variable, hence on the function field.
For such a lift $b=\xi_{S,\mathrm{mut}}$, which gives \eqref{eq:relative-lusztig-product}.
\end{proof}

Corollary~\ref{cor:finite-highest-theta-test} reduces the comparison on $A_S^+$ to a finite set
of highest weight elements. Once $\Phi$ and $n_S$ agree there, it suffices to check opposition for the
colors $i\in S\cap\sigma(S)$ with $\sigma(i)\in S$. In particular, if $S\cap\sigma(S)=\varnothing$,
agreement on $A_S^+$ alone characterizes the Lusztig lift.

To see the reduction, fix $i\in S$. If $\sigma(i)\notin S$, the variable $x_{\sigma(i)}$ is
$S$-highest, with lowering lengths $\delta_{ij}$ for $j\in S$. The lowest element of its
component has raising lengths $\delta_{i^*j}$. Since $\Phi(x_{\sigma(i)})=x_{\omega(i)}$ is
that lowest element, its raising lengths $\delta_{\omega(i)j}$ give $\omega(i)=i^*$. If $i\notin\sigma(S)$,
then $x_i$ is $S$-lowest. Since $\Phi$ sends the highest element of its component to $x_i$ and
$\Phi^2=\Id$, its image $x_{\sigma(\omega(i))}$ is the highest element of that component.
Comparing lowering lengths again gives $\omega(i)=i^*$.

When $I\cup I'\ne F$, a lift exists precisely when the involution $L=sN$ from the proof
preserves the multiset of uncovered exchange vectors at each symmetrizing weight. Match the
vertices over the two vectors of each two-element orbit by a bijection,
and choose an involution on the vertices over each fixed vector. These choices give all lifts.
When a lift exists, it is unique precisely when the uncovered vectors of each weight are distinct.
For a Lusztig lift, every $x_f$ with $f\notin S\cup\sigma(S)$ must be fixed, since all
$E_i,F_i$ for $i\in S$ kill it.
Thus a lift fixing the uncovered vertices exists precisely when $L(\mathbf a_f)=\mathbf a_f$
for each of them. The opposition and highest-vector tests then decide whether it acts by $\xi_S$.

Consider the skew-symmetric seed with exchange relation $xx'=1+fg$ and sinks $f,g$ in the $x$-chart. The pairs $(f,g)$ and
$(g,f)$ are exact. Their sink multipliers are $x$, their
source multipliers are $x'$, and $R_f x'=g$, $R_g x'=f$. Take both pairs. For
$S=\{f,g\}$ the Cartan type is $A_1\times A_1$, with trivial opposition. The common
highest algebra is $\Bbbk[x]$. Its elements are Laurent polynomials in $x$ alone, and
a negative power of $x$ introduces a denominator $1+fg$ in the $x'$-chart.
Here $\Psi$ interchanges $f,g$ and fixes $x,x'$, and
$n_S x=F_fF_g x=x'$. The opposite involution exchanging $x,x'$
and fixing $f,g$ agrees on the highest algebra, but \eqref{eq:relative-pair-marking} gives
$\omega(f)=g$. For $S=\{f\}$ the opposite involution exchanging both $x,x'$ and $f,g$
has $\omega=\Id$. On the highest element $x$ its value is $x'$, whereas $n_f x=F_f x=f$.

\begin{corollary}\label{cor:dt-transport}
If $I=F$, then $\Psi$ is a direct automorphism of the full pattern sending color $i$ to $\sigma(i)$.
Every opposite cluster automorphism reverses $\Psi$ on the theta basis, and
$\Psi\xi_S\Psi^{-1}=\xi_{\sigma(S)}$. If $\xi_S$ has an opposite cluster realization,
then $\xi_{\sigma^j(S)}\xi_S=\Psi^{2j}$ for every $j\in\mathbb Z$.
\end{corollary}

\begin{proof}
An opposite cluster automorphism with frozen permutation $\pi$ reverses the exact pairs.
Their uniqueness gives $\pi\sigma\pi^{-1}=\sigma^{-1}$. The same automorphism conjugates
$\gamma_\mu$ to its inverse on mutable degrees, so the formulas on primitive
lifts in Corollary~\ref{prop:relative-theta-translation} and Proposition~\ref{prop:theta-dt-reversal}
give reversal on the full basis. Direct naturality carries each $S$-component and its
extremal elements to a $\sigma(S)$-component. This proves the conjugation formula, whose
$j$th iterate gives the last identity when $\xi_S$ reverses $\Psi$.
\end{proof}

\subsection{Simple affine crystals}\label{sec:simple-theta}

Fix a set $I$ of sink colors. In a reference seed let
\[ P_I=\sum_{u\in U}\Z B_{u,V}+\sum_{i\in I}\Z q_i\subseteq\Z^V,\qquad q_i=g(M_i)-e_i. \]
Let $\gamma\colon\Z^V\to A$ assign degrees in an abelian group $A$ to
the seed variables. We call the grading \emph{invariant} if $\gamma(P_I)=0$.
Then the exchange relations are homogeneous and the raising derivations
have degree zero. For exact pairs the lowering derivations also have degree
zero, since the shifts of a pair are opposite modulo the mutable rows.

Assume reddening and write $P_0=\ker\gamma$ and $P_{0,\mathbb R}$ for its
real span. The following conditions are equivalent.
\begin{enumerate}
\item Some nonzero homogeneous piece of $\operatorname{Mid}^+$ is finite dimensional.
\item The degree-zero piece consists of scalars.
\item $\mathcal C^+\cap P_{0,\mathbb R}=\{0\}$.
\item Every homogeneous piece is finite dimensional.
\end{enumerate}
Indeed, $\vartheta_g$ is homogeneous of degree $\gamma(g)$. If the
intersection in (3) is nonzero, it contains a nonzero rational vector by
Corollary~\ref{cor:regular-theta-cone}. Clearing denominators in a lattice
basis of $P_0$ gives a nonzero $v\in P_0\cap\mathcal C^+$. For any regular
$g$ the points $g+nv$, $n\ge0$, give infinitely many linearly independent
theta functions of the same degree. This applies also to $g=0$.

Conversely, under (3) each nonempty slice of $\mathcal C^+$ parallel
to $P_{0,\mathbb R}$ has zero recession cone and hence is bounded.
Each degree fiber lies in such a slice, and the slice through zero is
$\{0\}$. Containment suffices here, since torsion in $A$ can make the
fiber a proper subset of the lattice points of the slice.

Thus an invariant grading with finite-dimensional pieces exists exactly
when $\mathcal C^+\cap\operatorname{span}_{\mathbb R}P_I=\{0\}$. Indeed,
every invariant kernel contains $P_I$, and the quotient map to $\Z^V/P_I$
has kernel $P_I$.

In affine type we use the finite root system of the loop realization
\cite[Chapters~6--8]{Kac}. We number the affine node so that $\mathsf e_0$
has loop degree one. Deleting it gives the finite system, of type $B_n$
in type $A_{2n}^{(2)}$. Write $\delta=\sum_i a_i\alpha_i$ for the primitive
null root, with $a_0=1$, and $\bar\eta$ for the finite part of a root degree
$\eta$. At level zero we regard weights modulo $\delta$ as finite weights.

A crystal element is \emph{extremal} if each of its Weyl translates lies at
an end of every simple string. It is \emph{dominant extremal} if its finite
weight is also dominant. A finite normal level-zero crystal is \emph{simple}
if its extremal weights form one Weyl orbit and one of them has multiplicity
one \cite[Definition~4.9]{KashiwaraLevelZero}. The Weyl action then gives
multiplicity one throughout the orbit.

\begin{theorem}\label{thm:simple-theta}
Suppose the mutable pattern admits reddening and the colors in $I$ have exact source
partners and a connected affine Cartan matrix. If some nonzero homogeneous piece of
$\operatorname{Mid}^+$ for an invariant grading is finite dimensional, every connected
component of the theta crystal on $I$ is simple.
\end{theorem}

Each path of raises contributes a positive coefficient to the corresponding
product of simple raising derivations. We will show that each such product
of finite weight change zero preserves every dominant extremal theta line. The main point
is to prove this for the imaginary root spaces. We work over $\mathbb C$,
as in Corollary~\ref{cor:cs-normality}.

\emph{Extension of coefficients.}
Use the invertible matrix $\widehat B$ of Lemma~\ref{lem:boundary-hamiltonian}.
Invert the auxiliary variables $z$ and give them degree zero both for
the invariant grading and for the original coroot gradings. The extended
mutable rows and the shifts of the lifted $R_i$ project to their original
values. Thus these gradings extend, with the same degrees for the $R_i$.
The Cartan matrix is unchanged by the proof of that lemma, so the same
positive Serre relations hold by Theorem~\ref{prop:sharp-boundary-serre}.
We use only the raising derivations on the extension. Until the end of the
proof we write $B,D,R_i,V$ for the extended data.

In one seed lift each regular theta function with auxiliary coordinates zero.
All its other lifts are Laurent monomial multiples in $z$. Since specialization
at $z=1$ preserves the original frozen orders, these chosen lifts form
a basis over $A_z=\mathbb C[z^{\pm1}]$ of the upper algebra regular along
the original frozen divisors by Proposition~\ref{prop:fullrank}. Each
homogeneous piece is therefore finite free over $A_z$. Write $K=\mathbb C(z)$.

If a product of simple raises kills a theta function, it kills its lift.
Indeed, the lifted product has nonnegative coefficients on theta functions
by Theorem~\ref{thm:middle-boundary-stability}. We can first clear negative
powers of the $z$, since the raises kill these variables. Every term
specializes to a regular theta function, so no nonzero term can disappear
by cancellation at $z=1$.

\emph{A Poisson identity.}
For a frozen exponent $s$, including auxiliary coordinates, let
$K_s=x^{-s}\{x^s,-\}$ and write $\langle s,s'\rangle=s\Lambda(s')^{\mathsf T}$,
where $\Lambda=B^{-1}D$. These Euler derivations and pairings are independent of the seed.
Let $\tau_i=\zeta_i-e_i$ and $\tau_\beta=\sum_i m_i\tau_i$ for
$\beta=\sum_i m_i\alpha_i$. In a sink-optimizing seed $M_i/x_i=x^{-B_{i,V}+\tau_i}$,
where the row now includes the auxiliary entries. Hence
\begin{equation}\label{eq:affine-euler}
 [K_s,R_i]=(\langle s,\tau_i\rangle+d_i s_i)R_i,\qquad
 d_i(\tau_j)_i+d_j(\tau_i)_j=-d_i c_{ij}.
\end{equation}
The second identity follows from Section~\ref{sec:cartan-mixed-degrees} and
$(\tau_i)_i=-1$.

Let $\mathfrak g$ be the full affine Lie algebra with Chevalley generators
$\mathsf e_i,\mathsf f_i,h_i$. Normalize its invariant form by
$(\alpha_i,\alpha_j)=d_i c_{ij}$. Write $R_X$ for the action of $X\in U(\mathfrak n_+)$
given by $\mathsf e_i\mapsto R_i$. These operators are $K$-linear, whereas the
Poisson bracket need only be $\mathbb C$-bilinear.
Let $\iota$ be the isometric Lie involution exchanging $\mathsf e_i$ and $\mathsf f_i$
and negating the Cartan subalgebra. Fix $f\in I$ and take the Verma module of
fundamental highest weight $\Lambda_f$ with highest vector $v_f$. By the
Poincar\'e--Birkhoff--Witt theorem we have a linear map
\[ \Phi(Xv_f)=R_{\iota(X)}x_f\qquad (X\in U(\mathfrak n_-)). \]
For each positive root $\eta$ choose dual bases $p_{\eta,j}$ of $\mathfrak g_\eta$
and $q_{\eta,j}$ of $\mathfrak g_{-\eta}$ for the invariant form.

\begin{lemma}\label{lem:theta-poisson-coordinate}
For a vector $t$ of weight $\Lambda_f-\beta$, with $\beta=\sum_jm_j\alpha_j$, write $u=\Phi(t)$ and $S=e_f+\tau_\beta$.
As derivations of the extended function field,
\begin{equation}\label{eq:theta-poisson-coordinate}
 \{u,-\}-uK_S=-\sum_{\eta,j}\Phi(\iota(q_{\eta,j})t)\,R_{p_{\eta,j}}.
\end{equation}
\end{lemma}

\begin{proof}
Only $\eta$ with $\beta-\eta$ in the nonnegative span of the simple roots contribute.
Denote the two sides by $A_t,B_t$. Both vanish at $v_f$. We show that each satisfies
\[ A_{\mathsf f_i t}=[R_i,A_t]-d_i(\Lambda_f-\beta)(h_i)uR_i. \]
For the left side, write $\rho=M_i/x_i$. Lemma~\ref{lem:boundary-hamiltonian}
gives $d_iR_i=\rho K_{\tau_i}-\{\rho,-\}$. The Jacobi identity yields
\[ [R_i,\{u,-\}]=\{R_i u,-\}+(K_{\tau_i}u)R_i-(R_i u)K_{\tau_i}. \]
By~\eqref{eq:affine-euler},
$K_su=(\langle s,S\rangle+\sum_j m_jd_js_j)u$.
Thus the coefficient of $uR_i$ in $[R_i,A_t]-A_{\mathsf f_i t}$ is
$d_i S_i+\sum_j m_jd_j(\tau_i)_j=d_i(\Lambda_f-\beta)(h_i)$.

For $B_t$ we use the following identity, with the two indices on the dual bases
suppressed and the sum taken degree by degree.
\[ \sum\bigl([\mathsf e_i,q]\otimes p+q\otimes[\mathsf e_i,p]\bigr) =d_i h_i\otimes\mathsf e_i. \]
Indeed, in each bidegree $(-\eta,\eta+\alpha_i)$ the two sums cancel by
invariance. The remaining term comes from $[\mathsf e_i,\mathsf f_i]=h_i$ and
$(\mathsf e_i,\mathsf f_i)=1/d_i$. Apply $\iota$ in the first factor, act on $t$
there and apply $\Phi$. In the second factor use the action by derivations.
Since $\iota(h_i)=-h_i$ and $\Phi(\mathsf f_i t)=R_i u$, this gives
$[R_i,B_t]-B_{\mathsf f_i t}=d_i(\Lambda_f-\beta)(h_i)uR_i$.
Induction proves the identity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:simple-theta}]
Choose a linear functional $\xi$ positive on the finite simple roots and
injective on the finite weight lattice. The finite part of every real root
is a root of the finite system or, in type $A_{2n}^{(2)}$, possibly twice
a short root. In particular $\xi$ is nonzero on each such finite part.

\emph{Imaginary root operators.}
We consider the following condition on a function $b$.
\begin{equation}\label{eq:positive-finite-annihilation}
 R_X b=0\qquad
 (X\in\mathfrak g_\eta,\ \eta>0,\ \xi(\bar\eta)>0).
\end{equation}
We show that if $b$ is a theta lift satisfying~\eqref{eq:positive-finite-annihilation},
then $R_H b\in A_z b$ for all $H\in\mathfrak g_{n\delta}$, $n>0$.

Call $\beta$ a degree of $\Phi$ if $\Phi$ is nonzero on weight $\Lambda_f-\beta$.
Only finitely many $\bar\beta$ occur. The images have finite weights
$\wt(x_f)+\bar\beta$ and lie in the homogeneous piece of $x_f$, which
is finite dimensional over $K$ after extending scalars.
Choose a degree $\beta_*$ maximizing $\xi(\bar\beta)$ and of least height among
those maximizers. Take $t_*$ of weight $\Lambda_f-\beta_*$ with $a=\Phi(t_*)\ne0$.

Fix $H\in\mathfrak g_{n\delta}$, $n>0$, and set $T_H=(R_Ha)/a$.
Apply~\eqref{eq:theta-poisson-coordinate} to $t_*$ and $\iota(H)t_*$, and evaluate
both identities on any function $b$ satisfying~\eqref{eq:positive-finite-annihilation}.
The real-root terms vanish. Those with positive finite part kill $b$, and those with
negative finite part would increase $\xi(\bar\beta)$ in the argument of $\Phi$.
For $q\in\mathfrak g_{-k\delta}$, $k>0$, minimality of the height gives
$\Phi(\iota(q)t_*)=0$. Applying $R_H$ gives $\Phi(\iota(H)\iota(q)t_*)=0$.
Consequently
\[ \Phi(\iota(q)\iota(H)t_*)=\Phi([\iota(q),\iota(H)]t_*) =(n\delta,\Lambda_f)(q,H)a. \]
Indeed, imaginary root spaces consist of Cartan modes, so the bracket
vanishes for $k\ne n$ and is central for $k=n$. In the latter case
invariance and the isometry $\iota$ give
\[ ([\iota(q),\iota(H)],h)=n\delta(h)(q,H),\qquad (n\delta,\Lambda_f-\beta_*)=(n\delta,\Lambda_f)=n a_f d_f>0. \]
Here $h$ is any Cartan element and $\delta$ is orthogonal to the root
lattice. This calculation also applies to the opposite Cartan eigenspaces
in the twisted loop realization~\cite[Chapters~6--8]{Kac}.

Duality gives $\sum_j(q_{n\delta,j},H)p_{n\delta,j}=H$.
Since $\Phi(\iota(H)t_*)=R_H a$, the quotient rule now gives
\begin{equation}\label{eq:theta-imaginary-action}
 \{T_H,b\}=T_H K_{\tau_{n\delta}}b-(n\delta,\Lambda_f) R_H b .
\end{equation}
Both $a$ and $R_Ha$ satisfy~\eqref{eq:positive-finite-annihilation} by maximality,
so $T_H$ does too. By~\eqref{eq:affine-euler},
$[K_{\tau_\gamma},R_X]=-\tfrac12(\gamma,\gamma)R_X$ for a root vector of degree
$\gamma$. Indeed, the coefficient is $\sum_i m_i d_i(\tau_\gamma)_i$ for
$\gamma=\sum_i m_i\alpha_i$. As $(\delta,\delta)=0$, $K_{\tau_{n\delta}}$ commutes
with $R_H$ and $a$ is an eigenvector for $K_{\tau_{n\delta}}$. Hence $K_{\tau_{n\delta}}T_H=0$. Taking $b=T_H$ in
\eqref{eq:theta-imaginary-action} gives $R_HT_H=0$, since $\Lambda_f$ has positive level.

Thus $R_H^m a=T_H^m a$ for all $m\ge0$. Apply the characteristic polynomial
of $R_H$ on the finite free $A_z$-module containing $a$. Since $a\ne0$,
the same monic polynomial annihilates $T_H$. The extended function field
is purely transcendental over $K$, so $T_H\in K$. Since $A_z$ is integrally
closed, in fact $T_H\in A_z$.

For a theta lift $b$, every $K_s$ with $s$ frozen acts by a scalar, since
the mutable exchange rows pair trivially with $s$. Hence
$\{T_H,b\}=\sum_j z_j(\partial_{z_j}T_H)K_{e_{z_j}}b$ belongs to $A_z b$.
Equation~\eqref{eq:theta-imaginary-action} gives $R_H b\in A_z b$ as claimed.

\emph{Paths of raises.}
Let $\mathcal B$ be a connected component. It is finite, and every element can be
reached from every other by raises alone. Indeed, the elements reachable from one
element form a union of upper segments of $i$-strings for each $i$. On any such segment
the sum of the $i$th coroot weights is nonnegative and is positive for a nonempty proper
segment. The positive comarks and level zero force all these sums to vanish. Hence the
reachable set is closed under lowering as well.

Any element maximizing $\xi$ on weights in the component is extremal.
If a Weyl translate admitted both moves of one color, transporting its two neighbors
back would give opposite weight changes by the finite part of a real root, contradicting
maximality.

Take any extremal element and translate it to an element $b_0$ of dominant finite
weight $\lambda$. Its theta function satisfies~\eqref{eq:positive-finite-annihilation}
in the original seed. Indeed, each string reflection along a Weyl word acts on its
theta function up to sign by the corresponding Tits representative. This follows from
the maximal divided power formulas at the string ends. For a real root
$\eta=w\alpha_i$ with positive finite part, the $i$th coroot pairing at
$w^{-1}\lambda$ is nonnegative by dominance and level zero. The corresponding
translate lies at the upper end of its $i$-string. Conjugating the simple raising
operator gives the assertion for $\eta$.

Order a Poincar\'e--Birkhoff--Witt basis of $U(\mathfrak n_+)$ with negative finite
parts first, imaginary roots next and positive finite parts last. Thus every weight
reached from $\vartheta_{b_0}$ by raising derivations has $\xi$-value at most
$\xi(\lambda)$. For any path of raises from $b_0$, the coefficient of the final
theta function in the corresponding word is positive. Indeed, each arrow contributes
its positive string length, and Theorem~\ref{thm:middle-boundary-stability} precludes
cancellation. It follows that $\lambda$ maximizes $\xi$ on the whole component.
Since $\xi$ separates weights, every extremal weight has dominant translate $\lambda$.

Let $b$ be the chosen lift of $\vartheta_{b_0}$. The same ordering shows
that every product of simple raises whose total degree has positive
$\xi$-value on its finite part kills $\vartheta_{b_0}$. By positivity each
product separately kills $b$. Taking linear combinations now gives
\eqref{eq:positive-finite-annihilation} for $b$.

In a product of total finite weight change zero, only the terms consisting
entirely of imaginary root vectors can therefore contribute on $b$.
Each sends $b$ into $A_z b$. Specializing at $z=1$ shows that the product
preserves the line of $\vartheta_{b_0}$. A path to a different element of
weight $\lambda$ would contribute a positive coefficient there. This
proves multiplicity one and hence simplicity.
\end{proof}

\begin{example}\label{ex:affine-theta-cycle}
Return to $xy=a+b$ with the symmetrizer of Section~\ref{sec:theta-positivity}.
Here $R_a=x^2\partial_a$ and $R_b=y^2\partial_b$ in their respective optimizing seeds.
Both colors are exact self-pairs by Proposition~\ref{prop:theta-exact-finite-normalization},
since $R_a^2(y^2)=2x^2$ and $R_b^2(x^2)=2y^2$. The type is $A_1^{(1)}$.
Give $x,y$ degree one and $a,b$ degree two. The degree-two theta crystal is the cycle
\[ y^2\xrightarrow{a}a\xrightarrow{a}x^2\xrightarrow{b}b\xrightarrow{b}y^2 . \]
Indeed, intersecting the two Laurent charts gives $\Bbbk[x,y,a,b]/(xy-a-b)$,
so the four cluster monomials form a basis in degree two. The arrows follow from
$R_a(y^2)=R_b(x^2)=2(a+b)$. This crystal is simple, although the classical module is
reducible. The span of $x^2,a+b,y^2$ is stable under the raising operators
and their partners $y^2\partial_a,x^2\partial_b$. On this subspace
$R_b$ agrees with the partner of $R_a$, and $R_a$ with the partner of $R_b$.
Thus, with $a$ as the finite node and $\mathsf e_b=t\mathsf f_a$,
this submodule is the evaluation module of highest weight two at $1$.
The quotient is trivial.
\end{example}

\subsection{The spectral support of the affine action}\label{sec:theta-support}

We keep the hypotheses of Theorem~\ref{thm:simple-theta} and work over $\mathbb C$.
We filter each homogeneous piece by its crystal components. Each successive
quotient contains a unique simple submodule. We determine its evaluation
weights by passing to the dual.

At level zero the action factors through the loop algebra
\[ \mathcal L=\bigoplus_{m\in\Z}t^m\mathfrak a_m,\qquad \mathfrak a_m=\ker(\tau-\omega^m\Id),\qquad s=t^r. \]
Here $\mathfrak a$ is the ambient simple Lie algebra, $\tau$ is the pinned
diagram automorphism of order $r$ and $\omega$ is a primitive $r$th root of unity.
In untwisted type $r=1$. The finite Cartan subalgebra is the invariant part of the
ambient Cartan subalgebra $\mathfrak h$. We use the Chevalley anti-involution
$\rho$ of $\mathfrak a$ that fixes $\mathfrak h$ and interchanges the pinned
positive and negative simple generators. It commutes with $\tau$, so we can take
$\rho(t^m X)=t^m\rho(X)$ on $\mathcal L$. Write $W^\dagger$ for the dual module
with $(X\ell)(w)=\ell(\rho(X)w)$. This duality preserves finite weights and fixes
the loop coordinate.

For an $\mathcal L$-module $W$, let $J_W$ be the ideal of Laurent polynomials
$b(s)$ for which $b(s)\mathcal L$ kills $W$. If $J_W\ne0$, its unique monic
polynomial generator $p_W$ with $p_W(0)\ne0$ is the \emph{annihilator polynomial}.
We call its set of roots the \emph{spectral support} $\operatorname{Supp} W$.
The following elementary facts also apply to twisted loops. For the general
relation with equivariant map algebras see \cite{FKKS}.

\begin{lemma}\label{lem:loop-jets}
Let $W$ be a finite-dimensional $\mathcal L$-module. Then $J_W\ne0$. Write
$p_W=\prod_c(s-c)^{m_c}$ and choose $a_c^r=c$ at each root. Substitution
$t=a_c+y$ at $c$ gives
\[ \mathcal L/p_W\mathcal L\simeq \bigoplus_c\mathfrak a\otimes \mathbb C[y]/(y^{m_c}). \]
Suppose $W$ has a greatest weight for the finite root order and is generated by
its one-dimensional space of that weight. Then $W$ has a unique maximal
proper submodule. The simple quotient is a tensor product of evaluation modules with nonzero highest
weight at every point of $\operatorname{Supp} W$. These highest weights are the
eigenvalues of the respective constant Cartan subalgebras on the generating line.
\end{lemma}

\begin{proof}
The conditions that $b(s)t^j\mathfrak a_j$ kill $W$ for $0\le j<r$ impose only
finitely many linear equations on $b$. They imply that $b(s)s^nt^j\mathfrak a_j$
kills $W$ for every $n\in\Z$, by bracketing with $s^n\mathfrak a_0$ and using
$[\mathfrak a_0,\mathfrak a_j]=\mathfrak a_j$ \cite[Chapter~8]{Kac}.
Thus $J_W$ has finite codimension. The Chinese remainder theorem separates
the points $c$. At each point $s-c=(a_c+y)^r-c$ has nonzero linear coefficient
and $t^j$ is a unit, so substitution gives the asserted isomorphism.
On replacing $a_c$ by $\omega a_c$, a jet $X(y)$ becomes
$\tau X(\omega^{-1}y')$ in the coordinate $y'=t-\omega a_c$.

Each positive ambient root restricts to a nonzero sum of finite simple roots,
so all positive root jets kill the generating line. The Cartan jets preserve it.
Let $\mathfrak j$ be the ideal of jets with zero constant term.
It is nilpotent and equals its bracket with the whole Lie algebra.
It kills each simple constituent of $W$.
Indeed, by Lie's theorem $\mathfrak j$ acts triangularly on each such
constituent. Conjugation by any one-parameter subgroup preserves the
finite set of diagonal characters, hence fixes each of them.
Differentiating shows that they vanish on the bracket and therefore on
$\mathfrak j$. The common kernel is thus a nonzero submodule. Consequently
Cartan jets with zero constant term act nilpotently on $W$, hence by zero on
the line.

The generator is a highest weight vector of dominant weight for the constant
algebra at each $c$. If this weight were zero, its constant simple lowerings would kill the
generator by finite-dimensional $\mathfrak{sl}_2$ theory. Bracketing with Cartan
jets gives the same conclusion for every simple lowering jet. Thus the entire
summand at $c$ would kill the generator, and hence $W$ since the other summands
commute with it. This contradicts minimality of $p_W$.

Every proper submodule is weight graded and has zero projection to the
generating line. Their sum is therefore the unique maximal submodule. The quotient is simple over the
direct sum of the constant algebras, hence is the tensor product of their
simple highest weight modules.
\end{proof}

Order the components of a homogeneous piece by the finite dominance order
on their dominant extremal weights, leaving different components of equal
weight incomparable.

\begin{proposition}\label{prop:theta-components}
Every nonzero coefficient of $R_i$ between different components strictly
decreases the dominant extremal weight of the component. The theta functions
in any downward closed set of components span a loop submodule. In the
filtration from any linear extension, each successive quotient has a
one-dimensional greatest finite weight space and its dual is cyclic on the
functional supported on this space. The greatest weight line generates
the unique simple submodule of the quotient.
\end{proposition}

\begin{proof}
A nonzero coefficient from one component to another gives a word of raises
with a positive coefficient between their dominant extremal theta functions.
Indeed, within each component one can travel by raises alone, as in the proof of
Theorem~\ref{thm:simple-theta}, and Theorem~\ref{thm:middle-boundary-stability}
prevents cancellation. The ordered root vectors in that proof show that all
weights reached from the first dominant extremal line are below its weight in
finite dominance order. At equal weight only imaginary root operators contribute
and they preserve this line. This proves strict decrease and also shows that the
dominant extremal weight dominates every weight in its own component.

The indicated spans are therefore stable under raising. Modulo the annihilator
polynomial of the piece, positive powers of $s$ span the Laurent polynomial
quotient, since $s$ is a unit. Thus every loop mode acts as a linear combination
of modes of strictly positive loop degree, all in $\mathfrak n_+$. This proves
stability under $\mathcal L$. The successive quotients inherit the weight bases
of the individual components and their maximal raising divided power formulas.

To prove cyclicity we use the following observation over any field. Suppose a
weight basis is indexed by a finite simple level-zero crystal and the indexing preserves weights. Assume that the
divided raises are homogeneous, vanish above the upper string length and at
that length take each basis vector to its string end up to a nonzero scalar.
Then every nonzero weight-graded subspace stable under these operators
contains every extremal line.

Indeed, choose a nonzero weight vector in the subspace with as few nonzero
coefficients as possible. For a color $i$ let $k$ be the greatest upper
$i$-string length in its support. The divided raise of order $k$ kills the
shorter terms and sends the others to distinct basis vectors up to nonzero
scalars. Its image is nonzero. By minimality all the lengths equal $k$, and
the image again has minimal support size. The union of the supports of all
such vectors is therefore closed under maximal raises. From any vertex these
reach an extremal vertex and then its entire Weyl orbit
\cite[Lemma~1.5]{AkasakaKashiwara}. Simplicity and multiplicity one give the
claim, since a weight vector with an extremal term lies on its line.

Apply this observation to a successive quotient $W$ over $\mathbb C$.
Every loop submodule is graded by finite weights and stable under
divided raises. Thus every nonzero submodule contains
the greatest weight line. The submodule generated by this line is
therefore simple and lies in every nonzero submodule. In $W^\dagger$
the functional dual to this line generates a submodule whose annihilator
in $W$ misses the line. Since this annihilator is a submodule, it must be zero. Finite dimensionality now gives cyclicity.
\end{proof}

For a seed on the original vertex set $V$ with mutable set $U$, write
$G=\Z^V/\sum_{u\in U}\Z B_{u,V}$ for the \emph{exchange grading group}.
We write $g$ for the degree vector of a theta function in this seed and
$[g]$ for its class in $G$. The two linear branches of tropical mutation
differ by an integral multiple of the exchange row at the mutated vertex.
They give the same map on exchange degrees, inverted by the reverse
mutation. In particular this identification preserves torsion.
For the next calculation we use the extended
pairing of Section~\ref{sec:simple-theta} and write $\widehat g=(g,0)$ for the
lift with zero auxiliary coordinates.

\begin{proposition}\label{prop:imaginary-degrees}
For $H\in\mathfrak g_{n\delta}$ with $n>0$, there is a linear form $\chi_H$
on $G\otimes_{\Z}\mathbb C$ such that
$R_H\vartheta_g=\chi_H([g])\vartheta_g$ for every dominant extremal
theta function. With $T_H=(R_Ha)/a$ as in the proof of
Theorem~\ref{thm:simple-theta}, we have
\[ \chi_H([g])=
   \left.\frac{T_H\langle\tau_{n\delta},\widehat g\rangle
      -\sum_j z_j(\partial_{z_j}T_H)\langle e_{z_j},\widehat g\rangle}
   {(n\delta,\Lambda_f)}\right|_{z=1}. \]
\end{proposition}

\begin{proof}
As proved above, $T_H$ is a Laurent polynomial in the auxiliary variables.
For the lift $b$ of $\vartheta_g$, each frozen Euler derivation $K_p$ acts
by $\langle p,\widehat g\rangle$, since $p$ pairs trivially with the mutable
rows. Substituting the formula for $\{T_H,b\}$ into
\eqref{eq:theta-imaginary-action} and setting $z=1$ proves the assertion.
The resulting form on extended degrees vanishes on the auxiliary directions
by the same identity with $b=z_j$, since every raise kills $z_j$. It vanishes
on the extended mutable rows by the same orthogonality. Thus it descends to $G$.
\end{proof}

Let $P$ be the least common multiple of the annihilator polynomials of the
homogeneous pieces containing the variables of one seed, including the frozen
variables. These pieces are finite dimensional by the cone test in
Section~\ref{sec:simple-theta}. Write $\Sigma$ for the set of roots of $P$
and choose $a_c^r=c$ for $c\in\Sigma$.

\begin{theorem}\label{thm:theta-support}
The polynomial $P$ is independent of the seed and is the annihilator polynomial on
$\operatorname{Mid}^+$ and on $\mathcal U^+$. For each $c\in\Sigma$ there is
a linear map $L_c\colon G\otimes_{\Z}\mathbb C\to\mathfrak h^*$ with the
following property. If $g$ is the dominant extremal degree of a component,
then $L_c([g])$ is the highest weight at $c$ in the unique simple quotient of
the dual of the corresponding filtration quotient. We set this weight to zero at
an absent point. The support of a homogeneous piece is the union of
$\{c\in\Sigma:L_c([g])\ne0\}$ over its components.
\end{theorem}

\begin{proof}
The elements of $P(s)\mathcal L$ kill the seed variables. They act by
derivations, so they kill the rational function field. Conversely, every
polynomial annihilating the regular middle algebra must annihilate all the
pieces used to define $P$. In particular $P$ is independent of the seed.

For $H\in\mathfrak h$ prescribe the constant jet $H$ at $c$ and zero jets
elsewhere modulo $P$. Represent this tuple linearly in $H$ by a sum of
positive imaginary modes. Indeed, decompose $H$ into $\tau$-eigenvectors.
In each summand $t^j$ is a unit, and positive powers of $s$ span the
quotient modulo $P$. Apply Proposition~\ref{prop:imaginary-degrees}
to these modes and add the resulting forms. Their value at $[g]$ defines
$L_c([g])(H)$. The scalar on the dominant extremal line passes to the filtration
quotient $W$, its dual and the simple quotient of $W^\dagger$, since $\rho$
fixes Cartan modes and the dual is cyclic on that line. This simple
quotient is the dual of the unique simple submodule of $W$ by
Proposition~\ref{prop:theta-components}. The values on dominant extremal degrees are thus intrinsic once the
branches $a_c$ are fixed. The linear extensions away from their span need
not be unique.

Lemma~\ref{lem:loop-jets} detects the support of each filtration quotient from
these weights. If a jet summand acts trivially on all successive quotients,
its image is strictly triangular for the filtration. This image is solvable
and also perfect, since the jet algebra is perfect. It must be zero.
\end{proof}

\subsection{Loop rotations and the integral grading}

The rational grading of Proposition~\ref{prop:cs-full-weights} forgets
torsion. The integral grading detects a finite group of loop rotations.
Write $Q=\bigoplus_{i\in I}\Z\alpha_i$ for the root lattice and let
$\partial\colon Q\to G$ send $\alpha_i$ to $[q_i]$. Thus $R_i$ is
homogeneous of degree $\partial\alpha_i$. In an optimizing seed for $i$,
exactness gives $g(M_{\sigma(i)}^\star)-e_{\sigma(i)}=e_i-m_i$.
Its partner therefore has degree $-\partial\alpha_i$. A character
$\chi\colon G\to\mathbb C^\times$ acts by
$\vartheta_g\mapsto\chi([g])\vartheta_g$. This action rescales the
seed variables and preserves multiplication.

\begin{proposition}\label{prop:theta-period}
Under the hypotheses of Theorem~\ref{thm:simple-theta}, $\partial\delta$
has finite order $e$ in $G$. Every nontrivial crystal component has at least
$e\sum_i a_i$ elements. The loop rotation $t\mapsto\zeta t$ is induced
by a character of $G$ acting by conjugation if and only if $\zeta^e=1$.

Write $p=e/\gcd(e,r)$. The annihilator polynomials of the full action,
of each homogeneous piece and of each component quotient belong to
$\mathbb C[s^p]$. On each component the highest evaluation weights
restricted to the finite Cartan subalgebra are constant on the orbits
of the $p$th roots of unity. In particular the dominant extremal weight
is divisible by $p$ in the finite weight lattice.
\end{proposition}

\begin{proof}
Every component with an edge contains a directed cycle of raises by
the proof of Theorem~\ref{thm:simple-theta}. Such a component exists
since $R_i x_i=M_i$. Choose a cycle with no repeated vertex apart from
its ends. If it uses color $i$ exactly $m_i$ times, the coroot weights
give $Cm=0$. Thus $m_i=k a_i$ for some positive integer $k$, since
the null root is primitive. Comparing exchange degrees at the two ends
gives $k\partial\delta=0$. Hence $e$ is finite, divides $k$, and the
cycle alone has at least $e\sum_i a_i$ vertices.

The coroot weights also give $\ker\partial\subseteq\Z\delta$, so in fact
$\ker\partial=\Z e\delta$. Conjugation by $\chi$ multiplies $R_i$ by
$\chi([q_i])$ and its partner by the inverse. All $R_i$ are nonzero.
Thus a rotation requires $\chi([q_0])=\zeta$ and $\chi([q_i])=1$ for
$i\ne0$. Since $a_0=1$, these values define a character on $\partial Q$
exactly when $\zeta^e=1$. Such a character extends to $G$ by divisibility
of $\mathbb C^\times$.

Take $\zeta$ primitive of order $e$ and set $\eta=\zeta^r$, of order $p$.
The character acts diagonally on the theta basis, hence preserves all
the spaces in the statement and induces an action on their quotients.
The annihilator ideal of each is therefore invariant under $s\mapsto\eta s$.
For its monic generator $p_W$ we have $p_W(\eta s)=c\,p_W(s)$ for
some scalar $c$. Evaluating at zero gives $c=1$, so every exponent of
$p_W$ is divisible by $p$.

Let $g$ be the index of a dominant extremal theta function, with finite
weight $\lambda$. For $c\in\Sigma$ set $c'=\eta^{-1}c$ and choose $j$
such that $\zeta a_{c'}=\omega^j a_c$. A loop $X$ satisfies
$X(\omega t)=\tau X(t)$. In the coordinate $y=t-a_{c'}$ we thus have
\[ X(\zeta(a_{c'}+y))=\tau^j X(a_c+\omega^{-j}\zeta y). \]
Rotation carries a constant Cartan jet $H$ at $c$, zero elsewhere, to
$\tau^j H$ at $c'$. The character preserves the dominant extremal line, so
$L_{c'}([g])(\tau^j H)=L_c([g])(H)$. On the fixed Cartan this gives equality
of the restricted weights along each orbit.

For each finite simple coroot $h_i$ the value $L_c([g])(h_i)$ is a
nonnegative integer. Indeed, the ambient highest line is highest for the fixed
finite subalgebra, so finite-dimensional $\mathfrak{sl}_2$ theory applies.
Since $\lambda(h_i)=\sum_c L_c([g])(h_i)$ and every orbit has size $p$,
we obtain $p\mid\lambda(h_i)$.
\end{proof}

\emph{Recovering the support.}
Let $g$ be the degree of the dominant extremal element of a component
and $\lambda$ its finite weight. An imaginary root vector $H$ of degree
$n\delta$, $n>0$, shifts the exchange degree by $n\partial\delta$.
Since it preserves the extremal line, $\chi_H([g])=0$ unless $e\mid n$.
In particular, $h_i s^m$ has degree $rm\delta$ for a finite simple
coroot $h_i$, so only multiples of $p$ can contribute.

Write $\mu_p$ for the group of $p$th roots of unity. The Cartan jets with
zero constant term kill the generating line in the dual by
Lemma~\ref{lem:loop-jets}. Grouping the remaining terms by orbits gives
\[ \frac{1}{p}\chi_{h_i s^{pk}}([g])=\sum_{[c]\in\Sigma/\mu_p} L_c([g])(h_i)\,(c^p)^k,\qquad k\ge1. \]
These are the power sums of a multiset of size $\lambda(h_i)/p$.
Newton's identities recover it from that many sums. Taking all $p$th
roots recovers the points contributing to $h_i$. Every nonzero dominant
ambient weight restricts nontrivially to the invariant Cartan, since it
pairs positively with the sum of the ambient fundamental coweights.
The union over $i$ is therefore the support of the component quotient.
These moments recover the multiplicities for the finite coroots.
In twisted type the individual ambient weights may require other Cartan
modes. The moments need not determine the orders of the roots of the
annihilator polynomial.

\emph{Two actions on the same crystal.}
The size bound in Proposition~\ref{prop:theta-period} is sharp. Compare Example~\ref{ex:affine-theta-cycle} with
$xy=a^2+b^2$, where $B_{x,V}=(0,2,-2)$ in the order $x,a,b$ and the
symmetrizing weights are $(4,2,2)$. Give all four variables degree one.
Now $R_a=x\partial_a$ and $R_b=y\partial_b$ in their respective seeds.
Since $R_a y=2a$ and $R_b x=2b$, both self-pairs are exact.
The two Laurent charts give the degree-one basis $x,y,a,b$, with crystal
$y\xrightarrow{a}a\xrightarrow{a}x\xrightarrow{b}b\xrightarrow{b}y$.
Write $[u]$ for the exchange degree of a variable $u$. We have
$[x]+[y]=2[a]=2[b]$. The only exchange relation on the degrees of
$x,a,b$ is $2([a]-[b])=0$, so $\partial\delta=[a]-[b]$ has order two.
With $a$ as the finite node, the dominant weight is two. Thus there are
two opposite support points, each of evaluation weight one.

To recover the points, write $h$ for the finite simple coroot. The operator for $ht$ is $H=[R_a,R_b]$.
It kills $x$ and sends $b$ to $2a$. Since $R_b$ represents $t\mathsf f_a$,
the operator for $ht^2$ is $-\tfrac12[R_a,[H,R_b]]$ and sends $x$ to
$-2x$. Here $p=2$ and $\lambda(h)=2$. The single power sum for the
squared point is $-2/2=-1$, giving the points $\mathrm i,-\mathrm i$. The simple quotient of the dual already
has dimension four, so the annihilator polynomial is $s^2+1$.

In Example~\ref{ex:affine-theta-cycle} the same crystal has
$\partial\delta=0$. The evaluation submodule at $1$ and its trivial
quotient are killed by $(s-1)\mathcal L$. Taking brackets shows that
$(s-1)^2\mathcal L$ kills the whole module. Since $R_b$ and the partner
of $R_a$ differ on $a$, the annihilator polynomial is $(s-1)^2$.
Yet the eigenvalues of $hs^k$ on the greatest weight line are $2$ for all
$k\ge1$, just as on the three-dimensional evaluation submodule with
annihilator polynomial $s-1$.

\section{Geometric applications}
\label{sec:geometric-applications}

We first identify the involutions induced by the boundary operators on a maximal
unipotent subgroup and on the base affine space. For the Lagrangian Grassmannian
we recover the affine action from the geometry of its Pl\"ucker cone.

\subsection{Maximal unipotent subgroups}
\label{sec:unipotent-theta-example}

Let $G$ be a simply connected complex semisimple group. Choose a maximal torus $T$, positive roots and a
pinning. Write $U_G$ for the corresponding maximal unipotent subgroup, $e_i$ for the positive Chevalley
generators, and $x_i(t)=\exp(te_i)$ for the simple root subgroups. We denote the simple roots, simple
coroots and fundamental weights by $\alpha_i$, $\alpha_i^\vee$ and $\varpi_i$. Left and right
multiplication define derivations on $\mathbb C[U_G]$ by
\[ D_i^L f(u)=\left.\frac{d}{dt}\right|_{t=0}f(x_i(t)u),\qquad D_i^R f(u)=\left.\frac{d}{dt}\right|_{t=0}f(ux_i(t)). \]
In a fundamental representation, let $v_\delta$ be the pinned extremal vector of weight $\delta$ and
$v_\gamma^*$ the weight covector dual to the pinned vector of weight $\gamma$. The \emph{generalized
minor} $\Delta_{\gamma,\delta}$ is the matrix coefficient $u\mapsto v_\gamma^*(u
v_\delta)$~\cite[Section~1.4]{FZDouble}. Under the conjugation action $(h\cdot f)(u)=f(h^{-1}uh)$ of $T$,
this minor has weight $\delta-\gamma$. Both derivations raise the weight by $\alpha_i$. Tang proved that
the regular theta basis of $\mathbb C[U_G]$ is biperfect for these two families~\cite[Theorem~1.1]{Tang}.
Its bicrystal is therefore Kashiwara's $B(\infty)$~\cite[Theorem~1.7]{Kamnitzer}.

Let $w_0$ be the longest Weyl group element and define $i^*$ by $w_0\alpha_i=-\alpha_{i^*}$.
On each simple factor, normalize the invariant inner product so that the shortest roots have squared
length $2$. In the seed of a reduced word for $w_0$, assign to each occurrence of $i$ the symmetrizing weight
$d(\alpha_i)=(\alpha_i,\alpha_i)/2$. The last occurrence carries the frozen variable
$A_i=\Delta_{\varpi_i,w_0\varpi_i}$. With the chosen pinning, $D_i^R$ is the sink derivation
at $A_{i^*}$ and $D_i^L$ the source derivation at $A_i$~\cite[Lemmas~5.1 and~5.2]{Tang}.
We index the derivations by their simple roots.

\begin{proposition}\label{prop:unipotent-theta-structure}
The Cartan matrix of each family of boundary derivations is
$C=(\langle\alpha_i^\vee,\alpha_j\rangle)_{i,j}$. For each family the simple-coroot coordinates of the
conjugation weight form the unique adapted compatible grading.

Let $\iota$ be the pinned antiautomorphism of $U_G$ fixing each $x_i(t)$. Its pullback is an opposite
cluster automorphism of $\mathbb C[U_G]$. It permutes the regular theta basis and induces Kashiwara's
involution on $B(\infty)$.
\end{proposition}

\begin{proof}
Evaluation at the identity shows that the two infinitesimal translation actions are faithful.
The root string through $\alpha_j$ in direction $\alpha_i$ therefore gives the least Serre exponent
$1-c_{ij}$ of $D_i^L$ on $D_j^L$ for $i\ne j$, and likewise on the right.
Theorem~\ref{prop:sharp-boundary-serre} identifies both boundary Cartan matrices with $C$.

The extended exchange matrix has full column rank by compatibility with the skew form
of~\cite[Theorem~8.1.2]{QinDual}. There is one frozen variable per simple root, so
$\dim L_{\mathbb Q}=\rank G$ in the notation of Section~\ref{sec:compatible-weights}.
For either family, the conjugation grading sends the $[q_i]$ to the independent simple roots
$\alpha_i$. Thus the $[q_i]$ form a basis, and the simple-coroot coordinates give the unique
adapted grading.

Choose a reduced word $\mathbf j=(j_1,\ldots,j_N)$ for $w_0$. Write $s_j$ for the simple reflection at
$j$, $v_0=1$ and $v_k=s_{j_1}\cdots s_{j_k}$. The \emph{prefix minor seed} and the \emph{suffix minor
seed} have coordinates
\[ X_k(\mathbf j)=\Delta_{\varpi_{j_k},v_k\varpi_{j_k}},\qquad Y_k(\mathbf j)=\Delta_{v_{k-1}\varpi_{j_k},w_0\varpi_{j_k}}. \]
For each word the two seeds are mutation-equivalent by the construction of Goodearl and Yakimov
\cite[Theorem~8.2(c)]{GoodearlYakimov}, in the minor coordinates of~\cite[Theorems~8.1.2 and~8.2.2]{QinDual}. Changing the reduced word preserves this mutation
class~\cite[Lemma~3.8]{FeiCox}. Let $\mathbf j^\dagger=(j_N^*,\ldots,j_1^*)$ and $\rho(k)=N+1-k$. The
prefix of length $N-k$ in $\mathbf j^\dagger$ has product $v_kw_0$. The involution identity for
generalized minors~\cite[Proposition~2.7]{FZDouble} gives
\[ \iota^*X_k(\mathbf j)=\Delta_{v_kw_0\varpi_{j_k^*},w_0\varpi_{j_k^*}}=Y_{\rho(k)}(\mathbf j^\dagger). \]
Reversal interchanges the previous and next occurrences of each letter. The exchange
formulas~\cite[Remarks~8.1.4 and~A.3.1]{QinDual} therefore give, for every mutable $k$ and every $a$,
\[ \widetilde b^{\,Y}_{\rho(a),\rho(k)}(\mathbf j^\dagger)=-\widetilde b^{\,X}_{a,k}(\mathbf j). \]
Reversal also sends last occurrences to first occurrences and preserves the symmetrizing weights.
Thus $\iota^*$ identifies the prefix seed with the opposite suffix seed and sends $A_j$ to $A_{j^*}$.

These seeds are injective-reachable~\cite[Lemma~9.1.3]{QinDual}, so
Proposition~\ref{prop:theta-boundary-naturality} gives preservation of the regular theta basis. Since
$\iota$ fixes the simple root subgroups and reverses multiplication,
\[ \iota^*D_i^R=D_i^L\iota^*,\qquad \iota^*D_i^L=D_i^R\iota^*. \]
The induced map on $B(\infty)$ fixes the element corresponding to $1$ and exchanges the two crystal
operators of each color. These properties characterize Kashiwara's involution~\cite[Theorem~1.7 and
Remark~1.8]{Kamnitzer}.
\end{proof}

If $\sigma$ is the tropical map of $\iota^*$ from the reference seed to its opposite, its action on the
original theta $g$-vectors is $\eta_\theta^{-1}\sigma$ by
Proposition~\ref{prop:theta-boundary-naturality}. For the categorical construction in simply-laced type,
see~\cite[Proposition~10.1]{FeiCrystal}.

\subsection{Base affine spaces} \label{sec:base-affine-theta-example}

Let $U_G^-$ be the opposite maximal unipotent subgroup. On the \emph{base affine space}
$X=U_G^-\backslash G$, the left action of $T$ gives a grading by the monoid
$P_+$ of dominant integral weights, with
\[ \mathbb C[X]=\bigoplus_{\lambda\in P_+}R_\lambda,\qquad R_\lambda=\{f\in\mathbb C[X]:f(hg)=\lambda(h)f(g)\text{ for all }h\in T,\ g\in G\}. \]
For the right action of $G$, the summand $R_\lambda$ is the simple module $L(\lambda)$ of
highest weight $\lambda$. For a right $T$-weight vector $f\in R_\lambda$, we call $\lambda$ its
degree and write $\operatorname{wt}(f)$ for its right weight. Francone's minimal monomial lift of a reduced-word seed realizes $\mathbb C[X]$
as an upper cluster algebra with polynomial frozen variables~\cite[arXiv version, Theorem~8.3.2 and
Lemma~8.3.4]{Francone}. These lifted seeds belong to one mutation class~\cite[Corollary~3.9]{FeiCox}. Their mutable pattern
is that of $U_G$, so it admits a reddening sequence. The regular theta basis is homogeneous for both
torus actions~\cite[Lemma~5.1 and Theorem~5.4]{FeiCox}.

Write $E_i,F_i$ for the derivations of $\mathbb C[X]$ given by the right action of the pinned Chevalley
generators. On $R_\lambda$, the \emph{Lusztig involution} $\Xi_\lambda$ exchanges the pinned highest and
lowest vectors and satisfies $\Xi_\lambda E_i=F_{i^*}\Xi_\lambda$ and $\Xi_\lambda
F_i=E_{i^*}\Xi_\lambda$~\cite[Section~2.4]{Lenart}. Morier-Genoud computes this involution in
parametrizations of the canonical basis~\cite[Corollary~2.17]{MorierGenoud}. To describe its action on
individual theta functions, we first identify the pinned derivations with boundary derivations.
In this subsection we index the two families of frozen minors by $p_i,q_i$ as
in~\cite[Section~10.3]{FeiCrystal}, so that
\[ x_{p_i}=\Delta_{\varpi_i,\varpi_i},\qquad x_{q_i}=\Delta_{\varpi_{i^*},w_0\varpi_{i^*}}. \]
We keep the weights of the word positions and give $p_i$ the weight of $q_i$. Since $q_i$ has
letter $i^*$ and opposition preserves root lengths, $d_{p_i}=d_{q_i}=d(\alpha_i)$.

\begin{proposition}\label{prop:base-affine-theta}
For each simple factor of rank at least two, $E_i=R_{q_i}$ and $F_i=R_{p_i}^\star$. The pairs
$(q_i,p_i)$ are exact, and their Cartan matrix is that of the factor. For every $\lambda\in P_+$,
including on factors of type $A_1$, the theta basis of $R_\lambda$ is normalized perfect for the pinned
Chevalley derivations and its crystal is $B(\lambda)$.
\end{proposition}

\begin{proof}
Suppose $G$ is simple of rank at least two. Use the lifted prefix minors $x_k$ of a reduced word
$\mathbf j=(j_1,\ldots,j_N)$ for $w_0$, with partial products $v_k$ as in
Section~\ref{sec:unipotent-theta-example}. Write $s(k)$ for the next occurrence of $j_k$, or
$+\infty$ if there is none. An initial letter $i$ must occur again, since otherwise
$w_0\varpi_i=s_i\varpi_i$ would pair positively with a neighboring coroot, contrary to antidominance.
By reversal, a final letter also occurs earlier.

Take a word ending in $i^*$ and denote the preceding occurrence of $i^*$ by $N^-$. On $U_G$, the
pinned right derivative is $x_{N^-}\partial_{x_N}$ and $\widetilde b_{Nk}=-\delta_{k,N^-}$ for every
mutable $k$~\cite[Lemma~5.1 and equation~(15)]{Tang}. On the open cell $hu$, with $h\in T$ and $u\in U_G$, each lifted minor
$x_k$ is its restriction to $U_G$ multiplied by $\varpi_{j_k}(h)$~\cite[arXiv version, Lemma~8.3.4]{Francone}.
Since $x_{N^-}$ and $x_N$ have the same left degree $\varpi_{i^*}$ and $E_i$ kills the highest minors,
we obtain $E_i=x_{N^-}\partial_{x_N}$ in the lifted seed as well, where $x_N=x_{q_i}$. The two positions have equal symmetrizing weight. Hence $b_{q_i k}=-\delta_{k,N^-}$ and $E_i=R_{q_i}$.

For $F_i$, take a word beginning with $i$. The root $v_k^{-1}(-\alpha_i)$ is positive for every
$k\ge1$, so $F_i$ kills each extremal minor $x_k$. The pinned fundamental $i$-string gives $F_i
x_{p_j}=\delta_{ij}x_1$. Homogeneity in left degree $\varpi_i$ gives
$\widetilde b_{p_i k}=-\sum_{r:j_r=i}\widetilde b_{rk}$ for each mutable $k$.
If $j_k=i$, the predecessor and successor of $k$ contribute $1$ and $-1$ to the sum,
with the predecessor absent only at $k=1$. If $j_k\ne i$, there are no contributions
unless $i$ occurs in $(k,s(k))$. The prefix exchange rule then gives opposite
contributions at the predecessor of the first such occurrence and at the last such
occurrence. The predecessor exists because the word begins with $i$~\cite[Remark~8.1.4]{QinDual}.
Thus $\widetilde b_{p_i k}=\delta_{k1}$.
The first position has letter $i$ and hence the same weight as $p_i$. Thus
$b_{p_i k}=\delta_{k1}$ and $F_i=R_{p_i}^\star$.

The pinned Chevalley relations give exactness by Theorem~\ref{thm:exact-sl2-action}.
Since $\operatorname{Lie}(G)$ acts faithfully, its Serre exponents determine the boundary
Cartan matrix by Theorem~\ref{prop:sharp-boundary-serre}. Theorem~\ref{thm:perfect} and
Corollary~\ref{cor:cs-normality} give normalized perfectness and normality. The Chevalley
derivations preserve each $R_\lambda$, so its theta basis has both properties. The module is
irreducible of highest weight $\lambda$, hence its crystal is $B(\lambda)$.
See also~\cite[Corollaries~5.12 and~5.15]{FeiCox}.

In type $A_1$ there are no mutable vertices. The degree-$m$ monomials in the highest and
lowest coordinates of the standard representation form the usual normalized perfect theta
basis of $L(m\varpi_1)$~\cite[Remark~10.6]{FeiCrystal}. Tensoring over the simple factors
gives the result for $G$.
\end{proof}

Write $Q=\{q_i\}$ and $P=\{p_i\}$. On each simple factor of rank at least two let
$\Psi:B_Q\to B_P$ be the relative DT square for $(q_i,p_i)$. On a factor of type $A_1$
use the relabeling $q_1\mapsto p_1$ between the two one-variable patterns. Use the product
of these maps for $G$. The specialization $\rho_Q$ recovers the unipotent prefix seed.
Indeed, setting $x_{p_i}=1$ for all $i$ amounts to taking $h=1$ in the preceding open cell.

\begin{proposition}\label{prop:base-affine-lusztig}
The pinned involution $\Xi=\bigoplus_{\lambda\in P_+}\Xi_\lambda$ is a degree-preserving
opposite cluster automorphism. It exchanges $x_{p_i}$ with $x_{q_{i^*}}$ and acts on
the theta indices of $R_\lambda$ by $\xi_\lambda$. For the pinned antiautomorphism
$\iota$ of $U_G$ in Proposition~\ref{prop:unipotent-theta-structure}, we have
\[ \rho_P\Xi=\Psi\,\iota^*\rho_Q. \]
Let $k_\infty$ be the mutable action of $\iota^*$. In the common mutable coordinates the
$\xi_\lambda$ induce a single involution $\xi_{\rm mut}$ satisfying
\[ \gamma_\mu^{-2}=\xi_{\rm mut}k_\infty,\qquad \xi_{\rm mut}=\gamma_\mu^{-1}k_\infty\gamma_\mu. \]
\end{proposition}

\begin{proof}
On a simple factor of rank at least two, $x_{q_i}$ restricts to $A_{i^*}$ on $U_G$.
Thus $\iota^*$ takes $q_i$ to $q_{i^*}$ by Proposition~\ref{prop:unipotent-theta-structure}.
The pairs $(q_i,p_i)$ of Proposition~\ref{prop:base-affine-theta} cover the frozen vertices.
Theorem~\ref{thm:relative-dt-lusztig} therefore gives a unique lift of $\Psi\iota^*$.
By \eqref{eq:relative-pair-marking}, it takes $x_{p_i}$ to $x_{q_{i^*}}$.
Let $S$ be the full set of simple colors. In degree $\lambda=\sum_i m_i\varpi_i$, the highest-weight
line is spanned by $\prod_i x_{p_i}^{m_i}$, so the minors $x_{p_i}$ generate $A_S^+$.
On each generator the lift agrees with $n_S$, since the pinning gives
$n_Sx_{p_i}=\Delta_{\varpi_i,w_0\varpi_i}=x_{q_{i^*}}$~\cite[Section~1.4]{FZDouble}.
Since $\iota^*$ induces opposition on $Q$, Theorem~\ref{thm:relative-dt-lusztig} identifies the
action of the lift on the theta crystal with Lusztig's involution.
By Proposition~\ref{prop:theta-boundary-naturality}, the lift intertwines $F_i$ with $E_{i^*}$.
It therefore agrees with $\Xi_\lambda$ on all of $R_\lambda$, which is generated from the highest
vector by the $F_i$. The specialization follows from the lifting statement, and the two
mutable identities are \eqref{eq:relative-lusztig-product} with $k=k_\infty$.

In type $A_1$ the mutable lattice is zero and $\iota^*$ is the identity on $\mathbb C[U_G]$.
Exchanging $p=x_{p_1}$ and $q=x_{q_1}$ sends $p^{m-j}q^j$ to $p^jq^{m-j}$ in degree $m$.
Taking the product over the simple factors proves the proposition.
\end{proof}

In particular $\xi_{\rm mut}\gamma_\mu\xi_{\rm mut}=\gamma_\mu^{-1}$, and
$\gamma_\mu=\xi_{\rm mut}\circ(-s_\mu)$ for the mutable tropical coordinate change
$s_\mu$ from the lifted seed to its opposite, by Proposition~\ref{prop:theta-dt-reversal}.

Let $\mathcal B_{\theta,\lambda}^+$ be the set of $g$-vectors of regular theta functions of degree
$\lambda$ in the reference seed. It consists of the integral points in a bounded degree slice of the regular
theta cone~\cite[Theorem~5.4]{FeiCox}. In simply-laced type, Genz, Koshevoy and Schumann identify the
polyhedral parametrizations given by the cluster potential and the decoration function with the classical
string and Lusztig parametrizations~\cite{GKS}. For $\lambda,\mu,\nu\in P_+$ we obtain the tensor product
multiplicity formula of~\cite[arXiv version, Proposition~1.2]{Kamnitzer}
\[ [L(\lambda)\otimes L(\mu):L(\nu)] =\#\{g\in\mathcal B_{\theta,\lambda}^+: \operatorname{wt}(g)=\nu-\mu,\ \rho_i(g)\leq\langle\alpha_i^\vee,\mu\rangle\text{ for all }i\}. \]
Indeed, highest weight vectors of weight $\nu$ correspond to $\mathfrak n_+$-module maps
$L(\mu)^*\to L(\lambda)$ of weight $\nu$. As a $U(\mathfrak n_+)$-module, $L(\mu)^*$ is generated
by a vector $v$ of weight $-\mu$ with defining relations $E_i^{1+\langle\alpha_i^\vee,\mu\rangle}v=0$.
Evaluation at $v$ therefore identifies the multiplicity space with the common kernel of these
powers in $L(\lambda)_{\nu-\mu}$. By perfectness, the theta functions satisfying the string
bounds form a basis of this kernel.

Each upper bound on a string length gives
finitely many linear inequalities in the reference seed~\cite[Proposition~5.5]{FeiCox}. With the alternative
realization $G/U_G$ and the left action of $G$, the summand of right $T$-degree $\lambda$ is
$L(\lambda)^*$. Its crystal involution is $\xi_{-w_0\lambda}$, which equals $\xi_\lambda$ in types
$B_n$ and $C_n$.

\subsection{Lagrangian Grassmannians}
\label{sec:lagrangian-grassmannians}

Let $X=\operatorname{LGr}(n,2n)=G/P_n$ for $G=\operatorname{Sp}_{2n}(\mathbb C)$, $n\ge2$,
where $P_n$ stabilizes a Lagrangian subspace. The Pl\"ucker ring of $X$ is
$\mathscr R=\bigoplus_{m\ge0}\mathscr R_m$, with $\mathscr R_m=L(m\varpi_n)^*$.
Let $b_0$ be the highest Pl\"ucker coordinate. It vanishes to order one on the Schubert
divisor, its entire zero locus. For $1\le i\le n$, let $b_i$ be the minimal lift of the minor at the last
occurrence of $i$ in a reduced word for the open cell. On this cell the terminal $n$-minor is
the lowest Pl\"ucker coordinate divided by $b_0$. The ratio is nonconstant since these two
coordinates have distinct weights. As $X$ is projective, the ratio has a pole, necessarily
of order one along the Schubert divisor. Its minimal lift $b_n$ is therefore the lowest coordinate. The lifted word seed
gives $\mathscr R$ the structure of an upper cluster algebra with polynomial frozen variables. Its theta
basis is homogeneous for both Pl\"ucker degree and torus weight~\cite[Theorems~3.4 and~5.4]{FeiCox}.

In the standard realization of $C_n$ with orthonormal basis $e_1,\ldots,e_n$, the highest root is
$\theta=2e_1$. Choose root vectors $X_\theta,X_{-\theta}$ with $[X_\theta,X_{-\theta}]=H_\theta$, the
coroot of $\theta$. We use the same symbols for their derivations on $\mathscr R$. Write $\mathcal E$
for the Euler derivation, which acts on $\mathscr R_m$ by multiplication by $m$.

\begin{lemma}\label{lem:lagrangian-cone-derivations}
The Pl\"ucker ring has no nonzero homogeneous derivations of negative degree. For every integer
$q\ge0$ there is a $G$-module isomorphism
\[ \operatorname{Der}(\mathscr R)_q\simeq L(q\varpi_n)^*\oplus L(\theta+q\varpi_n)^*. \]
The lowest weight lines of these summands are spanned by $b_n^q\mathcal E$ and $b_n^q X_{-\theta}$,
respectively. Their highest weight lines are spanned by $b_0^q\mathcal E$ and $b_0^q X_\theta$.
\end{lemma}

\begin{proof}
Write the symplectic space as $E\oplus E^*$, where $E$ has torus weights
$e_1,\ldots,e_n$, and set $z=b_n$. The chart $z\ne0$ of the cone parametrizes a
scale $z$ and a Lagrangian subspace transverse to $E^*$. Such a Lagrangian is the
graph of a symmetric map $S:E\to E^*$. The opposite unipotent radical of $P_n$ fixes $z$
and acts by all translations $S\mapsto S+C$. A derivation commuting with these translations
has coefficients independent of $S$ in the frame consisting of $\mathcal E=z\partial_z$
and the constant translation fields. If its degree is $q$, these coefficients are scalar
multiples of $z^q$.

The translation fields form the irreducible $\operatorname{GL}(E)$-module $\operatorname{Sym}^2(E^*)$.
Its lowest weight line is the root space of $-\theta=-2e_1$. Thus a derivation fixed by the
negative maximal unipotent subgroup restricts to $z^q(a\mathcal E+b X_{-\theta})$.
If $q<0$, evaluating at $b_0$ and multiplying by $z^{-q}$ gives $a b_0+bX_{-\theta}b_0\in z\mathscr R\cap\mathscr R_1
=\mathbb C z$. The root string through $b_0$ has length one because
$\langle\varpi_n,\theta^\vee\rangle=1$. The three nonzero vectors have distinct weights
$\varpi_n,\varpi_n-\theta,-\varpi_n$ for $n\ge2$, so $a=b=0$.

For $q\ge0$ both fields extend to $\mathscr R$ and give the stated lowest weight lines.
Since $\mathscr R_1$ generates $\mathscr R$, its degree-$q$ derivations embed in
$\operatorname{Hom}(\mathscr R_1,\mathscr R_{q+1})$, with $\mathscr R_j=0$ for $j<0$.
Thus each space of homogeneous derivations is a finite-dimensional $G$-module.
If it is nonzero it contains a lowest weight vector, so it vanishes for $q<0$.
For $q\ge0$ complete reducibility gives the decomposition, and the longest Weyl group element gives
the two highest weight lines.
\end{proof}

\begin{proposition}\label{prop:lagrangian-affine-crystals}
Every frozen vertex is both sink-reachable and source-reachable. The exact source partner of the sink $i$ is
$\sigma(i)=n-i$ for $0\le i\le n$. The boundary derivations give a degree-preserving
action of the derived affine Lie algebra of type $C_n^{(1)}$ at level zero.
After a choice of finite pinning, this action is the pullback of the geometric
$\mathfrak{sp}_{2n}$-action by evaluation of the loop parameter at a nonzero scalar.
The homogeneous theta basis is normalized perfect for its
Chevalley generators. In degree $m$, the affine crystal is simple and its restriction
to the colors $1,\ldots,n$ is $B(m\varpi_n)$. If $m>0$, no element is highest
for all the affine colors.
\end{proposition}

\begin{proof}
Let $J=\{1,\ldots,n-1\}$ and let $w_J$ be the longest element of the parabolic Weyl subgroup generated by
the $s_j$ for $j\in J$. The word
\[ (n,n-1,\ldots,1)(n,n-1,\ldots,2)\cdots(n) \]
sends $e_a$ to $-e_{n+1-a}$, so it represents $w=w_0w_J$. It is reduced because its length
$n(n+1)/2$ counts the positive roots sent to negative roots, namely $2e_a$ and $e_a+e_b$ for $a<b$.
We use symmetrizing weights $d_i=1$ for letters $i<n$ and $d_n=d_0=2$, and orient the exchange matrix so
that the positive simple-root derivations act at sinks.

For $1\le i\le n$, let $X_i,Y_i$ be the positive and negative Chevalley derivations of the geometric
$G$-action. In a seed adapted to $X_i$, the only moving frozen
variable is $b_i$~\cite[Proposition~4.6]{FeiCox}. For $i<n$ one has $w^{-1}\alpha_i=\alpha_{n-i}$, so
$Y_i$ acts at $b_{n-i}$. The index $n$ is a left descent of $w$, and $Y_n$ acts at
$b_0$~\cite[Corollary~4.9 and Proposition~4.11]{FeiCox}. In these seeds the active vertices are sinks for
$X_i$ and sources for $Y_i$. Since the mutable pattern admits a reddening
sequence~\cite[Lemma~5.1]{FeiCox}, Lemma~\ref{lem:two-optimizers} shows that every frozen vertex is both
sink-reachable and source-reachable.

The adapted monomial formulas of~\cite[Theorem~4.1]{FeiCox} use $t_i=d_i^{-1}$ and
$\delta_k=d_k^{-1}$. For the active frozen vertex $f=i$ or $n-i$ we have $d_f=d_i$,
including $d_n=d_0$. Thus the exponent at a mutable vertex $k$ is
$(d_i/d_k)|b_{kf}|=|b_{fk}|$, as in $R_i$ and $R_{n-i}^\star$, respectively. Each geometric derivation is therefore
a scalar times a frozen monomial times its boundary derivation. All frozen exponents are
nonnegative, since the geometric derivative of the active variable is regular in the adapted seed.

Every frozen variable has positive Pl\"ucker degree. Since the geometric derivations
preserve degree and the boundary derivations preserve $\mathscr R$, a nonconstant
frozen factor would give a derivation of negative degree on $\mathscr R$,
contrary to Lemma~\ref{lem:lagrangian-cone-derivations}.
Thus for nonzero scalars $c_i,c'_i$ we have
\[ X_i=c_iR_i,\qquad Y_i=c'_i R_{n-i}^\star. \]
Since $X_i,Y_i,[X_i,Y_i]$ form a Chevalley triple, Theorem~\ref{thm:exact-sl2-action}
gives exactness of $(i,n-i)$ and $c_ic'_i=1$, including when $i=n-i$.

It remains to pair the sink $0$ and the source $n$. Lemma~\ref{lem:unpaired-mixed}, applied to each finite pair, gives
\[ [Y_j,R_0]=[X_j,R_n^\star]=0\qquad(1\le j\le n). \]
Both boundary derivations are homogeneous in Pl\"ucker degree, as their monomial formulas show.
By Lemma~\ref{lem:lagrangian-cone-derivations} their degrees $q,q'$ are nonnegative, and the
commutators place them in the lowest and highest weight spaces, respectively. Since $R_0$ kills
$b_n$ and $R_n^\star$ kills $b_0$, their Euler terms vanish. Thus for nonzero scalars $c,c'$ we have
\[ R_0=c b_n^q X_{-\theta},\qquad R_n^\star=c' b_0^{q'} X_\theta. \]
In a sink-optimizing seed for $0$, the mutable monomial $R_0b_0$ is a unit in the Laurent ring with
polynomial frozen variables. Since $X_{-\theta}b_0$ belongs to this ring and $b_n$ is a nonunit there,
$R_0b_0=c b_n^q X_{-\theta}b_0$ forces $q=0$. The same argument in a source-optimizing seed for $n$
gives $q'=0$. The opposite root vectors $X_{-\theta},X_\theta$ form a Chevalley triple with
$-H_\theta$. Theorem~\ref{thm:exact-sl2-action} gives exactness of $(0,n)$ and $cc'=1$.

Use the finite pinning in which $R_i$ and $R_{n-i}^\star$ are the positive and negative
simple-root operators for $1\le i\le n$. In the loop realization of the derived affine algebra,
the additional Chevalley generators may be taken to be $X_{-\theta}\otimes t$
and $X_\theta\otimes t^{-1}$~\cite[Chapter~7]{Kac}. Evaluation at $t=c$
gives exactly $R_0=cX_{-\theta}$ and $R_n^\star=c^{-1}X_\theta$.
Their commutator is $H_0=-H_\theta$. The eigenvalues of the finite simple coroots and of
$-H_\theta$ on the simple and affine root vectors give the Cartan matrix of type $C_n^{(1)}$.
The central element $h_0+\theta^\vee$ acts by zero. All generators preserve degree.
Theorem~\ref{thm:middle-boundary-stability} gives normalized
perfectness, and Corollary~\ref{cor:cs-normality} identifies the finite-color crystal of $\mathscr
R_m=L(m\varpi_n)^*$ with $B(m\varpi_n)$, since $w_0=-1$. The finite colors already connect the crystal,
so Theorem~\ref{thm:simple-theta} gives simplicity. At level zero a vertex highest in every
color has all coroot weights zero, hence is isolated. For $m>0$ the crystal has more than one vertex.
\end{proof}

\begin{corollary}\label{cor:lagrangian-affine-involution}
For $m\geq0$, the Lusztig involution of $B(m\varpi_n)$ is the unique involution $\xi_m$ of the
degree-$m$ theta crystal satisfying
\[ \xi_m r_i=l_i\xi_m,\qquad \xi_m l_i=r_i\xi_m\qquad(0\leq i\leq n). \]
\end{corollary}

\begin{proof}
Let $J_+=\{1,\ldots,n\}$ and $J_-=\{0,\ldots,n-1\}$. Under the evaluation action of
Proposition~\ref{prop:lagrangian-affine-crystals}, the roots for $J_-$ are obtained from the
usual simple roots for $J_+$ by replacing $2e_n$ with $-2e_1$. They form another simple system
for $\mathfrak{sp}_{2n}$. In each system the longest Weyl group element acts by $-1$ on the
full torus weight lattice. Thus the finite-type Lusztig involutions $\xi_{J_+}$ and $\xi_{J_-}$
both negate the torus weight and reverse the arrows of every common color $1,\ldots,n-1$.

Their composite preserves the full torus weight and commutes with the crystal operators of
the common colors. These colors and the full torus give the Levi subgroup $\operatorname{GL}(E)$.
The restriction of $\mathscr R_m$ to this subgroup is multiplicity-free
\cite[Theorem~5.4 and Table~2, case~1.3]{AvdeevPetukhov}. Indeed, in the symmetric
matrix chart of Lemma~\ref{lem:lagrangian-cone-derivations} the triangular group acts
by congruence. The stabilizer of the identity matrix is finite, so the orbit is open
by dimension. The ratio of two highest vectors of the same weight and degree descends
to an invariant rational function on this open orbit and is therefore constant.
Thus the composite fixes every highest vertex for the common colors and hence every
vertex obtained from one of them by lowering.
It follows that $\xi_{J_+}=\xi_{J_-}$, so $\xi_{J_+}$ reverses every affine color.
Uniqueness follows because $B(m\varpi_n)$ is connected and its highest vertex must map to its
unique lowest vertex.
\end{proof}

For the analogous involution on projected level-zero path crystals, see~\cite[Section~4.5]{LNSSS}.
By Corollary~\ref{cor:dt-transport}, the relative DT square $\Psi$ is a direct cluster
automorphism of the Pl\"ucker ring acting on colors by $i\mapsto n-i$. It exchanges the two finite color sets
in the preceding proof. It preserves degree since the $J_+$- and $J_-$-crystals
in degree $m$ are connected and have highest weight $m$ times the fundamental weight
at the long end of their respective diagrams. Conjugating an arrow-reversing
involution by $\Psi$ again reverses every color. Hence $\Psi$ commutes with $\xi_m$.

In rank two there is one mutable vertex, so the normalized
reddening map on mutable degrees is $p\mapsto-p$. The map $\Psi$ interchanges $b_0$ and $b_2$ and fixes $b_1$, $x$ and $y$.
The variables $x,y$ are the primitive regular lifts of the mutable degrees $1$ and $-1$ in the $x$-chart. Their Pl\"ucker exchange
relation is $xy=b_1^2+b_0b_2$. Write $E_i=R_i$ and $F_i=R_{2-i}^\star$, taking each
partial derivative in the cluster containing its monomial coefficient.
\[
\begin{array}{c|ccc}
 i&0&1&2\\ \hline
 E_i&y\partial_{b_0}&x\partial_{b_1}&y\partial_{b_2}\\
 F_i&x\partial_{b_2}&y\partial_{b_1}&x\partial_{b_0}
\end{array}
\]
For instance, differentiating the exchange relation gives
$E_1 y=2b_1$ and $F_1 x=2b_1$. Since $E_1 b_1=x$ and $F_1 b_1=y$,
the color-$1$ string is $y,b_1,x$ in raising order. The greatest
$b_1$-exponent of $y=x^{-1}(b_1^2+b_0b_2)$ is two, and $E_1^{(2)}y=x$.
In the order $0,1,2$, the Cartan matrix is
$\left(\begin{smallmatrix}2&-1&0\\-2&2&-2\\0&-1&2\end{smallmatrix}\right)$.

To test the full weight-lattice criterion after adjoining frozen variables $z_1,\ldots,z_s$, write the
exchange relation as $xy=P(z)b_1^2+Q(z)b_0b_2$
with coefficient monomials $P,Q$. The same two seeds still optimize the original frozen vertices, so their
six boundary derivations have the formulas above. The exchange relation now gives $E_0x=Qb_2$ and $E_1^2y=2Px$.
Exactness of $(0,2)$ and $(1,1)$ requires $E_0x=b_2$ and $E_1^2y=2x$,
respectively, so $Q=P=1$. Thus in the
grading quotient the original relation $\deg x+\deg y=2\deg b_1=\deg b_0+\deg b_2$ still holds. The three
raising derivations have degree shifts $\deg y-\deg b_0$, $\deg x-\deg b_1$ and $\deg y-\deg b_2$,
respectively. Since $[q_0]+2[q_1]+[q_2]=0$, Proposition~\ref{prop:cs-full-weights} rules out
independent simple-root classes in every frozen extension preserving the exact pairs.

\section{Theta \texorpdfstring{\ensuremath{F}}{F}-pairings and maximal adjunction}
\label{sec:universal-pairings}

In an optimizing seed, maximal raising keeps the terms of highest $x_i$-degree and multiplies their
sum by a monomial. On the $F$-polynomial it selects a face of the Newton polytope. We first use this face
to compare Cao's symmetric $F$-invariant before and after maximal raising. We then determine
the cone of directions on which maximal raising admits an adjoint for the valuation
pairing $\mathcal K$ and bound the difference of the two valuations outside this cone. For the corresponding categorical operators, see~\cite[Appendix~A]{FeiCrystal}.

\subsection{Principal coefficients and the symmetric \texorpdfstring{\ensuremath{F}}{F}-invariant}

Fix a seed $t$. Adjoin invertible frozen variables $z_k$, $k\in U$, so that the extended exchange matrix
in the column convention is
$\widehat{\widetilde B}_t=\begin{pmatrix}\widetilde B_t\\I_U\end{pmatrix}$.
In the square-matrix convention this extension has exchange matrix and symmetrizer
\[ \widehat B_t=\begin{pmatrix}B_t&-E_U\\E_U^{\mathsf T}&0\end{pmatrix},\qquad \widehat D=\operatorname{diag}(D,D_U), \]
where $E_U$ includes the mutable coordinate lattice in the full coordinate lattice. Let $g$ be a tropical
point with finite principal-coefficient lift, and let $g_t$ denote its coordinates at $t$. Its
\emph{principal-coefficient $F$-polynomial} $\mathcal F_{t,g}$ is determined by
\[ \widehat\vartheta^{\,t}_{(g_t,0)}=x^{g_t}\mathcal F_{t,g}(\widehat y_k z_k:k\in U),\qquad \widehat y_k=x^{-B_{k,V}(t)}. \]
We use $Y_k$, $k\in U$, as the indeterminates of this polynomial. The exponents of $z$ distinguish its
terms. Theta positivity and pointedness give nonnegative integral coefficients and constant term
one~\cite{GHKK}. For a cluster variable this is the $F$-polynomial of Fomin and
Zelevinsky~\cite[Definition~3.3]{FZ4}. In the projective-weight convention of
Section~\ref{sec:mutable-tropical-boundary-pairing}, $\mathcal F_{t,g}=F_{-(g_t)_U}$.

\begin{lemma}
\label{lem:univ-F-coherence}
Fix a principal extension at one seed. If a finite theta function
on this extension has degree $(g_t,a_t)$ at a seed $t$, its canonical
$F$-polynomial there is $\mathcal F_{t,g}$, where $g$ is the projected tropical point. Multiplication by a Laurent
monomial in the original or auxiliary frozen variables leaves this
polynomial unchanged.
\end{lemma}

\begin{proof}
At $t$, the auxiliary exchange matrix is the principal $c$-matrix
$C_t$. It is unimodular by sign coherence and the tropical
seed identities~\cite{GHKK,NZ}. Frozen translation gives
$\widehat\vartheta_{(g_t,a_t)}=z^{a_t}\widehat\vartheta_{(g_t,0)}$.
To compare the latter function with the principal extension based
at $t$, denote the new auxiliary variables by $u_k$ and apply the monomial change
$x^rz^b\longmapsto x^ru^{bC_t^{-\mathsf T}}$.
It fixes the original variables and takes the incoming function
$1+x^{-B_{k,V}(t)}z^{e_kC_t^{\mathsf T}}$ to
$1+x^{-B_{k,V}(t)}u_k$. It also fixes the mutable wall normals.
Uniqueness of consistent completion and mutation invariance of
cluster scattering diagrams~\cite{GHKK} therefore identify the two
scattering diagrams and their theta functions. The change identifies
their coefficient monoids, so the comparison holds before
specialization. Frozen translation proves the last assertion.
\end{proof}

The affine injection $\alpha\mapsto(g_t+\alpha\widetilde B_t^{\mathsf T},\alpha)$ sends the Newton polytope
of $\mathcal F_{t,g}$ onto that of the lifted theta function. The coefficient at each vertex is therefore
one~\cite[Theorem~3.15]{CMMM}.

Write $N_{t,g}=\Newt(\mathcal F_{t,g})$, $h_{t,g}(w)=\max_{\alpha\in N_{t,g}}\alpha w$, and
$w_{t,g}=D_U(g_t)_U^{\mathsf T}$. We write $\mathsf F$ for the extension of the invariant $\mathsf F_D$
of Section~\ref{sec:boundary-actions} to these theta functions, suppressing the fixed symmetrizer $D$.

\begin{proposition}
\label{prop:universal-symmetric-F}
For theta functions with finite principal-coefficient lifts, the
quantity
\[ \mathsf F(\vartheta_g,\vartheta_h)=h_{t,g}(w_{t,h})+h_{t,h}(w_{t,g}) \]
is independent of $t$. It is a symmetric nonnegative integer and is
unchanged by frozen Laurent factors in either argument. When the
extended exchange matrix has full column rank, it is Cao's
$F$-invariant normalized to $D_U$~\cite[Theorem~4.10]{Cao}. For cluster monomials with trivial coefficients this also recovers~\cite[Proposition~4.30]{Cao}.
\end{proposition}

\begin{proof}
Lift both functions to the same principal extension. This extension
admits a compatible skew form. With
$K=(D_U\mid0_F)$, we use
\[ \Gamma=\begin{pmatrix}0&-K^{\mathsf T}\\K&\widetilde B^{\mathsf T}K^{\mathsf T}\end{pmatrix},\qquad (\widetilde B^{\mathsf T}\mid I_U)\Gamma=(D_U\mid0_F\mid0_U). \]
The lower right submatrix is $-B_{U,U}D_U$, which is skew-symmetric. The lifted theta functions are positive and
compatibly pointed, so Cao's invariant theorem applies
\cite[Theorem~4.10]{Cao}. Lemma~\ref{lem:univ-F-coherence} identifies
his canonical polynomials in every seed with the
principal-coefficient polynomials defined above. This proves seed independence. Both Newton polytopes
contain zero, so both support values are nonnegative. Integrality
and invariance under frozen factors follow from the definition.
When $\widetilde B$ has full column rank, distinct coefficient degrees give distinct Laurent exponents. Thus
the principal-coefficient polynomial is also Cao's canonical polynomial in the original seed.
For the normalization, prescribe $\widetilde B^{\mathsf T}\Gamma=K$ on the
independent columns of $\widetilde B$. Since $K\widetilde B$ is skew-symmetric,
we can complete these columns to a rational basis and extend the prescribed
pairings to a rational alternating form $\Gamma$. Choose $c>0$ integral
with $c\Gamma$ integral. Applying Cao's definition to $c\Gamma$ with
symmetrizer $cD_U$ and dividing by $c$ gives the stated normalization.
\end{proof}

Two theta functions are \emph{$F$-compatible} when their $F$-invariant vanishes.

\subsection{Maximal raising and Newton faces}\label{sec:maximal-newton-faces}

Assume mutable reddening for the rest of this section. To compute one maximal raising step, choose a seed in which $i$ is a sink.
We use its coordinates for this step. Let $m$ be the exponent vector of $M_i$, so $m_U=-B_{i,U}$ and $m_F=0$. Write
\[ v=m-e_i,\qquad q=D_U m_U^{\mathsf T},\qquad J=\{k\in U:m_k>0\}. \]
For $g\in\mathcal B_\theta^+$, the element $P_i g=r_i^{\rho_i(g)}g$ is the highest element of its
$i$-string. We suppress the seed $t$ in $\mathcal F_{t,g}, N_{t,g},h_{t,g}$ and $w_{t,g}$.
The polytope $N_g$ lies in the nonnegative orthant and contains zero, so $N_g^0=N_g\cap q^\perp$
is its face minimizing $q$. Denote the support function of this face by $h_g^0$.

\begin{proposition}
\label{prop:universal-face}
In the chosen seed,
\[ P_i g=g+g_i v,\qquad \mathcal F_{P_i g}=\left.\mathcal F_g\right|_{Y_k=0\ (k\in J)},\qquad N_{P_i g}=N_g^0. \]
The polynomial identity holds before coefficient specialization.
\end{proposition}

\begin{proof}
Take the principal extension at this seed. The lift
$\widehat\vartheta_{(g,0)}$ is regular at every original frozen
divisor by positivity, and at every auxiliary divisor because its
auxiliary exponents are nonnegative. The maximal derivative formula
of Corollary~\ref{cor:tropical-maximal-raising}, applied in this
extension, gives
$R_i^{(g_i)}\widehat\vartheta_{(g,0)}=\widehat\vartheta_{(g+g_iv,0)}$.
Skew-symmetrizability shows that a term of coefficient degree
$\alpha$ has $x_i$-exponent
$g_i-d_i^{-1}\alpha q$. The divided derivative selects exactly
those terms for which $\alpha q=0$, equivalently $\alpha_k=0$ for
$k\in J$. Comparing auxiliary exponents proves the polynomial
identity. The exponent set lies in $\alpha q\geq0$, so its convex
hull meets $q^\perp$ in precisely the convex hull of the surviving
terms.
\end{proof}

We abbreviate $\mathsf F(\vartheta_g,\vartheta_h)$ to $\mathsf F(g,h)$. To separate
the effect of restricting to a face from that of changing the direction, define
\[ A_i(g;h)=h_g(w_h)-h_g^0(w_h),\qquad B_i(g;h)=h_h(w_g+g_iq)-h_h(w_g). \]

\begin{corollary}
\label{cor:all-rank-F-projection}
Maximal raising satisfies
\begin{align*}
 \mathsf F(P_i g,P_i h)&=\mathsf F(g,h)-A_i(g;h)-A_i(h;g),\\
 \mathsf F(P_i g,h)&=\mathsf F(g,h)-A_i(g;h)+B_i(g;h),\\
 0\leq B_i(g;h)&\leq g_i\mathsf F(M_i,\vartheta_h),\\
 g_i&=\ord_{x_i}(\vartheta_g)+\frac{1}{d_i}\mathsf F(M_i,\vartheta_g).
\end{align*}
In particular, simultaneous maximal raising does not increase
$\mathsf F$. Equality holds exactly when the $w_h$-maximizing face
of $N_g$ meets $N_g^0$ and the $w_g$-maximizing face of $N_h$ meets
$N_h^0$. The map $P_i$ is idempotent, its image is $F$-compatible
with $M_i$, and its fixed points are precisely the regular $g$ with
$\ord_{x_i}(\vartheta_g)=\mathsf F(M_i,\vartheta_g)=0$.
Every finite composition of simultaneous maximal raising maps
preserves $F$-compatibility.
\end{corollary}

\begin{proof}
We have $w_{P_i g}=w_g+g_iq$ and $N_{P_i g}=N_g^0$.
The functional $q$ vanishes on both faces $N_g^0$ and $N_h^0$. This gives the first two identities.
Since a face has no larger support value than the whole polytope, both $A_i$ terms are nonnegative. Either
term vanishes precisely when the indicated maximizing face meets the corresponding face perpendicular to
$q$. Nonnegativity of the coefficient exponents and subadditivity of support functions give
$0\leq B_i(g;h)\leq g_i h_h(q)$. Since $M_i$ is a seed monomial,
$h_h(q)=\mathsf F(M_i,\vartheta_h)$.

The smallest $x_i$-exponent of $\vartheta_g$ is
$g_i-d_i^{-1}h_g(q)$, which proves the last identity. The new
$i$-coordinate and the support value at $q$ are both zero. This
proves idempotence and the assertion about the image. The last identity
characterizes the fixed points since both summands are nonnegative. The final assertion follows by iteration.
\end{proof}

If $\mathsf F(M_i,\vartheta_h)=0$, raising only the first argument
also does not increase $\mathsf F$. The decrease is then $A_i(g;h)$.
The restricted support function can also be recovered by
\[ h_g^0(w)=h_g(w-tq)\qquad\text{for all sufficiently large }t. \]
Indeed, each exponent $\alpha$ outside the face ceases to maximize
once $t>(\alpha w-h_g^0(w))/(\alpha q)$, and there are only
finitely many exponents.

For an isolated zero exchange column at $k$, the rank-one factor is
$\vartheta_a=2^{(-a)_+}x^a$, with
$\mathcal F_a(Y)=(1+Y)^{(-a)_+}$, and its contribution to
$\mathsf F(a,b)$ is
$d_k((-a)_+(b)_++(-b)_+(a)_+)$. Mutation negates both $g$-vectors
and preserves this value. Since $m_k=0$, boundary raising leaves
this factor unchanged.

For the symmetric $F$-invariant, a map $Q$ on regular points satisfying
$\mathsf F(P_i g,h)=\mathsf F(g,Qh)$ for all regular $g,h$ exists if and only if $M_i=1$. Indeed, if $m_k>0$, take $g=e_i$ and let $\vartheta_h=x_k'$ be the adjacent
cluster variable. Its $F$-polynomial is $1+Y_k$, so the left side is $d_km_k>0$, while every pairing
with $x_i$ is zero. If $M_i=1$, maximal raising removes an independent frozen factor and
$Q=\operatorname{Id}$ works.

\subsection{Adjunction for the valuation pairing}
\label{sec:finite-theta-adjunction}

For a real direction $n\in N^\bullet_{\mathbb R}=N^\bullet\otimes_{\mathbb Z}\mathbb R$, let
$\mathcal K(g,n)=\operatorname{val}_n(\vartheta_g)$ denote the minimum of $n$ on the Laurent
support of $\vartheta_g$. In the chosen seed, $P_i g=g+g_i v$. The transpose of this linear map is
\[ Q_i n=n+\langle v,n\rangle e_i^*. \]
It fixes every coordinate except the $i$th, which becomes $\langle m,n\rangle$. Both $P_i$ and $Q_i$
are idempotent. Moreover, $Q_i$ preserves the chiral-dual lattice $N^\bullet$. Indeed, if
$n_a=(d_a/\ell)z_a$, the new integral coordinate at $i$ is $\sum_{k\in U} b_{ki}z_k$, since $d_km_k=d_i
b_{ki}$.

Let $\mathcal S_i$ be the Laurent support of $\vartheta_{-m}$ in the chosen seed. Define
\[ W_i(n)=-\langle m,n\rangle-\mathcal K(-m,Q_i n),\qquad \Omega_i=\{n:W_i(n)=0\}. \]
Since $-m\in\mathcal S_i$ and $\langle m,Q_i n\rangle=\langle m,n\rangle$, we have
\[ W_i(n)=\max_{a\in\mathcal S_i}\bigl(-\langle a+m,Q_i n\rangle\bigr)\geq0. \]

\begin{lemma}
\label{lem:dual-width-detection}
For every regular $g$ and every real direction $n$,
\[ 0\le\Delta_i(g;n):=\mathcal K(P_i g,n)-\mathcal K(g,Q_i n)\le g_i W_i(n). \]
The difference vanishes exactly when the face of $\Newt(\vartheta_g)$ minimizing
$Q_i n$ meets the face of highest $x_i$-degree.
\end{lemma}

\begin{proof}
Write $n'=Q_i n$. Every term of $\vartheta_{P_i g}$ has $x_i$-degree zero,
so its valuations at $n$ and $n'$ agree. By Corollary~\ref{cor:tropical-maximal-raising}
its support is the translate by $g_i v$ of the exponents of highest $x_i$-degree in
$\vartheta_g$. Since $\langle v,n'\rangle=0$, the two valuations defining $\Delta_i$ are the minima of $n'$ on this face
and on the whole polytope, respectively. This proves the lower
bound and the equality criterion.

For $n\in N^\bullet$, let $A$ be the Laurent support of $\vartheta_{n'}^\vee$.
By \eqref{eq:dual-theta-F-polynomial}, each $\eta\in A$ differs from $n'$ by a
nonnegative combination of the mutable coordinate vectors $e_k^*$. Thus
\[ 0\le\langle v,\eta\rangle=\langle m,\eta-n'\rangle,\qquad \max_{\eta\in A}\langle v,\eta\rangle=W_i(n), \]
where the last equality is reciprocity at $(-m,n')$. Reciprocity also gives
\[ \Delta_i(g;n)=\min_{\eta\in A}\langle g+g_i v,\eta\rangle -\min_{\eta\in A}\langle g,\eta\rangle . \]
Using a minimizer of the second expression in the first gives the upper bound.
Positive homogeneity extends it to rational directions and continuity to real directions.
\end{proof}

Write $\vartheta_g^0$ and $\vartheta_n^{\vee,0}$ for the theta functions of degrees $g$ and
$n$ in the pattern obtained by freezing $J$ and in its chiral dual, respectively.
By Proposition~\ref{degree}, $\vartheta_g^0$ is the sum of the terms of highest
$x_i$-degree in $\vartheta_g$. Hence
\begin{equation}\label{eq:frozen-theta-adjunction}
 \mathcal K(P_i g,n)=\operatorname{val}_{Q_i n}(\vartheta_g^0)
                    =\operatorname{val}_g(\vartheta_{Q_i n}^{\vee,0}).
\end{equation}
The first equality holds for all real directions. For $n\in N^\bullet$ the second follows
from reciprocity and Lemma~\ref{lem:chiral-dual-finiteness}, since freezing preserves
injective reachability~\cite[Theorem~5.7]{QinFreeze}
(see~\cite[Theorem~3.1.3]{MullerReddening} for quivers).

\begin{theorem}
\label{thm:finite-maximal-adjunction}
For a real direction $n\in N^\bullet_{\mathbb R}$, there exists a real direction $n'$ such that
\[ \mathcal K(P_i g,n)=\mathcal K(g,n')\qquad\text{for every }g\in\mathcal B_\theta^+ \]
if and only if $n$ belongs to the rational polyhedral cone
\[ \Omega_i=\bigcap_{a\in\mathcal S_i}\{n:\langle a+m,Q_i n\rangle\geq0\}. \]
The adjoint direction is unique and equals $Q_i n$. For $n\in N^\bullet$ it also belongs to $N^\bullet$.
The map $Q_i$ retracts $\Omega_i$ onto $\Omega_i\cap v^\perp$.

Let $I_k$ be the variable of the injective seed $t[1]$ with mutable degree $-e_k$ in
the chosen seed $t$. It suffices to test the identity on the variables of $t$ and on the
squarefree cluster monomial $\prod_{k\in J} I_k$, with the empty product understood as $1$.
The cone $\Omega_i$ is the whole valuation space exactly when $M_i=1$.
\end{theorem}

\begin{proof}
Testing the seed variables forces $n'=Q_i n$, since maximal raising fixes
$x_a$ for $a\ne i$ and sends $x_i$ to $x^m$. If $n\in\Omega_i$,
Lemma~\ref{lem:dual-width-detection} gives the identity for all regular $g$.

For $k\in J$ write $a_k=-e_k+c_k$ for the degree of $I_k$ at $t$, with $c_k$
supported on $F$. Its pointing term gives
$\delta_k=\langle a_k,n'\rangle-\operatorname{val}_{n'}(I_k)\ge0$.
Frozen translation gives $\vartheta_{-m}=\prod_{k\in J}(x^{-c_k}I_k)^{m_k}$,
hence $W_i(n)=\sum_{k\in J}m_k\delta_k$.
The squarefree product has degree $a=\sum_{k\in J}a_k$. After freezing $J$ this
degree is supported on frozen variables, so $\vartheta_a^0=x^a$.
By~\eqref{eq:frozen-theta-adjunction}, $\Delta_i(a;n)=\sum_{k\in J}\delta_k$.
Since $m_k>0$ for each $k\in J$, the squarefree test is equivalent to
$W_i(n)=0$.

Idempotence gives $W_i(Q_i n)=W_i(n)$, and the image of $Q_i$ is $v^\perp$.
This proves the retraction. If $M_i=1$, then $W_i$ vanishes identically.
Otherwise choose $k\in J$ and take $n=e_k^*$. The adjacent variable $x_k'$
has two Laurent terms. The displacement from the pointing term to the other
term is $-B_{k,V}$ and strictly decreases the $x_i$-degree. Its pairing with
$n'=e_k^*+m_ke_i^*$ is $-m_k b_{ki}<0$. Thus the minimizing term has smaller
$x_i$-degree and adjunction fails by Lemma~\ref{lem:dual-width-detection}.
\end{proof}

For example, let $xx'=1+f$, with $x$ mutable and $f$ a frozen sink.
Then $R_f=x\partial_f$, and maximal raising sends $f$ to $x$ and $x'$ to $1$. In the coordinates
$(x,f)$, the support of $\vartheta_{-e_x}=x'/f=x^{-1}(1+f^{-1})$ gives
\[ Q_f(u,w)=(u,u),\qquad \Omega_f=\{(u,w):u\leq0\}. \]
For $g=(-1,1)$, the degree of $x'$, we have
$\Delta_f(g;(u,w))=W_f(u,w)=\max(0,u)$. Thus the upper bound in
Lemma~\ref{lem:dual-width-detection} is attained even when it is positive.

For $n\in N^\bullet$ the two minima in the proof of
Lemma~\ref{lem:dual-width-detection} extend $\Delta_i(g;n)$ to a homogeneous
piecewise-linear function of $g$. The adjunction domain and the map $Q_i$
on it are intrinsic because valuations on the variables of a seed distinguish
dual tropical points.

For a word $(i_1,\ldots,i_r)$ write $g^{(0)}=g$ and $g^{(k)}=P_{i_k}g^{(k-1)}$.
Starting at $n_r=n$, define $n_{k-1}=Q_{i_k}n_k$ for $k=r,\ldots,1$, using
the corresponding optimizing seed at each step. Between seeds we transport
directions by tropicalizing the exchange relation. At mutation in $u$ only
the $u$th coordinate changes, to
\[ \min\Bigl\{\sum_a[b_{ua}]_+ n_a,\ \sum_a[-b_{ua}]_+ n_a\Bigr\}-n_u. \]
Since theta functions and mutations are subtraction-free, the valuation
of the same theta function agrees in the two charts. The intermediate
valuations therefore cancel when we sum the one-step bounds, giving
\[ 0\le\mathcal K(g^{(r)},n)-\mathcal K(g,n_0) \le\sum_{k=1}^r\rho_{i_k}(g^{(k-1)})W_{i_k}(n_k). \]
In particular, the adjunction iterates whenever $n_k\in\Omega_{i_k}$ at every step.

For rational $n$ there is also a finite test for adjunction of the
composite $P=P_{i_r}\cdots P_{i_1}$ itself. In a reference seed its only
possible adjoint direction $n'$ has coordinates $n'_a=\mathcal K(Pe_a,n)$,
by testing the seed variables. Compare $\mathcal K(Pg,n)$ and $\mathcal K(g,n')$
as functions of $g$. Both are homogeneous and piecewise linear with finitely
many rational pieces. Indeed, clear denominators in the directions and use
reciprocity, dual finiteness and the piecewise-linear formula for $P$.
Subdivide $\mathcal C^+$ into common cones of linearity, intersecting
with orthants to make the cones pointed. Equality on their primitive
rays is necessary and sufficient, since these are regular lattice points
and generate the cones over $\mathbb R_{\ge0}$.

Suppose the original exponent lattice admits a rational skew form $\Gamma$ with $\widetilde B^{\mathsf
T}\Gamma=(D_U\mid0_F)$. In our convention, Cao's \emph{tropical invariant}~\cite[Definition~4.6 and
Theorem~4.10]{Cao}, with the same normalization to $D_U$, is
\[ \mathsf A_\Gamma(g,h)=g\Gamma h^{\mathsf T}+h_g(D_U h_U^{\mathsf T})=-\mathcal K(g,-\Gamma h^{\mathsf T}). \]
The second equality follows by expanding the valuation in the
principal-coefficient $F$-polynomial. Theorem~\ref{thm:finite-maximal-adjunction}
therefore gives, for any integral $h'$, the criterion
\begin{align*}
 &\mathsf A_\Gamma(P_i g,h)=\mathsf A_\Gamma(g,h')\quad\text{for every regular }g\\
 &\hspace{2em}\Longleftrightarrow\quad
 -\Gamma h^{\mathsf T}\in\Omega_i\quad\text{and}\quad
 \Gamma(h')^{\mathsf T}=Q_i\Gamma h^{\mathsf T}.
\end{align*}
If $\Gamma$ is invertible, the only possible solution satisfies
$(h')^{\mathsf T}=\Gamma^{-1}Q_i\Gamma h^{\mathsf T}$.
If $\Gamma$ is singular, the integral solutions are either empty
or a coset of the integral kernel of $\Gamma$. In either case,
clearing denominators and using Smith normal form tests integrality.

\section{Maximal operators and string coordinates}
\label{sec:tropical-strings}

\subsection{String cones and highest theta functions}

Assume mutable reddening. A word may mix sink and source derivations.
Each letter $i$ specifies a frozen vertex and a choice of sink or source
at that vertex, subject to the corresponding reachability condition.
Write $R_i$ for the chosen derivation, $r_i,l_i$ for its
leading map and partial inverse, $\rho_i$ for the upper string length
and $P_i$ for maximal raising. For a source we use the sink operators in
the opposite pattern and transport the result back to the original pattern.

For $\mathbf i=(i_1,\ldots,i_r)$ and $g\in\mathcal B_\theta^+$ start with $g^{(0)}=g$ and set
\[ n_k=\rho_{i_k}(g^{(k-1)}),\qquad g^{(k)}=P_{i_k}g^{(k-1)}\qquad(1\le k\le r). \]
The \emph{string datum} is $\mathbf s_{\mathbf i}(g)=(n_1,\ldots,n_r)$. From
$\Psi_{\mathbf i}(g)=(\mathbf s_{\mathbf i}(g),g^{(r)})$ we recover $g$ by applying
$l_{i_r}^{n_r},\ldots,l_{i_1}^{n_1}$ to $g^{(r)}$ in that order.

\begin{theorem}\label{thm:tropical-string-charts}
In each reference seed, $\Psi_{\mathbf i}$ extends to a homogeneous piecewise
integral-linear embedding $\mathbb R^V\to\mathbb R^r\times\mathbb R^V$ with a
piecewise integral-linear inverse on its image. The image of $\mathcal C^+$ is a convex rational polyhedral cone and
\[ \Psi_{\mathbf i}(\mathcal B_\theta^+) =\Psi_{\mathbf i}(\mathcal C^+)\cap(\mathbb Z^r\times\mathbb Z^V). \]
These pairs form a finitely generated saturated monoid. The string data alone form
a finitely generated monoid.
\end{theorem}

\begin{proof}
We first describe a single step in a fixed reference seed. Write $\eta_B$
for the codegree map $\eta_\theta$ from the pattern of $B$ to that of
$-B$. It identifies the two indices of the same theta function.
By Proposition~\ref{prop:opposite} and Lemma~\ref{lem:restriction},
it preserves regularity and $\eta_{-B}\eta_B=\Id$ on the lattice.

By Proposition~\ref{prop:theta-opposite-label} and Theorem~\ref{thm:tropical-dt-duality},
\[ \eta_B(g)=g-f(g)B_{U,V},\qquad d_u f(g)_u=\mathsf E(-e_u,-g_U)=\mathsf E^{\rm op}(g_U,e_u). \]
The last expression is the maximum of finitely many linear forms in $g$,
since the opposite $F$-polynomial is fixed. Thus $f$ is rational piecewise
linear and takes integral values on the lattice. In each full-dimensional
cone of linearity choose an integral interior point $w$. For $N$ large,
$Nw$ and $Nw+e_j$ both lie in the cone for every $j$. Subtracting their
images proves integrality of the linear formula. The same argument applies
to $\eta_{-B}$. The inverse identities extend to rational points by
homogeneity and to real points by continuity.

For a sink let $\Phi_i$ be tropical transport to a sink-optimizing seed.
For a source let $T_i$ be the corresponding transport in the opposite
pattern. Then $\Phi_i=T_i\eta_B$ and $\Phi_i^{-1}=\eta_{-B}T_i^{-1}$.
In the resulting sink chart write $v_i=m_i-e_i$ and $a=\Phi_i(g)$.
The step and its inverse on the image are
\[ (n,p)=(a_i,\Phi_i^{-1}(a+a_iv_i)),\qquad g=\Phi_i^{-1}(\Phi_i(p)-nv_i). \]
In particular each step returns $p$ to the reference coordinates.
Composition gives the claimed embedding and inverse. Since the inverse
preserves integral points, the lattice equality follows.

Write $\Psi_{\mathbf i}(g)=(s(g),p(g))$. To prove convexity, consider the
algebra homomorphism
\[ \mathcal E_{\mathbf i}(f)=\exp(z_rR_{i_r})\cdots\exp(z_1R_{i_1})f \ \in\operatorname{Mid}^+[z_1,\ldots,z_r]. \]
Local nilpotence makes the expression polynomial. By
Corollary~\ref{cor:tropical-maximal-raising} in the appropriate pattern
at each step, the lexicographically greatest term of
$\mathcal E_{\mathbf i}(\vartheta_g)$, with $z_1$ first, is
$z^{s(g)}\vartheta_{p(g)}$. For a fixed string datum, distinct initial indices give distinct
final indices by injectivity. Linear independence of their theta functions
prevents cancellation at the greatest string in any theta expansion.
The negative of the leading exponent defines a valuation on
$\operatorname{Mid}^+$ with values in the lexicographically ordered group
$\mathbb Z^r$, as for flag varieties in~\cite[Theorem~4.1]{KavehStrings}.

For regular $g,h$, write $\vartheta_g\vartheta_h=\sum_b c_b\vartheta_b$
and set $s_*=s(g)+s(h)$. Comparing the greatest exponents and their
coefficients gives
\[ \max_{c_b\ne0}s(b)=s_*,\qquad \vartheta_{p(g)}\vartheta_{p(h)} =\sum_{s(b)=s_*}c_b\vartheta_{p(b)}. \]
In the principal extension the product of the lifts at $(p(g),0)$ and
$(p(h),0)$ contains the lift at $(p(g)+p(h),0)$ with coefficient one
\cite[Corollary~2.5 and Example~2.6]{CMMM}. Positivity keeps the
coefficient of $\vartheta_{p(g)+p(h)}$ nonzero after specialization.
Thus some $b$ satisfies $\Psi_{\mathbf i}(b)=(s_*,p(g)+p(h))$, proving
closure of the lattice points under addition.

By Corollary~\ref{cor:regular-theta-cone} the image of $\mathcal C^+$
is a finite union of rational polyhedral cones, one for each piece of
linearity. Clearing a common denominator gives closure under addition
on rational points. These are dense and the union is closed, so it is
closed under addition everywhere. It is therefore the convex cone
generated by the combined finite sets of generators of the pieces.
The lattice equality gives saturation, and Gordan's lemma gives finite
generation, which passes to the projection onto the string coordinates.
\end{proof}

The image is closed under addition even though $\Psi_{\mathbf i}$ need not be additive.
Take $xy=a+b$ with mutable row
$(0,1,-1)$ in the order $x,a,b$ and all symmetrizing weights equal to one.
Apply $y\partial_b$ in the $y$-chart, then $x\partial_b$ in the $x$-chart.
Write $g(f)$ for the index of $f$ in the $x$-chart and abbreviate
$\Psi_{\mathbf i}(g(f))$ to $\Psi(f)$. Since $g(1)=0$, we get
\[ \Psi(x)=(1,0,0),\quad \Psi(y)=(0,1,0),\quad \Psi(b)=(1,1,0),\quad \Psi(a)=(0,0,e_a). \]
Thus $\Psi(x)+\Psi(y)=\Psi(b)$, whereas $g(x)+g(y)=e_a$.

Now suppose the sink colors have exact partners and finite Cartan type.
Take a reduced word for the longest element. The final point $g^{(r)}$ is the highest vertex of its component by Corollary~\ref{cor:paired-tropical-crystals} and~\cite[Section~1]{LittelmannStrings}.
Thus the lattice points in the fiber over a highest vertex $p$ are exactly the strings
of its component. This fiber is a polytope. Indeed, it contains $(0,p)$ and the component
is finite, so a nonzero rational recession direction is impossible. For the classical string cone see~\cite[Proposition~3.5]{BZStrings}.

\begin{corollary}\label{cor:finite-highest-theta-test}
Assume mutable reddening and let $S$ be a set of sink-reachable colors.
Write $A_S^+$ for the common kernel of the $R_i$, $i\in S$, in $\operatorname{Mid}^+$.
In each seed the indices of the theta functions in $A_S^+$ are precisely the lattice
points of a rational polyhedral cone $H_S$. Write $\mathbf1=(1)_{u\in U}$ and
$\delta(g)=\mathsf E^{\rm op}(g_U,\mathbf1)$, the degree of $\mathcal F_g$ for
$\deg Y_u=d_u$. The cone
\[ \widehat H_S=\{(g,m):g\in H_S,\ m\ge\delta(g)\} \]
is pointed and rational polyhedral. The functions $\vartheta_g$ for $(g,m)$ in its
\emph{Hilbert basis}, the minimal additive generating set of its lattice points,
generate $A_S^+$.

Now choose exact pairs $(i,\sigma(i))$, $i\in I$, as in Theorem~\ref{thm:relative-dt-lusztig},
and suppose $S\subseteq I$ has finite Cartan type. For a lift $\Phi$ inducing $\kappa$ on tropical points,
the equality $\Phi=n_S$ on $A_S^+$ holds if and only if
$\kappa(g)=w_{0,S}g$ for each primitive generator $(g,m)$ of a nonvertical extreme ray.
\end{corollary}

\begin{proof}
For a word listing $S$ once, the face on which all string coordinates vanish has the
form $\{0\}\times H_S$ by Theorem~\ref{thm:tropical-string-charts}. Indeed, if all string
coordinates vanish, every step fixes the initial point. By perfectness, the corresponding
theta functions form a basis of the common kernel. Theorem~\ref{thm:tropical-dt-duality} identifies
the weighted degree $\deg_D\mathcal F_g$ with $\mathsf E^{\rm op}(g_U,\mathbf1)$.
This is the support function of the Newton polytope of the opposite $F$-polynomial
of mutable degree $-\mathbf1$, evaluated at $-g_UD_U$. Thus $\delta$ is nonnegative,
subadditive and positively homogeneous, and its epigraph over $H_S$ is rational polyhedral.
If this cone contained a line, it would contain opposite nonzero lattice points
$\pm(g,m)$ with $m=\delta(g)=\delta(-g)=0$. Both principal lifts would be monomials
$x^{\pm g}$. Laurentness after mutation at $u$ forces $\pm g_u\ge0$, since a negative
exponent leaves a nonunit exchange binomial in the denominator. The two monomials
are then frozen, and their regularity forces $g=0$. This proves pointedness.

Let $g=\sum_jg_j$ with all $g_j$ highest and $\delta(g)=\sum_j\delta(g_j)$.
Specialize the auxiliary variable at each $u$ to $t^{d_u}$. The principal lift at $h$
then has $t$-degree $\delta(h)$.
The product has a finite theta expansion by Proposition~\ref{prop:fullrank}. Its
unshifted term is the lift at $g$, with coefficient one. Every other summand is a
positive multiple of $t^k$ times a lift at $h$, with $k>0$, because its auxiliary
exponent is nonzero and nonnegative~\cite[Corollary~2.5 and Example~2.6]{CMMM}.
Positivity gives $k+\delta(h)\le\sum_j\delta(g_j)=\delta(g)$. At $t=1$ the product
lies in $A_S^+$, whose highest theta basis is part of the localized theta basis.
By positivity, each $\vartheta_h$ that occurs is therefore highest, and
\[ \prod_j\vartheta_{g_j} =\vartheta_g+\sum_{\delta(h)<\delta(g)}c_h\vartheta_h,\qquad c_h\in\mathbb Z_{\ge0}. \]

In any decomposition $(g,\delta(g))=\sum_j(g_j,m_j)$ into lattice points of the
epigraph, subadditivity gives $\delta(g)\le\sum_j\delta(g_j)\le\sum_jm_j=\delta(g)$.
Taking a Hilbert basis decomposition and using the product formula, induction on
$\delta(g)$ proves the generation assertion. In degree zero the sum of lower terms
is empty. For a related finite-generation theorem see~\cite[Theorem~8.19]{GHKK}.

Let $\tau=w_{0,S}^{-1}\kappa$. This injective map commutes with positive integer
scaling by Proposition~\ref{prop:theta-dt-reversal} and the formulas for the string
reflections in Section~\ref{sec:cs-tits}. For every highest vertex $h$ we have
$n_S\vartheta_h=\vartheta_{w_{0,S}h}$ by the proof of
Theorem~\ref{thm:relative-dt-lusztig}. This proves necessity.

Suppose the ray tests hold. Given a nonzero highest vertex $g$, express a positive
integral multiple $a(g,\delta(g))$ as a sum of primitive ray generators.
The preceding degree inequality forces equality throughout, excluding vertical
summands. Let $f$ be the product of the corresponding theta functions. The maps
$\Phi$ and $n_S$ agree on $f$. Comparing their theta expansions shows that $\tau$
permutes the highest vertices occurring in $f$. By the product formula, $ag$ is
the unique such vertex of largest $\delta$-degree. Thus $\tau(g)$ is highest by
homogeneity, and if $\tau(g)\ne g$ then $\delta(\tau(g))<\delta(g)$. A nonfixed
highest vertex of least degree would therefore map to a fixed vertex, contradicting
injectivity. This proves sufficiency.
\end{proof}

The theta functions at the nonvertical rays need not generate $A_S^+$.
For example, take the $B_2$ seed $(x_1,x_2;f,h)$ with weights $(2,1,1,1)$ and
$\widetilde B^{\mathsf T}=\left(\begin{smallmatrix}0&-2&2&0\\1&0&-1&1\end{smallmatrix}\right)$.
Number the cluster variables cyclically with $x_1x_3=x_2^2+f^2$.
In the $(x_3,x_4)$-chart, $R_f=x_4\partial_f$,
$x_2x_4=x_3+fh$ and $x_3x_5=x_4^2+h^2$. Since $M_h^\star=x_2$, the identity $R_fx_2=h$
makes $(f,h)$ a covering exact pair. The six cluster variables have order zero at
both frozen divisors and $f$-degrees $2,1,0,0,0,1$ in this chart. Their cluster cones
cover the mutable plane, so the highest monomials for $S=\{f\}$ are powers of $h$
times monomials in $(x_3,x_4)$ or $(x_4,x_5)$.

In the initial seed the triples $(g_U,\delta(g))$ for $x_3,x_4,x_5$ are $(-1,2,2),(-1,1,3),(-1,0,4)$, with zero
frozen coordinates. The middle triple is the midpoint of the others and degrees add
in each cluster. The nonvertical rays therefore give $x_3,x_5,h$. Changing the sign of
$x_4$ in the $(x_3,x_4)$-chart fixes all three, so their algebra does not contain $x_4$.

\subsection{Cluster monomials}

For cluster monomials we can follow an entire cluster through a maximal raising step.
Here an \emph{ordinary cluster monomial} is a monomial with nonnegative exponents in the
mutable and frozen variables of one seed. In the generic basis setting,
\cite[Corollary~A.3]{FeiCrystal} treats generalized cluster monomials.

\begin{theorem}\label{thm:maximal-cluster-monomials}
Let $R_i$ be a canonical sink derivation and choose a sink-optimizing seed for $i$.
For every seed $t$ there is a seed $s$ such that $R_i^{(d)}z$ is an ordinary
monomial of $s$ for every ordinary cluster monomial $z$ of $t$, where $d=\deg_{R_i}z$.
One can reach $s$ from the chosen optimizing seed without mutating any vertex adjacent to $i$
in that seed. On the monomials of $t$, the map $z\mapsto R_i^{(\deg_{R_i}z)}z$ is multiplicative
and acts on exponents by a matrix of nonnegative integers. The same conclusions hold for source
derivations. Both statements hold without reddening.
\end{theorem}

\begin{proof}
In the chosen sink-optimizing seed write $M_i=x^{m_i}$ and let
$J=\{u\in U:b_{iu}<0\}$. Let $q_z$ be the sum of the Laurent terms of $z$ having maximal $x_i$-exponent. Then
$R_i^{(d)}z=x^{d(m_i-e_i)}q_z$.
Lift the monomial $z$, in its own seed, to the principal extension based at the optimizing seed.
Multiply the lift by a Laurent monomial in the auxiliary frozen variables so that its
pointing exponent in the optimizing seed has zero auxiliary coordinates. Terms of
auxiliary degree $\nu$ have $x_i$-exponent equal to the pointing exponent minus $\sum_{u\in J}\nu_u
b_{ui}$. Hence $q_z$ is the specialization of the part with $\nu_J=0$. Qin's freezing theorem identifies
this part with a localized cluster monomial of the pattern with $J$ frozen~\cite[Theorem~5.11]{QinFreeze}.
The chamber of $t$ lies in a reachable chamber of that pattern~\cite[Lemmas~5.3 and~5.6]{QinFreeze}.
All monomials of $t$ have their degrees in this same chamber, so its seed $s$ works for all of them.
Specializing the auxiliary variables to one gives the same assertion in the original coefficients. The factor
$x^{d(m_i-e_i)}$ uses only variables frozen in this pattern. Consequently $R_i^{(d)}z=x(s)^c$, with
$c_u\geq0$ for every $u\in U\setminus J$.

For $u\in J$ it remains to rule out negative exponents. In the optimizing seed we have
$b_{iv}=0$ for every $v\in U\setminus J$. The matrix mutation rule shows inductively that mutations at these vertices leave $B_{i,U}$ unchanged.
In particular $b_{iu}(s)<0$. The exchange polynomial $P_u$ at $u$ has two
different $x_i$-exponents and is a nonunit in the Laurent ring in
the other variables. If $c_u=-r<0$, substitution
$x_u=P_u/x_u'$ would give the nonunit denominator $P_u^r$ and a
Laurent monomial numerator in the adjacent seed. This contradicts
$R_i^{(d)}z\in\mathcal U^+$. Regularity at the original frozen
divisors gives $c_f\geq0$ for $f\in F$.

The $x_i$-degrees of products add and their highest-degree parts multiply, so maximal raising is
multiplicative. The exponent vectors of the images of the variables of $t$ give the required matrix. Applying the argument to the opposite exchange matrix proves the assertion for a source.
\end{proof}

For any word of sink and source derivations and any initial seed $t$, induction gives a single seed
at each step containing the images of all ordinary cluster monomials of $t$, even without reddening. The exponent matrices multiply. Since degrees add, each string coordinate is an
integral linear function of the exponents in $t$.

\begin{remark}\label{prop:monomial-string-criterion}
Here we use only sink letters.
Let $A\subseteq\mathcal U^+$ be a subalgebra stable under the derivations of $\mathbf i$,
with a basis of regular theta functions having finite principal-coefficient lifts.
Theorem~\ref{thm:perfect} gives the maximal divided-power formula used above, even
without reddening. For a $\Bbbk$-algebra homomorphism $\epsilon:A\to\Bbbk$, let
$\Phi_{\mathbf i}^*(f)$ be the polynomial obtained by applying $\epsilon$ to the
coefficients of $\mathcal E_{\mathbf i}(f)$.
Suppose the variables of a seed $t$ belong to $A$ and satisfy
$\Phi_{\mathbf i}^*(x_v)=z^{\mathbf d_v}$ with $\mathbf d_v\in\mathbb N^r$.
Let $\mathsf M$ be the matrix with $v$th row $\mathbf d_v$. Suppose
$-B_{u,V}(t)\mathsf M\leq_{\rm lex}0$ for every mutable $u$,
comparing the first coordinate first. For every $\vartheta_g\in A$
with $\epsilon(\vartheta_{g^{(r)}})\ne0$, one then has
$\mathbf s_{\mathbf i}(g)=g(t)\mathsf M$.
Indeed, the assumption on $\epsilon$ preserves the leading term of $\mathcal E_{\mathbf i}(\vartheta_g)$.
The images of the seed variables are nonzero, so we may substitute them in the Laurent expansion
at $t$. Each exchange monomial then has nonpositive lexicographic exponent. The $F$-polynomial has constant term one and nonnegative integer coefficients. Since the
field has characteristic zero and the seed variables map to monomials with coefficient one, terms of equal
exponent cannot cancel. The leading exponent is therefore $g(t)\mathsf M$. If $\mathsf M$
has full row rank, any rational right inverse $C$ recovers $g(t)=\mathbf s_{\mathbf i}(g)C$. For the unipotent factorization charts, see
\cite[Appendix~A.3]{FeiCrystal}.
\end{remark}

In an $i$-sink-optimizing seed, $c_{ij}=-g(M_j)_i$ for distinct sink colors $i,j$, and
$g(M_k^\star)$ determines whether $k$ is the exact partner of $i$
(Section~\ref{sec:cartan-mixed-degrees} and Proposition~\ref{prop:exact-pair-criterion}).
For an exact pair $(i,k)$, transport the valuation directions $e_i^*$ and $e_k^*$ from their respective optimizing seeds
to the reference seed by the max-plus tropical exchange relation. By positivity, the resulting vectors
give the degrees of the seed variables under $R_i$ and $R_k^\star$, respectively. Subtracting
the sink degrees from the source degrees gives their coroot weights (Lemma~\ref{lem:cs-inverse}).

\section{Pointed biperfect bases and transitions}
\label{sec:cs-bases}

Assume that the mutable pattern admits reddening. In full column rank,
Qin parametrizes the compatibly pointed bases of the localized upper
cluster algebra over $\mathbb Z$ by triangular changes of basis
\cite[Theorem~5.1.3]{QinBases}. We first descend the dominance order
through specialization of auxiliary coefficients. The resulting order
controls the string filtrations for both sinks and sources. We then
describe the changes of basis that preserve the crystal maps and those
that commute with multiplication by frozen variables. Finally we compare
the regular theta basis with supported generic cluster characters.

Write $A=\operatorname{Mid}^+$ and $\mathcal B=\mathcal B_\theta^+$.
Choose boundary derivations $D_a$, $a\in\mathcal I$, from either family
and fix the compatible weight gradings. Write $r_a$ for the raising
operator, $l_a$ for its partial inverse and $\rho_a$ for the upper
string length.

\subsection{Dominance after coefficient specialization}

Let $L=\mathbb Z^V$ be the exponent lattice of a reference seed. Choose a coefficient extension
of full column rank obtained by adjoining invertible frozen variables $z$ and keeping the original
exchange data. Write $K$ for the lattice of auxiliary exponents, so that $\widehat L=L\oplus K$.
The principal extension has $K=\mathbb Z^U$. If the original extended exchange matrix has
full column rank, the identity extension $K=0$ is also available. Let $\operatorname{sp}$ denote
specialization of the auxiliary variables to one. Frozen translation and the separation formula give
\[ \widehat\vartheta_{(g,c)}=z^c\widehat\vartheta_{(g,0)},\qquad \operatorname{sp}\widehat\vartheta_{(g,c)}=\vartheta_g. \]
The full-rank extension has a theta basis of its localized upper algebra by Proposition~\ref{prop:fullrank}.
Its distinct specializations form the theta basis of the localized middle algebra.

For tropical points $\widehat g,\widehat h$ in the extension, write $\widehat h\prec_t\widehat g$ if their
coordinates at $t$ satisfy
\[ \widehat h_t=\widehat g_t+n\widehat{\widetilde B}_t^{\mathsf T}\qquad\text{for some }n\in\mathbb N^U\setminus\{0\}. \]
This is the strict dominance order at $t$. An element is \emph{pointed} at $\widehat g_t$ if
the coefficient of $x^{\widehat g_t}$ is one and every other exponent is strictly lower
for $\prec_t$. Write $\widehat h\prec\widehat g$ if this inequality holds at
every seed. Let $\widehat D_g$ consist of the tropical points $\widehat h\prec(g,0)$, using reference
coordinates on the right. These points are lower than $(g,0)$ at a seed $t$ and at its predecessor
$t[-1]$. Every tropical point in this extension indexes a theta function compatibly pointed in all seeds.
It therefore has a support dimension in the sense of~\cite[Proposition~3.4.8]{QinBases}, so the common lower
set is finite by~\cite[Proposition~3.4.6(2)]{QinBases}.

\begin{definition}
\label{def:cs-projected-order}
For $g,h\in L$, we write $h\triangleleft g$ if $(h,c)\prec(g,0)$ for some $c\in K$. We call this
relation the \emph{projected dominance order} and write $E_g=\{h\in\mathcal B:h\triangleleft g\}$.
A family $(b_g)_{g\in\mathcal B}$ \emph{admits compatible pointed lifts} if each $b_g$ is the
specialization of an element of the localized upper algebra of the extension that is pointed at the tropical
representative of $(g,0)$ in every seed.
\end{definition}

\begin{lemma}
\label{lem:cs-projected-order}
The relation $\triangleleft$ is a strict partial order with finite lower sets. It is independent of
the reference seed and of the chosen full-rank frozen extension. In a fixed seed, the points of
$\widehat D_g$ over each $h$ are indexed by the same set of exchange exponents in every such extension.
Moreover, if $h\triangleleft g$ and $g,h\in\mathcal B$, then the two points have the same
degree for every compatible grading, and $\rho_a(h)\le\rho_a(g)$ for every $a\in\mathcal I$.
\end{lemma}

\begin{proof}
Finiteness follows by projecting $\widehat D_g$.
Auxiliary frozen translation commutes with tropical mutation and
preserves dominance. Thus comparisons
$(h,c)\prec(g,0)$ and $(k,d)\prec(h,0)$ imply
$(k,c+d)\prec(h,c)\prec(g,0)$, proving transitivity.
If $(g,c)\prec(g,0)$, then $c\ne0$ by strict dominance in the
extension. Translation and transitivity would give
$(g,nc)\prec(g,0)$ for every $n\geq1$, contradicting finiteness
of $\widehat D_g$. This proves irreflexivity.

In a different initial seed $t$, the tropical point represented by
$(g,0)$ has coordinates $(g_t,c_t)$.
Subtracting $(0,c_t)$ from each comparison preserves dominance
and normalizes the leading auxiliary coordinate to zero.
Projection commutes with tropical mutation, so it defines the same relation on the original
tropical points.

To compare extensions, fix $h\in L$ and a vector $n\in\mathbb N^U\setminus\{0\}$
such that $h-g=-nB_{U,V}$. In any extension with vertex set $\widehat V$, the equation
$\widehat h-\widehat g=-n\widehat B_{U,\widehat V}$ fixes the auxiliary coordinates of $\widehat h$
once $\widehat g=(g,0)$ is fixed. Conversely, full column rank recovers $n$ from the two lifted degrees.

Under mutation at $k$, the same difference in the new seed has signed exchange exponents
\[ n'_j=n_j\quad(j\ne k),\qquad n'_k=-n_k+\sum_{j\in U}n_j[-b_{jk}]_+ +[g_k]_+-[h_k]_+. \]
Indeed, write the tropical mutation of $a$ as $L_k(a)-[a_k]_+\widehat B_{k,\widehat V}$, where
$L_k$ is its linear branch for $a_k\le0$. For $j\ne k$, matrix mutation gives
$L_k(\widehat B_{j,\widehat V})=\widehat B'_{j,\widehat V}+[-b_{jk}]_+\widehat B'_{k,\widehat V}$,
and $L_k(\widehat B_{k,\widehat V})=-\widehat B'_{k,\widehat V}$. Subtracting the two tropical
mutations gives the formula. It involves only original mutable data, even when iterated.
The lifted point belongs to $\widehat D_g$ precisely when these signed exponents are nonnegative
in every seed. They cannot all vanish, since tropical mutation preserves distinctness of the lifts.
Thus the same initial vectors $n$ index the fiber over $h$ in every extension.

The difference $h-g$ is a combination of exchange rows, so the degrees
agree. In an $i$-sink-optimizing seed all mutable entries in column $i$
are nonnegative. Thus $h_i\le g_i$, which gives the length inequality
for the sink derivation.

For the source derivation we compare codegrees. In the full-rank extension,
dominance at $t[-1]$ gives the reverse dominance for codegrees at $t$
by~\cite[Propositions~3.3.11--3.3.12]{QinBases}. Indeed the linear
degree--codegree map changes the signs of the exchange exponents up to
permutation. By Proposition~\ref{prop:theta-opposite-label}, these codegrees
are the degrees in the opposite seed. Thus the lifted comparison holds
in the opposite pattern at every seed. Specialization gives
$\eta_\theta(h)\triangleleft^{\rm op}\eta_\theta(g)$, where the superscript
denotes the projected order for $-B$. The sink argument in this pattern
proves the source inequality.
\end{proof}

\begin{theorem}\label{thm:cs-pointed-lift-transitions}
A family in $A$ admits compatible pointed lifts if and only if
\[ b_g=\vartheta_g+\sum_{h\in E_g}T_{g,h}\vartheta_h,\qquad T_{g,h}\in\Bbbk. \]
Every such family is a basis. The transition matrix and its inverse are unitriangular for $\triangleleft$,
and each basis element has a finite expansion in the other basis. The class of these bases is
independent of the full-rank frozen extension.
\end{theorem}

\begin{proof}
Expand the lift in the localized theta basis of the
extension. In any seed the theta terms have distinct leading degrees.
In a finite theta expansion of a pointed element, the theta function of its leading degree has coefficient
one, and all other degrees are strictly smaller~\cite[Lemma~3.4.9]{QinBases}. Applying this at each seed gives
$\widehat b_g=\widehat\vartheta_{(g,0)}+\sum_{(h,c)\in\widehat D_g}u_{h,c}\widehat\vartheta_{(h,c)}$.
Each $(h,c)\in\widehat D_g$ projects to $h\triangleleft g$, so
$h\ne g$ by Lemma~\ref{lem:cs-projected-order}. After specialization, collecting
the coefficients of each $\vartheta_h$ gives the required formula. Since $b_g\in A$,
independence of the localized theta functions makes all
coefficients outside $\mathcal B$ vanish.

Conversely, for each $h\in E_g$ choose $c(g,h)\in K$ such that $(h,c(g,h))\prec(g,0)$. Then
\[ \widehat b_g=\widehat\vartheta_{(g,0)}+\sum_{h\in E_g}T_{g,h}\widehat\vartheta_{(h,c(g,h))} \]
is a compatible pointed lift. The sum is finite.

Write the linear map $\vartheta_g\mapsto b_g$ as $1+N$. The indices occurring in $N^k\vartheta_g$ lie at
the ends of strictly descending chains of length $k$ from $g$. Such a chain has length at most $|E_g|$.
Hence $N$ is locally nilpotent, and the geometric series $\sum_{k\geq0}(-N)^k$ gives the inverse on each
basis vector.
\end{proof}

Let $P_g\subset L$ be the projection of $\widehat D_g$ onto its original coordinates.

\begin{corollary}\label{prop:cs-affine-pointed-lifts}
For every $f\in\vartheta_g+\bigoplus_{h\in P_g}\Bbbk\vartheta_h$, the lifts of $f$ compatibly pointed at
$(g,0)$ form an affine space of dimension $|\widehat D_g|-|P_g|$.
A finite set of original seeds, depending only on $g$, suffices to test the prescribed pointing
of an element of the localized upper algebra in every such extension.

If the original extended matrix has full column rank, every element of its localized upper algebra
compatibly pointed at $g$ has a unique lift compatibly pointed at $(g,0)$ in each such extension.
\end{corollary}

\begin{proof}
Specialization adds the coefficients over each fiber of $\widehat D_g\to P_g$. Thus prescribing $f$
imposes one independent, solvable linear equation per fiber. By Lemma~\ref{lem:cs-projected-order}
both cardinalities in the dimension formula are independent of the extension.

Start with $t$ and $t[-1]$. For each point in their finite common strict lower set outside
$\widehat D_g$, choose one further seed where the dominance inequality fails. The exchange exponents
in Lemma~\ref{lem:cs-projected-order} show that the same finite set of seeds works for every extension.
If an element is
pointed at the prescribed degree in all these seeds, its theta expansion has leading term
$\widehat\vartheta_{(g,0)}$ and every other index belongs to $\widehat D_g$,
by~\cite[Lemma~3.4.9]{QinBases}. Such an expansion is pointed in every seed.

When the original extended matrix has full column rank, take the identity extension. A compatibly
pointed element has coefficient one at $\vartheta_g$ and all its other degrees are strictly lower
in every seed~\cite[Lemma~3.4.9]{QinBases}. Every fiber for the identity extension is a singleton.
Lemma~\ref{lem:cs-projected-order} gives the same fiber sizes for any other extension, so the
dimension formula gives a unique lift.
\end{proof}

For a localized cluster monomial $\vartheta_g\in A$ the set $\widehat D_g$ is empty.
Lift the monomial in a seed containing it and multiply by an auxiliary Laurent monomial to
give it degree $(g,0)$ in the reference seed. In the seed containing the monomial, compatibility
with its predecessor forces support dimension zero, so the lift is the unique compatibly pointed
element of that degree~\cite[Lemma~3.4.12]{QinBases}. Any $(h,c)\in\widehat D_g$ would
give a second one by adding $\widehat\vartheta_{(h,c)}$. Thus every family with compatible pointed lifts
satisfies $b_g=\vartheta_g$ for each such monomial. In particular, $b_0=\vartheta_0=1$.

\subsection{Perfectness and transition parameters}

Write $K_{a,n}=\ker(D_a^{n+1}|_A)$ for $n\ge0$ and $K_{a,n}=0$ for $n<0$.
By perfectness, $K_{a,n}$ is spanned by the $\vartheta_g$ with $\rho_a(g)\le n$.
We extend the transition coefficients of Theorem~\ref{thm:cs-pointed-lift-transitions}
by $T_{g,g}=1$ and $T_{g,h}=0$ for $h\notin E_g\cup\{g\}$. Entries involving
the undefined value $0_{\rm cr}$ are zero. The index $0$ itself denotes the unit.

\begin{proposition}\label{prop:cs-transitions}
Every basis $(b_g)$ with compatible pointed lifts is homogeneous for the
compatible gradings and adapted to all the filtrations $K_{a,n}$. It is
normalized perfect with the prescribed crystal maps if and only if
\begin{equation}\label{eq:cs-recursion}
 T_{r_ag,h}=T_{g,l_ah}\qquad\text{whenever }\rho_a(g)>0,\quad\rho_a(h)=\rho_a(g)-1 .
\end{equation}
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:cs-projected-order} the transition and its inverse
preserve weights and filtrations. In particular the nilpotence degree
of $b_g$ for $D_a$ is exactly $\rho_a(g)$. For $n=\rho_a(g)>0$ the
induced map from $K_{a,n}/K_{a,n-1}$ to $K_{a,n-1}/K_{a,n-2}$ sends
$[\vartheta_g]$ to $n[\vartheta_{r_ag}]$. Normalized perfectness with the
given maps means that the change of basis commutes with this induced map.
Comparing the coefficient of $[\vartheta_h]$ on both sides and cancelling
$n$ gives~\eqref{eq:cs-recursion}, as in
\cite[Proposition~9.1 and Appendix~B.1]{FeiCrystal}.
\end{proof}

Following~\cite[Theorem~9.12]{FeiCrystal}, form the \emph{coefficient graph} on ordered pairs
$(g,h)\in\mathcal B^2$ with $g\ne h$. Its edges are
\[ (g,h)\longleftrightarrow(r_ag,r_ah)\qquad\text{when }\rho_a(g)=\rho_a(h)>0. \]
Mark $(g,h)$ if $h\notin E_g$. Also mark $(g,h)$ if some $a$ satisfies
$\rho_a(g)=\rho_a(h)$, $l_ag\ne0_{\rm cr}$, and
$l_ah=0_{\rm cr}$. Let $\mathfrak C$ be the set of connected components containing no marked vertex.

\begin{corollary}
\label{cor:cs-parameters}
The normalized perfect bases with compatible pointed lifts and the prescribed crystal maps are parametrized by
$\prod_{C\in\mathfrak C}\Bbbk$. For parameters $(t_C)$, set
$T_{g,h}=t_C$ when $(g,h)\in C$, and set every other off-diagonal
coefficient to zero. The diagonal coefficients are one, and each
basis vector is a finite sum. The theta basis is unique in this
class exactly when $\mathfrak C=\varnothing$.
\end{corollary}

\begin{proof}
For an off-diagonal entry, if $l_ah$ is defined, equation~\eqref{eq:cs-recursion}
equates the entries at the ends of an edge. Otherwise it sets the
entry at $(r_ag,h)$ equal to zero, as required by the second mark.
Thus a coefficient is constant on its component and vanishes there
if the component contains a mark. Each $E_g$ is finite, so every
assignment of the remaining coefficients gives a basis.
\end{proof}

For a finite set of indices $G$, only the unmarked
components meeting a pair $(g,h)$ with $g\in G$ contribute to
$(b_g)_{g\in G}$. A group acting on the theta basis and preserving
the order, the chosen gradings, and the crystal data up to permutation of the colors
preserves edges and marks. For a $\Bbbk$-linear action, the equivariant changes of basis have one parameter
per orbit of unmarked components, as in~\cite[Corollary~9.14]{FeiCrystal}. If $h\in E_g$ and
$\rho_a(h)<\rho_a(g)$ for every $a$, the pair $(g,h)$ is isolated
and unmarked, so its coefficient is a free parameter.

If one also prescribes gradings diagonal in the theta basis that do not
come from exchange gradings, one simply marks pairs of different weights
for these gradings. Indeed, homogeneity is exactly the vanishing of those
transition coefficients.

\paragraph{Linearity over the frozen variables.}
Let $\Psi$ be the map $\vartheta_g\mapsto b_g$. By frozen translation, $\Psi$ is linear over
$\Bbbk[x_F]=\Bbbk[x_j:j\in F]$ if and only if
$b_{g+e_j}=x_jb_g$ for $g\in\mathcal B, j\in F$.
This is the polynomial version of the coefficient-factorization
condition in~\cite[Remark~5.1.4]{QinBases}.

\begin{corollary}
\label{cor:cs-coefficient-linear}
Add to the preceding graph the edges
$(g,h)\longleftrightarrow(g+e_j,h+e_j)$ for $j\in F$.
Also mark $(g,h)$ whenever there is some $j\in F$ for which $g-e_j\in\mathcal B$ and $h-e_j\notin\mathcal B$.
Among the transitions of Corollary~\ref{cor:cs-parameters},
those that are $\Bbbk[x_F]$-linear have one parameter per unmarked
component of the enlarged graph.
\end{corollary}

\begin{proof}
Expanding $b_{g+e_j}=x_jb_g$ in the theta basis and comparing the
coefficients of $\vartheta_{h+e_j}$ gives
$T_{g+e_j,h+e_j}=T_{g,h}$, the equality imposed by the new edge.
For $k\in\mathcal B\setminus(\mathcal B+e_j)$, the coefficient of $\vartheta_k$ in
$x_jb_g$ is zero, so $T_{g+e_j,k}=0$ at the marked pair.
Conversely, these conditions give equality of every theta
coefficient on the two sides. Thus $\Psi$ commutes with
multiplication by each $x_j$ and is $\Bbbk[x_F]$-linear.
\end{proof}

In particular, a coefficient-linear change of basis is determined by the images of the primitive regular
theta functions of Proposition~\ref{prop:theta-frozen-excess}. Each regular theta function is a frozen
monomial times exactly one of them, and $\Psi$ commutes with that multiplication.

\subsection{Supported presentation weights and regular theta functions}
\label{sec:generic-theta-comparison}

For a fixed mutable degree the regular theta functions span a free module
of rank one over the frozen polynomial ring.
We compare its primitive generator with the leading theta term of the
generic character obtained by extension by zero. This gives a finite
criterion for the equality of spans proposed in~\cite[Remark~7.8]{FeiCrystal}.

Let $(\Delta,\mathcal S)$ be a skew-symmetric reference ice quiver
with potential as in~\cite[Construction~2.5]{FeiCrystal}. Assume
that its full Jacobian algebra is finite dimensional and that its
mutable pattern admits a reddening sequence. Work over $\mathbb C$
and take $D=I$. A projective presentation weight $\delta$ is
\emph{$\mu$-supported} if the cokernel of a general presentation of
weight $\delta$ is supported on the mutable vertices. Write
$\mathcal T=-\operatorname{trop}(\Delta,\mathcal S)$ for the
negatives of these weights, $C_{\rm gen}(\delta)$ for the generic
cluster character, and $V_{\rm gen}$ for the span of these
characters. Let $\check\delta$ be the injective presentation weight
of the same general decorated representation.

\begin{lemma}\label{lem:generic-theta-triangular}
If $g=-\delta\in\mathcal T$, then $\vartheta_g$ is regular,
$\eta_\theta(g)=-\check\delta$, and there is a finite expansion
\[ C_{\rm gen}(\delta)=\vartheta_g+\sum_{\substack{h\in\mathcal B_\theta^+\\h\triangleleft g}}c_{g,h}\vartheta_h. \]
\end{lemma}

\begin{proof}
Adjoin an auxiliary frozen source $z_u\to u$ for each mutable $u$,
as in~\cite[proof of Proposition~8.1]{FeiCrystal}. The extended
exchange matrix now has full rank. The radical of the projective at
$z_u$ is the old projective at $u$, so the enlarged Jacobian algebra
is still finite dimensional. A presentation of weight $(\delta,0)$
has the old cokernel extended by zero and hence the same quotient
Grassmannians. The generic character is regular and commutes with
initial-seed mutation~\cite[Lemma~7.6]{FeiCrystal}. In each seed the
zero quotient in~\cite[(7.2)]{FeiCrystal} contributes the leading monomial with coefficient one,
and every other quotient contributes a strictly lower degree by full
rank. The presentation weight mutates by~\cite[Theorem~2.2(4)]{FeiCrystal},
so the character is compatibly pointed at $(g,0)$.

As in the proof of Theorem~\ref{thm:cs-pointed-lift-transitions},
expand the character in the localized theta basis. Its leading
term is $\widehat\vartheta_{(g,0)}$ and every other index belongs to
$\widehat D_g$. By valuative independence
(Lemma~\ref{lem:restriction}), every summand is regular and remains
so at $z=1$.
Lemma~\ref{lem:cs-projected-order} therefore gives the asserted
expansion, including regularity of $\vartheta_g$.

In the extension the character and $\widehat\vartheta_{(g,0)}$ have
the same degree at $t[-1]$, hence the same codegree at $t$ by
\cite[Proposition~3.3.12]{QinBases}. The submodule expansion of the
character~\cite[Definition~7.5]{FeiCrystal} gives codegree
$-\check\delta$ after projection, since the zero submodule contributes
the constant term of the submodule $F$-polynomial. For the theta function the projected codegree is
$\eta_\theta(g)$ by Proposition~\ref{prop:theta-opposite-label}.
\end{proof}

Write $J_\mu$ for the Jacobian algebra of the mutable quiver with
potential. For each $j\in F$, let $\mathcal E_j^\mu$ be the mutable
decorated representation associated with the presentation extracted at $j$
in~\cite[Section~6.2]{FeiCrystal}.
Given a mutable presentation weight $b$, let
$q_j(b)=\mathrm e_{J_\mu}(\mathcal E_j^\mu,b)$ be the generic
dimension of the Derksen--Fei $E$-space for $\mathcal E_j^\mu$ and a
general presentation of weight $b$. Write $q(b)=(q_j(b))_{j\in F}$.
Extension by zero gives a supported weight $\delta^0=(b,-q(b))$ by~\cite[Definition~6.7 and Lemma~6.8]{FeiCrystal}.
Since $D=I$, the least frozen coordinates of a regular theta function with mutable degree $-b$
are $\beta_B(-b)_j=\mathsf E(\mathbf a_j,b)$ by \eqref{eq:theta-frozen-valuation-pairing}.

\begin{proposition}\label{prop:generic-theta-primitive}
For every frozen vertex $j$, we have
\[ \operatorname{ord}_{x_j=0}(\vartheta_{-\delta^0})=q_j(b)-\mathsf E(\mathbf a_j,b)\geq0. \]
This order is zero if $j$ admits a sink- or source-optimizing seed.
It is also zero at every frozen vertex if $b$ is reachable.

For points with mutable part $-b$, the frozen coordinates form
$q(b)+\mathbb N^F$ for $\mathcal T$ and
$\beta_B(-b)+\mathbb N^F$ for $\mathcal B_\theta^+$.
Consequently, $V_{\rm gen}=\operatorname{Mid}^+$ exactly when
$q_j(b)=\mathsf E(\mathbf a_j,b)$ for every $b$ and $j$. In particular,
the supported generic characters form a basis of $\operatorname{Mid}^+$
if every frozen vertex admits an optimizing seed.

For each $j$, intersect each coordinate orthant with the maximal normal cones
of the Newton polytope of the opposite $F$-polynomial
$\mathcal F^{\rm op}_{\mathbf a_j}$.
It suffices to check $q_j(b)=\mathsf E(\mathbf a_j,b)$ on the Hilbert
basis of each intersection. One may omit vertices with a known optimizing seed
and weights known to be reachable.
\end{proposition}

\begin{proof}
By~\cite[Definition~6.7 and Lemma~6.9]{FeiCrystal}, the supported
weights with mutable part $b$ are $\delta^0-(0,a)$, $a\in\mathbb N^F$.
Their negatives have frozen coordinates $q(b)+a$. Since $D=I$,
\eqref{eq:theta-frozen-valuation-pairing} gives
$\nu_j(\vartheta_{(-b,q)})=q_j-\mathsf E(\mathbf a_j,b)$.
Nonnegativity of these orders gives the stated frozen coordinates for regular theta functions.
For $q=q(b)$ the function is regular by Lemma~\ref{lem:generic-theta-triangular}.

If $j$ admits either kind of optimizing seed, it admits a
source-optimizing seed by Lemma~\ref{lem:two-optimizers}. Mutate the
extension by zero to that seed. Mutation preserves the vanishing of
its ordinary and decoration spaces at all frozen vertices, and its
presentation weight transforms by~\cite[Theorem~2.2(4)]{FeiCrystal}.
No nonzero representation space maps into $j$ at this seed. Hence
both projective Betti numbers at $j$ vanish
by~\cite[(1.3)--(1.5)]{FeiCrystal}. The $j$th degree coordinate is
therefore zero and equals the frozen order by
Lemma~\ref{lem:tropical-source-domain}. If $b$ is reachable, choose
a seed in which its general mutable representation is purely negative.
Its extension by zero is then purely negative as well, and the
corresponding theta function is a mutable cluster monomial.
All its frozen orders vanish.

By Lemma~\ref{lem:generic-theta-triangular}, replacing $\vartheta_g$
by $C_{\rm gen}(-g)$ for $g\in\mathcal T$ is a unitriangular change
in the regular theta basis. Theorem~\ref{thm:cs-pointed-lift-transitions}
shows that this change is invertible.
It gives the decomposition
\[ \operatorname{Mid}^+=V_{\rm gen}\oplus\bigoplus_{h\in\mathcal B_\theta^+\setminus\mathcal T}\mathbb C\vartheta_h. \]
Thus the characters span exactly when the frozen coordinates agree
for every $b$.

Fix $j$. Since $D=I$, Theorem~\ref{thm:tropical-dt-duality} gives
\[ \mathsf E(\mathbf a_j,b)=\mathsf E^{\rm op}(-b,-\mathbf a_j) =\max_{\nu\in\supp\mathcal F^{\rm op}_{\mathbf a_j}} b\nu^{\mathsf T}. \]
This function is linear on each normal cone, taken with the maximizing
convention. Intersecting with the coordinate orthants gives finitely many
pointed rational polyhedral cones covering the mutable space. Each has
a finite Hilbert basis by Gordan's lemma.

On each orthant $q_j$ is subadditive. Indeed, if $b,b'$ lie in that
orthant, no projective summands cancel when we add the weights. The
direct sum of general presentations of weights $b,b'$ therefore belongs to
the presentation space for $b+b'$. Fix a projective presentation
$d\colon P_-\to P_+$ representing $\mathcal E_j^\mu$. For a variable
presentation $e\colon Q_-\to Q_+$, the $E$-space in~\cite[(1.7)]{FeiCrystal} is the cokernel of
\[ \operatorname{Hom}(P_+,Q_+)\oplus\operatorname{Hom}(P_-,Q_-) \longrightarrow\operatorname{Hom}(P_-,Q_+),\qquad (u,v)\longmapsto ud+ev . \]
Indeed, projectivity lets us lift maps into $\operatorname{coker}e$ to $Q_+$, and two lifts differ by a map through $e$.
The dimension is upper semicontinuous in $e$ and additive at the direct
sum, so $q_j(b+b')\le q_j(b)+q_j(b')$. On each cone the nonnegative difference
$q_j(b)-\mathsf E(\mathbf a_j,b)$ is therefore subadditive. Vanishing on
the Hilbert basis of the cone forces vanishing on the whole semigroup.
\end{proof}

\begin{corollary}\label{cor:generic-theta-biperfect}
On $\mu$-supported weights, $\delta\mapsto-\delta$ intertwines the
raising operators of~\cite{FeiCrystal} with the theta raising
operators and preserves their upper string lengths, for both
reachable and dually reachable colors. If $\mathcal T=\mathcal B_\theta^+$,
the regular theta basis of $\operatorname{Mid}^+$ is biperfect in
the sense of Berenstein--Kazhdan for the two presentation crystals
with their compatible gradings. If also $\operatorname{Mid}^+=\mathcal U^+$,
this proves the assertion about theta functions in
\cite[Conjecture~8.14]{FeiCrystal}. Both equalities hold whenever
the supported generic characters span $\mathcal U^+$.
\end{corollary}

\begin{proof}
In a sink-optimizing seed, the raising derivation is $M_i\partial_{x_i}$,
the upper string length is $-\delta_i$, and raising changes
$\delta$ by $e_i-m_i$~\cite[Lemmas~5.3--5.4 and~6.2]{FeiCrystal}.
These are exactly the theta formulas for $g=-\delta$, and both sets
of formulas commute with mutation. For a dually reachable color the
same argument uses $\eta_\theta(-\delta)=-\check\delta$.
Theorem~\ref{thm:middle-boundary-stability} gives normalized
perfectness. Every theta function is homogeneous for each compatible
grading because differences between exponents in its pointed
expansion are integral combinations of mutable exchange rows.
Finally, if $V_{\rm gen}=\mathcal U^+$, the inclusions
$V_{\rm gen}\subseteq\operatorname{Mid}^+\subseteq\mathcal U^+$
give equality, and Proposition~\ref{prop:generic-theta-primitive}
gives $\mathcal T=\mathcal B_\theta^+$.
\end{proof}

\section*{Declaration of generative AI and AI-assisted technologies}
The author used ChatGPT to explore proof arguments and revise the exposition. The author takes full
responsibility for the mathematical content.

\end{document}